\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,mathtools,amssymb,booktabs,array}
\usepackage[left=29mm,right=29mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage{xcolor}
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\definecolor{ink}{RGB}{23,70,104}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\hypersetup{bookmarksdepth=2,pdftitle={Rotating Euler patches with right-angle corners at every symmetry order m >= 2},pdfauthor={Xiuzhi Yang}}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}

\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\,\mathrm d}

\newcommand{\F}{\mathcal F}
\newcommand{\D}{\mathcal D}
\newcommand{\N}{\mathcal N}

\newcommand{\ind}{\mathbf 1}
\newcommand{\A}{\mathcal A}
\newcommand{\V}{\mathcal V}

\newcommand{\dist}{\operatorname{dist}}

\title[Rotating patches with right-angle corners]{Rotating Euler patches with right-angle corners\\
at every symmetry order $m\ge2$}
\author{Xiuzhi Yang}
\date{22 December 2026}
\newcommand{\av}{\operatorname{avg}}
\begin{document}
\begin{abstract}
For each integer $m\ge2$ we construct a uniformly rotating vortex patch for the planar Euler equations. The patch has unit vorticity, is simply connected and star-shaped, and has exactly $m$ right-angle corners. Its rotation group is $C_m$. The tangents of the incident arcs converge at each corner. For $m\ge4$ we construct a fixed point under a height constraint. A flux estimate excludes jumps. Comparing the maximum with two interior levels then removes the constraint. For $m=2,3,4$ a separate argument gives a locally unique solution in a specified ball about an explicit trial profile, together with an enclosure of its angular speed. We propagate a residual estimate from the corner and bound a continuous inverse by combining uniform estimates with cell averages on a logarithmic half-line. Both constructions use verified numerical inequalities. The accompanying programs reproduce these calculations.
\end{abstract}
\maketitle
\tableofcontents
\clearpage
\section{Introduction}
The vorticity form of the planar incompressible Euler equations is
\[
 \partial_t\omega+u\cdot\nabla\omega=0,\qquad
 u(t,x)=\frac1{2\pi}\int_{\R^2}\frac{(x-y)^\perp}{|x-y|^2}\omega(t,y)\dd y,
 \qquad (a,b)^\perp=(-b,a).
\]
A rotating patch, or $V$-state, has $\omega(t,x)=\ind_{R_{\Omega t}D}(x)$, where $R_\theta$ is counterclockwise rotation about the origin. We normalize the vorticity to one and the largest distance from the origin to one. Our question is whether one can prescribe the number of outermost points and require a right angle at each of them.

Burbea \cite{B} constructed branches of rotating patches bifurcating from the disk. Overman \cite{O} analyzed the local geometry of limiting $V$-states and the possible jumps of the tangent. Hassainia, Masmoudi and Wheeler \cite{HMW} constructed global solution curves along which the minimum angular fluid velocity relative to the rotating frame can become arbitrarily small. An existence result for an individual patch with corners requires control at the singular boundary itself.

Huang, Tong and Zheng \cite[Theorem 1.1 and Remark 1.2]{HTZ} constructed patches with right-angle corners for all $m\ge12$ by a fixed-point argument. We use their strip coordinates, parabolic barriers and horizontal slicing method. The height constraint, the comparison at two interior levels and the estimates at the constrained fixed point in Sections~\ref{sec:fixed}--\ref{sec:compare} allow one construction to cover all $m\ge4$. A second method addresses the two smaller orders and gives an independent quantitative result at order four.

\begin{theorem}\label{thm:main}
For every integer $m\ge2$ there are a bounded open Jordan domain $D\subset\C$, star-shaped with respect to $0\in D$, and an angular speed $0<\Omega<1/2$ with the following properties.
\begin{enumerate}
\item The patch $\omega(t,x)=\ind_{R_{\Omega t}D}(x)$ solves the Euler vorticity equation in distributions on $\R\times\R^2$.
\item The closure of $D$ meets the unit circle precisely in $\V_m=\{\zeta:\zeta^m=1\}$ and is contained in the closed unit disk. The rotation group about the origin is exactly $C_m$.
\item At every point of $\V_m$ both one-sided tangent directions exist, with interior opening $\pi/2$. The tangent along either incident arc tends to its endpoint direction. Elsewhere the boundary is locally $C^{1,\alpha}$ for every $0<\alpha<1$, and the relative velocity does not vanish.
\item If $m\ge4$, the patch can be chosen with $1/4<\Omega<1/2$ and radius strictly decreasing from each vertex to its adjacent sector midpoint. For $m=3$ one can also take $\Omega>1/4$.
\end{enumerate}
\end{theorem}

In particular $D$ is simply connected by the contraction $(x,\tau)\mapsto(1-\tau)x$ for $0\le\tau\le1$. For $m\ge4$ the proof uses a clipped Schauder map. Its fixed point may initially have jumps and may attain the imposed height on a whole interval. A comparison with angular rectangles gives the speed bound even for this clipped graph. Once jumps are excluded, two lower heights are attained if the cap is reached. Their equations imply an upper bound at the cap. This last comparison is where the restriction on $m$ enters.
The calculations in Sections~\ref{sec:top} and~\ref{sec:compare} use only small rational grids and elementary functions. The supplementary program \texttt{strips.py} generates all their numerical inequalities from scratch.

For orders two and three the second construction gives explicit speed intervals. Theorem~\ref{thm:low} also gives an independent localization at order four. Whether the two constructions at that order select the same solution is open. The result concerns existence and local uniqueness in specified balls. Identification with a particular bifurcation branch, global uniqueness and dynamical stability remain open here. The mathematical argument is computer-assisted. Section~\ref{sec:status} specifies which assertions also have a separate formal proof.

\subsection{The two constructions and the common conclusion}
If $m$ divides $n$, then $C_m$ is a subgroup of $C_n$. Invariance under $C_m$ alone therefore gives no upper bound on the number of vertices. For instance a twelvefold patch is invariant under rotation by $\pi$. The orbit of an outermost point may still have twelve elements. We fix the maximal radius at one and prescribe the entire set of points where this radius is attained. This fixes the rotational order and also identifies the points at which to analyze the free boundary.

A second distinction concerns how one approaches the vertex. If the logarithmic height $G(d)$ is asymptotic to the angular distance $d$ in a sector, then the secants at the vertex have limiting directions. This comparison alone gives no limit for the unit tangents on the two punctured arcs. For example $d+d^2\sin(1/d)/2$ has the same first-order asymptotics, but its derivative oscillates. We will obtain derivative convergence from a separate expansion of the velocity. In particular the opening in Theorem~\ref{thm:main} is an opening of two arcs with limiting tangent lines.

Here is the common scalar problem. Let $d$ run from a vertex to the midpoint of a sector, with the half-sector rescaled to length $\pi$. Section~\ref{sec:strip} associates a function $H_G$ to a graph $G$ and determines the angular speed from that graph. We seek a graph with the bounds, equation and sign below.
\begin{align*}
 &G\in C[0,\pi],\quad G(0)=0,\qquad
       0<c_1\le G(d)/d\le c_2<\infty,\\
 &H_G(d,G(d))=0,\qquad
       \partial_t H_G(d,G(d))<0,\qquad 0<d\le\pi .
\end{align*}
Section~\ref{sec:geometry} proves the geometric and weak-solution conclusions from these properties. In the first construction the sign at the midpoint will follow within that section from monotonicity. In the second it will follow from the operator estimates.

\begin{itemize}
\item For $m\ge4$, the compact set for Schauder's theorem is a class of monotone graphs. We impose pointwise bounds and allow the map to stop at the upper height constraint. This gives an inequality at the top. It is strong enough to imply a bound on the flux, and that bound permits removal of possible jumps. Only at this stage can two prescribed intermediate heights be used as observation points. A comparison involving both observations then removes the height constraint.
\item For $m=2,3,4$, the center of each ball is given by finitely many rational coefficients. Its height need not solve the boundary equation. We prove a norm estimate for the residual and a bound for the inverse of a linear operator on a space of continuous functions. The estimates apply to arbitrary perturbations in the specified ball without a monotonicity constraint. This distinction is important for differentiating the equation.
\end{itemize}

\subsection{Where the finite checks enter}
All finite calculations are specified here. The single program for the constrained construction is described in Appendix~\ref{sec:finite}. For the other construction, Lemma~\ref{lem:est} states the three estimates used to close the argument. The residual follows from Sections~\ref{sec:centres}--\ref{sec:comparison}. Sections~\ref{sec:projection}--\ref{sec:inverse} give the multiplier and inverse bounds. The proof of Lemma~\ref{lem:est} is assembled in Section~\ref{sec:closure} before applying the contraction theorem.

The computations use the files listed in Appendix~\ref{sec:run}. In the residual calculation the continuous bounds between observations are as essential as the integration at the observations. In the inverse calculation two different orders of averaging give two different errors. We describe both passages from finite data to continuous estimates explicitly. The accompanying \emph{Computational supplement} specifies the data layout, maps the formulas to the implementation, and gives worked checks with their rounding conventions. References beginning with S refer to that document. The analytic estimates and the derivation of the error bounds are included here.

There are two independent routes to the common geometric criterion, Proposition~\ref{prop:geo}. In the first, Lemma~\ref{lem:clipped} produces a constrained graph, Lemmas~\ref{lem:flux} and~\ref{lem:jumps} give continuity and the interior sign, and Section~\ref{sec:compare} gives the boundary equation. In the second, Lemma~\ref{lem:mod} controls the derivative throughout the ball. Lemma~\ref{lem:est} concerns only its center. Combining them in Theorem~\ref{thm:low} yields both the equation and the strict sign. In particular the monotonicity proved for the trial profiles in Section~\ref{sec:centres} is used to bound their residuals. It is never assumed for the solutions in the balls.

\subsection{Notation and changes of scale}
A physical angle is denoted by $\theta$. The rescaled observer angle $d$ and source angle $s$ belong to $[0,\pi]$ unless the full period is explicitly used. The variables $t,y$ denote their logarithmic heights in the strip. A subscript $G$ on a potential or flux specifies its source graph. In particular $H_G(d,t)$ has an independent target height, while $H_G(d,G(d))$ is its value along the graph. Derivatives in the target coordinates hold the source fixed.

Several changes of variables are useful near a corner. The following dictionary records their orientations. In particular, propagation of the trace estimate and inversion of the operator use opposite orientations of the logarithmic axis.
\begin{center}
\small
\begin{tabular}{@{}p{.25\linewidth}p{.31\linewidth}p{.36\linewidth}@{}}
\toprule
Use & Coordinate & Meaning of a limit\\
\midrule
Horizontal slices in Section~\ref{sec:top}
 & $x=\pi-d$ & $x=0$ is a sector midpoint.\\[3pt]
Profile in \eqref{eq:candidate}
 & $z=(1-\log(2a/\pi))^{-1}$ & $z\downarrow0$ at either end of the full period.\\[3pt]
Trace in \eqref{eq:drive}
 & $L=1+\log(\pi/d)$ & The finite part runs from $L=1$ to $L=L_*$.\\[3pt]
Propagation in Section~\ref{sec:comparison}
 & $x=\log d$ & Increasing $x$ moves towards the midpoint.\\[3pt]
Model in \eqref{eq:model}
 & $w=(L-\log2)^{-1}$, $v=\log(s/d)$ & $w=0$ is the compactified limit, and $v=0$ is the diagonal.\\[3pt]
Operator in \eqref{eq:lin}
 & $x=\log(\pi/d)$, $y=\log(\pi/s)$ & Both variables run from zero to infinity towards the vertex.\\
\bottomrule
\end{tabular}
\end{center}
In the model calculation the exponential weight is written explicitly to reserve $w$ for the compact coordinate. In the operator calculation the source height is denoted by $Y=G(s)$. The scalar $Y$ in Table~\ref{tab:low} is instead a residual bound.

\section{The strip equation}\label{sec:strip}
\subsection{Coordinates and sign convention}
We use the positive fundamental solution convention
$\Delta[(2\pi)^{-1}\log|x|]=\delta_0$.
Thus the Biot--Savart velocity is $\nabla^\perp\psi$ with
$\psi(x)=(2\pi)^{-1}\int_D\log|x-\xi|\dd\xi$ and
$\nabla^\perp=(-\partial_2,\partial_1)$. Subtracting the velocity of the rotating frame changes this potential to
$\psi(x)-\Omega |x|^2/2$. Constancy of the latter on a piecewise smooth boundary implies the weak equation, as proved in Section~\ref{sec:geometry}.

Write $b=2/m$, $w(y)=e^{-by}$ and $h(t)=\int_0^t w(y)\dd y$. Use $d$ for the angular distance in a rescaled sector. Thus
\[
 d(\theta)=\dist(m\theta,2\pi\mathbb Z),\quad
 f(\theta)=\exp[-G(d(\theta))/m],\quad
 D=\{r e^{\ii\theta}:0\le r<f(\theta)\}.
\]
For now $G$ is bounded, measurable and nonnegative on $[0,\pi]$, with $G(0)=0$. A value at an isolated angle does not affect a potential. We shall prove continuity before identifying the topological boundary with this polar graph.

The logarithmic variable increases towards the origin. In particular the missing part of the unit disk at rescaled angle $s$ has $0<y<G(s)$, since
\[
 e^{-G(s)/m}<e^{-y/m}<1,\qquad
 \left|r\frac{\dd r}{\dd y}\right|=\frac1m e^{-2y/m}.
\]
The other factor $1/m$ in the area element comes from the argument of the complex point. A single half-sector has angular measure $\pi/m$ in physical variables. This choice of coordinates treats a perturbation of the missing part as a positive perturbation of $G$.

\subsection{Angular means and compensation}
Put $N(s,y)=\cosh y-\cos s$, $p(s,y)=\log N(s,y)$ and define
\begin{align}
 U(s,y)&=1+\partial_y p(s,y)=1+\frac{\sinh y}{N(s,y)},\notag\\
 W(d,t;s,y)&=2t+2p(s,y)-p(s-d,y-t)-p(s+d,y-t),\notag\\
 K(d,t;s,y)&=W(d,t;s,y)-2h(t)U(s,y).\label{eq:k}
\end{align}
Let $\int_G$ denote $\int_0^\pi\int_0^{G(s)}(\cdot)\dd y\dd s$. Set
\begin{align}
 A&=\frac{1}{2\pi}\int_G w(y)U(s,y),&
 \Psi(d,t)&=\frac{1}{4\pi}\int_G w(y)W(d,t;s,y),\notag\\
 H(d,t)&=\Psi(d,t)-Ah(t),&
 \Omega&=\frac12-\frac{A}{m}.\label{eq:H}
\end{align}
Dependence on $G$ is understood. At isolated kernel singularities all formulas are interpreted almost everywhere. Locally at a zero of $N$, $p$ is the logarithm of squared distance plus a smooth function. Its first derivatives are locally integrable. For $y>0$,
\begin{equation}\label{eq:mean}
 \int_0^\pi p(s,y)\dd s=\pi(y-\log 2),\qquad
 \int_0^\pi U(s,y)\dd s=2\pi .
\end{equation}
Indeed, factoring out $e^y/2$ gives
$p(s,y)=y-\log2-2\sum_{n\ge1} e^{-ny}\cos(ns)/n$.
For $y>0$ termwise integration and differentiation on compact subintervals are justified by uniform convergence. The first mean at $y=0$ follows by dominated convergence, using $N(s,y)\ge 2s^2/\pi^2$ on $[0,\pi]$. Thus $0<A\le h(T)<1/b$ when $0\le G\le T<\infty$ and $G$ is positive on a set of positive measure.

The term involving $A$ cancels the first-order vertical change at a vertex. At zero target height and angle one has for almost all source points
\[
 W(0,0;s,y)=0,\qquad W_d(0,0;s,y)=0,\qquad
 W_t(0,0;s,y)=2U(s,y).
\]
In particular $K$ and its two first target derivatives vanish at $(0,0)$ for those sources. There is still a singularity as the source tends to that same point. A second-order expansion of the integrated expression will require a moving split of the integral.

\begin{lemma}\label{lem:stream}
For $z=e^{(-t+\ii d)/m}$, $t\ge0$, let
\[
 P(z)=\frac1{2\pi}\int_D\log|z-\xi|\dd\xi-\frac{\Omega}{2}|z|^2 .
\]
Here $\dd\xi$ denotes planar area. Then
\begin{equation}\label{eq:stream}
 m^2(P(z)-P(1))=H(d,t).
\end{equation}
For $t>0$ one also has
\begin{align}
 B(d,t)&=\frac1{4\pi}\int_0^\pi w(G(s))W(d,t;s,G(s))\dd s,\notag\\
 \partial_t H(d,t)&=-B(d,t)-bH(d,t).\label{eq:vertical}
\end{align}
\end{lemma}
\begin{proof}
The unit disk has radial potential with derivative $r/2$ inside, by integrating $\Delta\psi=1$ and using regularity at the origin. Subtract the missing region between $f$ and 1. In each half-sector its area element is $w(y)\dd y\dd s/m^2$. For the copies of one source with angles $(\pm s+2k\pi)/m$, the product of the $m$ differences for a fixed sign is $z^m-e^{-y\pm\ii s}$. Its squared modulus is $2e^{-t-y}N(d\mp s,t-y)$. More explicitly the sum of the logarithms at the two sets of rotated sources, before subtraction, is
\[
 \log 2-t-y+\tfrac12\{p(s-d,y-t)+p(s+d,y-t)\}.
\]
At the observation $1$ this becomes $\log 2-y+p(s,y)$. The formula follows by taking the logarithm of the modulus of the product, which is valid away from the finite set of coincident points. Subtracting the observation at 1 and summing the two logarithms therefore gives $-W/2$. Removing these sources contributes $\Psi$ to the scaled difference. The disk and rotation terms together give
\[
 m^2(1/4-\Omega/2)(e^{-bt}-1)=-m(1/2-\Omega)h(t).
\]
This proves \eqref{eq:stream}.

For differentiation one may first take distributional derivatives. On any compact observation set the translated gradient kernel is continuous in $L^1$ after truncation to a sufficiently large ball. Convolution with the bounded source gives a continuous derivative, hence a classical one by mollification. In the strip, $\partial_t W+\partial_y W=2U$. Integrating by parts in $y$ for $s\ne d$ gives $\Psi_t=A-B-b\Psi$ because $\int_0^\pi W(d,t;s,0)\dd s=0$ by the periodic mean in \eqref{eq:mean}. Fubini applies to the area derivatives by local integrability. The boundary terms are integrable since $\dist(s+d,2\pi\mathbb Z)\ge|s-d|$ and their logarithms are bounded in absolute value by $C(1+|\log s|+|\log|s-d||)$. To see the signs in this integration more explicitly, use $w'=-bw$ and compute
\begin{align*}
 4\pi\Psi_t
 &=2\int_G wU-\int_G w\,\partial_yW\\
 &=4\pi A-\int_0^\pi w(G(s))W(d,t;s,G(s))\dd s\\
 &\quad+\int_0^\pi W(d,t;s,0)\dd s-b\int_G wW .
\end{align*}
In the penultimate integral the two shifted $p$ terms combine to a full-period integral. Its value $2\pi(t-\log2)$ is also the integral of $2t+2p(s,0)$. Now $h'=1-bh$, giving \eqref{eq:vertical}.
\end{proof}

\subsection{Why the speed is determined by the height}
For a moment let $\omega_*$ be an arbitrary trial speed and let $P_*$ be the corresponding relative stream function. The computation of the disk term gives
\[
 m^2(P_*(z)-P_*(1))=\Psi(d,t)-m(1/2-\omega_*)h(t).
\]
At $(0,0)$ the one-sided $t$ derivative of the right side is
$A-m(1/2-\omega_*)$. To justify the derivative of $\Psi$, truncate the gradient kernel in a neighborhood of each singularity. The absolute integral of the part removed is $O(\epsilon)$ on a disk of radius $\epsilon$, uniformly under translations in a fixed compact set. Pass to the limit using $W_t(0,0)=2U$. If the boundary is a level curve of $P_*$ with two independent limiting secant directions at $1$, differentiability forces $\nabla P_*(1)=0$. Hence $\omega_*=\Omega$ in \eqref{eq:H}. We impose this value from the start. The construction below verifies that the resulting level curve has the required corner.

We shall use that $P$ has locally log-Lipschitz gradient. For two observations at distance $\eta<1/2$, the part of either gradient integral within $2\eta$ of the first observation is $O(\eta)$ by integrating $1/r$ over a disk of radius $3\eta$. On its complement the mean value bound on the difference of kernels is $C\eta/r^2$ at distance $r$ from the first point. Integrating to a fixed outer radius gives $O(\eta(1+|\log\eta|))$. In particular $P$ is locally $C^{1,\alpha}$ for every $\alpha<1$, $\alpha>0$. Formula \eqref{eq:stream} gives this regularity for $H$ at positive heights, including across $d=\pi$. The same assertion up to $t=0$ on the strip side follows either from the formula or directly from the logarithmic kernel.

\section{A fixed point with a height constraint}\label{sec:fixed}
Throughout Sections~\ref{sec:fixed}--\ref{sec:compare} assume $m\ge4$ and set
\[
 M=12/5,\qquad u=2/3,\qquad v=16/15,\qquad Q(t)=h(t)/t\quad(t>0).
\]
We use parabolic barriers as in \cite[Section 3.4]{HTZ}. We give a direct proof of the contact signs for our height constraint. This avoids assuming that the equation can already be solved below the cap.

The barriers serve a different purpose from the cap. The lower barrier keeps the zero profile out of the compact set and gives a linear lower bound at a vertex. The upper parabolic barrier gives the matching linear upper bound. The constant cap is used to obtain a uniform flux estimate. We will prove the signs at the two parabolic barriers without using the boundary equation, and only after constructing a clipped solution will we analyze its cap.

\subsection{An identity on each horizontal slice}
Let $G$ be nondecreasing with $0\le G\le M$. For $0<y<M$ write its superlevel set $\{s:G(s)\ge y\}$ as $[r(y),\pi]$ up to endpoints, with $r=\pi$ for an empty slice. Define
\begin{align*}
 P_r(z)&=\int_r^\pi p(s,z)\dd s,\\
 L_r(d,z)&=\int_r^\pi\big[p(s,z)-\tfrac12p(s-d,z)-\tfrac12 p(s+d,z)\big]\dd s,\\
 V_r(t,y)&=P_r(y)-P_r(y-t)-t P'_r(y).
\end{align*}
Here $P_r$ is a one-dimensional integral, distinct from the physical stream function $P$. Substitution in \eqref{eq:H} gives
\begin{equation}\label{eq:LV}
 2\pi(\Psi(d,t)-tA)=\int_0^M w(y)\big[L_r(d,y-t)+V_r(t,y)\big]\dd y .
\end{equation}
For clarity, at fixed $y$ one has
\begin{align*}
 \tfrac12\int_r^\pi W(d,t;s,y)\dd s
 &=t(\pi-r)+P_r(y)-P_r(y-t)+L_r(d,y-t),\\
 \int_r^\pi U(s,y)\dd s&=\pi-r+P_r'(y).
\end{align*}
Here $P_r'(y)$ is computed with $r$ fixed, even when the resulting expression is evaluated at $r=r(y)$. Subtracting $t$ times the second identity from the first removes the constant term on every slice. The graph enters through the measurable cut $r(y)$ only. This also explains why a jump of the input graph produces no derivative term in \eqref{eq:LV}.

When $r=\pi$ the integrand vanishes. By \eqref{eq:mean}, $|P'_r(z)|\le\pi$ for $z\ne0$. The even function $P_r$ is continuous at zero by logarithmic domination, so it is $\pi$-Lipschitz. For $z>0$, harmonicity of $p$ gives $P''_r(z)=p_s(r,z)=\sin r/N(r,z)$. For $y>t$ we therefore have
\begin{equation}\label{eq:V}
 V_r(t,y)=-\int_0^t(t-x)\frac{\sin r}{N(r,y-x)}\dd x .
\end{equation}
Differentiating the translated intervals for $z\ne0$ gives
\[
 \partial_x L_r(x,z)=\tfrac12\log\frac{N(r+x,z)}{N(r-x,z)}.
\]
The two terms at $\pi$ cancel by reflection. The numerator exceeds the denominator by $2\sin r\sin x$ for $r,x\in(0,\pi)$. Since $L_r(0,z)=0$, the inequalities $1-1/X\le\log X\le X-1$ give
\begin{equation}\label{eq:L}
 \int_0^d\frac{\sin r\sin x}{N(r+x,z)}\dd x
 \le L_r(d,z)\le
 \int_0^d\frac{\sin r\sin x}{N(r-x,z)}\dd x .
\end{equation}
The slice $y=t$ can always be omitted in \eqref{eq:LV}. In particular $H(d,t)$ is strictly increasing in $d\in[0,\pi]$ for fixed $t$ whenever $0<r(y)<\pi$ on a set of positive measure.

\subsection{The two contact signs}
Write $p_0(d)=d(2\pi-d)$.
\begin{lemma}[Strict side barriers]\label{lem:sides}
For nondecreasing graphs one can first choose $\Lambda\ge1$ sufficiently large and then $\lambda_0>0$ sufficiently small, with $\lambda_0\pi^2<M$, so that for
\[
 \lambda_0p_0\le G\le\min(\Lambda p_0,M)
\]
the following implications hold at every $0<d\le\pi$.
\[
 G(d)=\Lambda p_0(d)=t\le M\ \Longrightarrow\ H(d,t)<0,\qquad
 G(d)=\lambda_0 p_0(d)=t\ \Longrightarrow\ H(d,t)>0 .
\]
At zero $H(0,0)=0$.
\end{lemma}
\begin{proof} Throughout the proof $G$ is nondecreasing. A contact is a point of equality in one of the indicated pointwise bounds. In particular $t$ is the value of the graph at that point. At either contact, $r(y)\le d$ below $t$ and $r(y)\ge d$ above it. All constants below are uniform in the graph. They may depend on $M$, and in the lower comparison also on the chosen $\Lambda$.

\smallskip
\noindent\emph{Upper contact.}
Here $d/t\le1/(\pi\Lambda)$. First consider $y\ge2t$ and $0\le x\le d\le t$. We have
\[
 N(r,y)\le C_M N(r-x,y-t).
\]
Indeed $\cosh y-1\le4\cosh^2(M/4)(\cosh(y-t)-1)$ by the double-angle identity, and $1-\cos r\le2(1-\cos(r-x))+x^2$ with $x^2\le2(\cosh(y-t)-1)$. Hence \eqref{eq:L} and \eqref{eq:V} give
\[
 L_r(d,y-t)+V_r(t,y)
 \le (C_M d^2-t^2)\frac{\sin r}{2N(r,y)}\le0
\]
for large $\Lambda$. For $t<y<2t$ we still have $V_r\le0$. To obtain the negative term in the first range we used $N(r,y-x)\le N(r,y)$ for $0\le x\le t\le y$. To obtain the positive term we used the upper bound in \eqref{eq:L} with $\sin x\le x$. If $2t>M$ the first range is empty and the remaining estimates still apply.

For the angular term when $0<y<2t$, the identity $2N(s,z)=4\sinh^2(z/2)+4\sin^2(s/2)$ gives
\[
 \sqrt{2N(r+x,z)}\le\sqrt{2N(r-x,z)}+2x,
 \qquad \sqrt{2N(r-x,z)}\ge |z|.
\]
Thus $L_r(d,z)\le d\log(1+2d/|z|)$. Its integral in $y$ up to $\min(2t,M)$ with $z=y-t$ is at most
\[
 2d\{t\log(1+2d/t)+2d\log(1+t/(2d))\}=o(t^2)
\]
as $d/t\to0$, by integration of the logarithm.

For $0<y<t$, the full slice gives $V_0=-2\pi(t-y)$ by \eqref{eq:mean}. To remove the segment $0<s<r(y)\le d$, use $p_y(s,y)\ge0$ and
$|p(s,y)-p(s,y-t)|\le p(s,t)-p(s,0)$. Integration in $y$ gives
\begin{align*}
 \int_0^t |V_r-V_0|\dd y
 &\le 2t\int_0^d\big[p(s,t)-p(s,0)\big]\dd s\\
 &\le4td\{1+\log(1+C_M t/d)\}=o(t^2).
\end{align*}
For the second line use $\sinh(t/2)/\sin(s/2)\le C_M t/s$ and integrate $\log((d+C_Mt)/s)$. Since $w\le1$, \eqref{eq:LV} implies
\[
 \Psi(d,t)-tA\le-\int_0^t w(y)(t-y)\dd y+o(t^2)
 =-(t-h(t))/b+o(t^2).
\]
For the identity on the right, integrate $w=h'$ by parts to get $\int_0^t w(y)(t-y)\dd y=\int_0^t h(y)\dd y=(t-h(t))/b$. To pass back to the required sign use
\[
 H(d,t)=(\Psi(d,t)-tA)+A(t-h(t)).
\]
The errors divided by $t^2$ tend to zero uniformly as $\Lambda\to\infty$. Now $1/b-A\ge e^{-bM}/b$ and $t-h(t)\ge b e^{-bM}t^2/2$ by integration of $1-e^{-by}$. Hence
$H\le-e^{-2bM}t^2/2+o(t^2)<0$ for large $\Lambda$.

\smallskip
\noindent\emph{Lower contact.}
Now $t/d\le 2\pi\lambda_0$. For $y>t$ put $z=y-t$. Since $x\le d\le r\le\pi$, $\sin((r+x)/2)\le2\sin(r/2)$ and $N(r+x,z)\le4N(r,z)$. By \eqref{eq:L} and \eqref{eq:V},
\[
 L_r+V_r\ge
 \left(\frac{1-\cos d}{4}-\frac{t^2}2\right)\frac{\sin r}{N(r,z)}\ge0
\]
for small $\lambda_0$, using $1-\cos d\ge2d^2/\pi^2$.
For $y<t$ we have $V_r\ge-2\pi t$ by the Lipschitz estimate. Its total negative contribution is at most $2\pi t^2$.

On $t/4\le y\le t/2$ the two parabolic bounds imply
\[
 t/(8\pi\Lambda)\le r\le d,\qquad r\le\pi/2 .
\]
Indeed $G(s)\le2\pi\Lambda s$, while $G(\pi/2)\ge3\lambda_0\pi^2/4>t/2$. Restrict \eqref{eq:L} to $0<x<d/2$. There $\sin r\ge2r/\pi$, $\sin x\ge2x/\pi$ and $N(r+x,y-t)\le C_M(r^2+x^2+t^2)$. Integrating $x/(r^2+x^2+t^2)$ gives, for some $c_M>0$,
\[
 L_r\ge c_M r\log\left(1+\frac{d^2}{4(r^2+t^2)}\right).
\]
This lower bound divided by $t$ tends to infinity uniformly as $t/d\to0$. If $r\ge\sqrt{td}$, the logarithm is at least $\log(1+1/8)$ and $r/t\ge\sqrt{d/t}$. Otherwise $r^2+t^2\le2td$ and $r/t\ge1/(8\pi\Lambda)$. More precisely, for $t/d\le1$ the ratio $L_r/t$ on this interval is bounded from below by
\[
 c_M\min\left\{\sqrt{d/t}\log(9/8),\
     (8\pi\Lambda)^{-1}\log(1+d/(8t))\right\}.
\]
Once $\Lambda$ is fixed, choose $\lambda_0$ small enough that this last expression exceeds $8\pi e^{bM}$, using $d/t\ge 1/(2\pi\lambda_0)$. We may also require $\lambda_0<\Lambda$. The interval has length $t/4$ and $w\ge e^{-bM}$. Thus this positive contribution dominates $2\pi t^2$. All other angular terms are nonnegative. We conclude $\Psi-tA>0$ and hence $H>0$, as claimed.
\end{proof}

\subsection{The clipped map}
\begin{lemma}\label{lem:clipped}
There is a nondecreasing $G$, left-continuous on $(0,\pi]$, between these barriers with
\begin{equation}\label{eq:clipped}
 H(d,G(d))\ge0,\qquad G(d)<M\ \Longrightarrow\ H(d,G(d))=0.
\end{equation}
It is strictly increasing up to any plateau at height $M$.
\end{lemma}
\begin{proof}
Write $l(d)=\lambda_0p_0(d)$ and $u_*(d)=\min\{\Lambda p_0(d),M\}$. The cap and the parabolic bound coincide at their switching point. The assumptions of Lemma~\ref{lem:sides} include this case.

Take the set of nondecreasing profiles in $L^2(0,\pi)$ between the two bounds. It is nonempty (take the lower bound), convex and compact by Helly selection and dominated convergence. More explicitly, from a sequence one may select a subsequence converging at all continuity points of a bounded monotone limit. This excludes at most countably many angles. The bound $M$ then gives $L^2$ convergence and the limit satisfies the two constraints almost everywhere. Taking left limits preserves the bounds and fixes a representative, including at $\pi$. Set $G(0)=0$.

For a fixed input $G$ put $J_G(d,t)=t+H_G(d,t)/(3m)$. This is strictly increasing in $d$ at fixed $t$ by \eqref{eq:LV}, since the barriers give $0<r(y)<\pi$ on $0<y<\lambda_0\pi^2$. It is also increasing in $t$ at fixed $d$. Indeed, for $|z|\le1$ the gradient of the logarithmic potential in \eqref{eq:stream} has norm at most
$(2\pi)^{-1}\int_{|\xi|\le2}|\xi|^{-1}\dd\xi=2$. Since $\Omega<1/2$ and $|\partial_t z|\le1/m$, this gives $|\partial_t H|\le 5m/2$ and $\partial_t J_G\ge1/6$ in the interior. Continuity extends the order to the endpoints.

Define the map by
\[
 (\mathcal T G)(d)=\min\{u_*(d),\max\{l(d),J_G(d,G(d))\}\}.
\]
Changing a representative on a null set leaves all the area integrals unchanged. The pointwise evaluation at $G(d)$ can therefore change the output only on that same set. This defines a map on the $L^2$ classes. The resulting map preserves monotonicity since the bounds are nondecreasing. To prove continuity in $L^2$, take a converging sequence and a subsequence converging almost everywhere. The areas of the symmetric differences of the subgraphs tend to zero by $L^1$ convergence. Absolute continuity of the integrals of $U$ and $W$ on the common rectangle gives convergence of $A$ and of $\Psi(d,t)$ at each fixed $(d,t)$. The uniform vertical derivative bound handles replacement of $t$ by the varying graph heights at each point of profile convergence. The clipped outputs converge in $L^2$ by domination by $M$. Applying this argument to every subsequence proves continuity.

Schauder's theorem gives a fixed point almost everywhere. In particular the fixed-point assertion at this stage is an equality of $L^2$ classes. Left continuity of the input and continuity of its potential give left continuity of the output, so equality holds at every $d>0$. At a lower contact a fixed point would require $H\le0$, and at an upper parabolic contact it would require $H\ge0$. Both are excluded by the strict signs just proved. At a contact with the cap we must have $H\ge0$, and at an interior value $H=0$. This proves \eqref{eq:clipped}. A repeated value below $M$ would give two zeros of $H$ at the same height, contrary to strict increase in $d$.
\end{proof}

\section{Flux and continuity before removal of the cap}\label{sec:top}
\subsection{Reduction to angular rectangles}
The speed bound is needed before the jumps have been excluded. Accordingly the next comparison uses the sign at one point only. Neither the intermediate value theorem for $G$ nor differentiability of $G$ is available here.
Let $T=G(\pi)$. We first use only $0\le G\le T\le M$ and $H(\pi,T)\ge0$.
\begin{lemma}\label{lem:flux}
For the constrained fixed point of Lemma~\ref{lem:clipped}, one has $A<1/(2b)$ and hence $\Omega>1/4$.
\end{lemma}
\begin{proof}
Otherwise $A\le h(T)$ gives $bT\ge\log2>2/3$, so $T>m/3$. Only $m=4,5,6,7$ can meet the latter inequality. For $m=7$ we have $bM=24/35<\log2$, since $\log2=2\sum_{j\ge0}3^{-2j-1}/(2j+1)>2/3+2/81$. This leaves $m=4,5,6$.

At the top put $k(s,y)=W(\pi,T;s,y)/2=T+p(s,y)-\log(\cosh(T-y)+\cos s)$. It increases in both $s$ and $y$ on the open rectangle, by differentiation. For fixed $s$ the running integral of $w k$ in height first decreases then increases if the sign changes, and otherwise is monotone. Its maximum is at one endpoint. Positive full columns form a suffix in $s$. It follows that $\Psi(\pi,T)$ is bounded above by the largest value on rectangles $[r,\pi]\times[0,T]$, $0\le r\le\pi$. This includes the empty rectangle. In detail, writing $J(s,z)=\int_0^z w(y)k(s,y)\dd y$, we have
\[
 2\pi\Psi(\pi,T)=\int_0^\pi J(s,G(s))\dd s
 \le\int_0^\pi\max\{0,J(s,T)\}\dd s
 =\max_{0\le r\le\pi}\int_r^\pi J(s,T)\dd s .
\]
The first inequality follows from the monotonicity of $k$ in $y$ and the positivity of $w$. The last equality uses the monotonicity in $s$ of the full column. We only need these properties at interior $s$ and $y$, where the two denominators are positive. All endpoint limits in this formula are integrable.

Set
\[
 R=\frac{1-(1+bT)e^{-bT}}{b^2},\qquad
 J_*=\frac{h(T)}{2b}-R=\frac{(bT+1/2)e^{-bT}-1/2}{b^2}.
\]
The quantity $R$ is the moment $\int_0^T y w(y)\dd y$. At height $0<y<T$ the cosine coefficient of order $n$ in $k(s,y)$ equals
\[
 -\frac{2}{n}\{e^{-ny}-(-1)^n e^{-n(T-y)}\}.
\]
The factor $(-1)^n$ comes from reflection about the midpoint in the top denominator. Integrating in $s$ from $r$ to $\pi$ introduces $-\sin(nr)/n$. Integrating in $y$ then uses
\[
 \int_0^T w e^{-ny}\dd y=\frac{1-e^{-(n+b)T}}{n+b},\qquad
 \int_0^T w e^{-n(T-y)}\dd y=\frac{e^{-bT}-e^{-nT}}{n-b}.
\]
The Fourier expansion in \eqref{eq:mean}, integrated first in angle and then in height, gives the rectangle value
\[
 R+\frac{1}{\pi}\left(-rR+\sum_{n\ge1} c_n\sin(nr)\right),\qquad
 c_n=\frac{1}{n^2}\left(\frac{1-e^{-(n+b)T}}{n+b}
 -(-1)^n\frac{e^{-bT}-e^{-nT}}{n-b}\right).
\]
Indeed the mean of $k$ is $2y$ and the two moments are the integrals of $w e^{-ny}$ and $w e^{-n(T-y)}$. Each is at most $1/n$. After angular integration the series is dominated by $4\sum n^{-2}$, so the exceptional end heights do not affect the calculation. The tail after eight terms is at most $2\int_8^\infty s^{-3}\dd s=1/64$.

It therefore suffices to verify the following inequality at $r=0,1,1/2,\ldots,1/8$.
\begin{equation}\label{eq:speedtest}
 -rR+\sum_{n=1}^8 |c_n|\min(1,nr)+1/64-\pi J_*<0.
\end{equation}
Between these breakpoints the left side is affine, and after 1 it decreases. Divide $[m/3,M]$ into 96 equal closed intervals and substitute each interval for $T$ throughout \eqref{eq:speedtest}. The largest outward upper bounds are below $-0.0944,-1.1195,-2.3453$ respectively (\texttt{top} in Appendix~\ref{sec:finite}). Thus $\Psi(\pi,T)<h(T)/(2b)\le Ah(T)$, a contradiction.
\end{proof}

\subsection{Angular integration on the completed graph}\label{sec:angular}
The next argument follows the horizontal slicing method of Huang, Tong and Zheng \cite[Section 5.1]{HTZ}. For the sign near the midpoint we use a comparison with a constant half-width and evaluate its weight integral explicitly. This avoids any quantitative lower bound on the half-width in terms of the height. We give the details because the graph need not yet be continuous and our height cap is imposed by clipping.

Put $x=\pi-d$ and measure both source and target angles from the sector midpoint. The source slice at height $y$ is $[-a(y),a(y)]$ in this coordinate, up to endpoints, where $a(y)=\pi-r(y)$. Equivalently
\[
 a(y)=\sup\{u\in[0,\pi]:G(\pi-u)\ge y\},\qquad 0<y\le T ,
\]
with an empty supremum taken as zero. Extend $a(y)$ by zero for $y>T$. It is nonincreasing. At every height in the open interval of a jump at $d$, the cut has $a(t)=\pi-d$. We will call the relation $x=a(t)$ the completed inverse graph. At any point of this relation,
\begin{equation}\label{eq:widthorder}
 a(y)\ge x\quad(0<y<t),\qquad a(y)\le x\quad(y>t).
\end{equation}
These are comparisons at a single observation height. We never differentiate $a$.

For a fixed half-width $\alpha\in[0,\pi]$ write
\[
 P_\alpha(x,z)=\int_{x-\alpha}^{x+\alpha}p(v,z)\dd v,\qquad
 J_\alpha(x,z)=\int_{x-\alpha}^{x+\alpha}
           \frac{\sinh z}{\cosh z-\cos v}\dd v\quad (z>0).
\]
Thus $\partial_zP_\alpha=J_\alpha$ for $z>0$. Also $0\le J_\alpha\le2\pi$ by the period integral. Consequently $P_\alpha$ is Lipschitz in $z\ge0$, with its integral value at zero by dominated convergence. In this subsection $P_\alpha(x,z)$ is the integral over a centered interval, distinct from the one-sided $P_r(z)$ in Section~\ref{sec:fixed}.

\begin{lemma}\label{lem:slicemon}
For fixed $z>0$ the function $J_\alpha(x,z)$ increases with $\alpha$ and is nonincreasing in $x\in[0,\pi]$. The function $P_\alpha(x,z)$ is nondecreasing in $x$. Moreover,
\begin{align*}
 x\le\pi/2,\quad \alpha\ge x
   &\quad\Longrightarrow\quad J_\alpha(x,z)\ge 2\alpha,\\
 x\ge\pi/2,\quad \alpha\le x
   &\quad\Longrightarrow\quad \partial_zJ_\alpha(x,z)\ge0 .
\end{align*}
\end{lemma}
\begin{proof}
Increasing the width adds a positive integrand. For the horizontal derivatives subtract the two endpoint values and use
$N(x+\alpha,z)-N(x-\alpha,z)=2\sin x\sin\alpha\ge0$.
The reciprocal of $N$ is decreasing in $N$ and the logarithm increasing. For the two vertical assertions harmonicity gives
\begin{align*}
 \partial_zJ_\alpha(x,z)
 &=p_v(x-\alpha,z)-p_v(x+\alpha,z)\\
 &=\frac{2\sin\alpha(\cos\alpha-\cos x\cosh z)}
         {N(x-\alpha,z)N(x+\alpha,z)} .
\end{align*}
In the first range $\cos\alpha\le\cos x$ and $\cos x\ge0$. Thus the derivative is nonpositive, and the limit as $z\to\infty$ is $2\alpha$ by uniform convergence of the integrand to one. In the second range $\cos\alpha\ge\cos x$ and $\cos x\le0$, giving the opposite sign. In particular $J_\alpha(\pi,z)$ is nondecreasing in $z$ for every $\alpha$.
\end{proof}

\subsection{A common inequality for two quotients}
At fixed $x$ denote the potential by $\psi_x(t)=\Psi(\pi-x,t)$ and put $F_x(t)=\psi_x(t)/t$. In the following integrals $P_y^*(x,z)$ means $P_{a(y)}(x,z)$ and $J_y^*(x,z)$ means $J_{a(y)}(x,z)$. This subscript selects a width, without denoting a derivative. Pairing the two half-sectors in \eqref{eq:H} gives
\begin{align}
 4\pi\psi_x(t)
 &=\int_0^\infty w(y)\{2a(y)t+P_y^*(\pi,y)
                   -P_y^*(x,|y-t|)\}\dd y,\label{eq:slicing}\\
 4\pi\psi_x'(t)
 &=\int_0^\infty w(y)\{2a(y)+
       \operatorname{sgn}(y-t)J_y^*(x,|y-t|)\}\dd y .\notag
\end{align}
In the first line the two translates of $p$ combine to the interval centered at $x$, while the unshifted term is the interval centered at $\pi$. The second line follows by differentiating for $y\ne t$ and using the uniform Lipschitz bound. Points $y>T$ contribute zero in both formulas.

Take $0<\kappa\le1$ and set $M_a=\int_0^\infty2a(y)w(y)\dd y$. The term involving $P_y^*$ in $\psi_x'-\kappa F_x$ can be bounded using monotonicity in the observer coordinate. For $y<t/2$ replace $P_y^*(x,t-y)$ by $P_y^*(\pi,t-y)$ to get an upper bound on the difference with $P_y^*(\pi,y)$. For $y\ge t/2$ replace $P_y^*(\pi,y)$ by $P_y^*(x,y)$ in that same difference. More explicitly,
\begin{align*}
 &P_y^*(x,|t-y|)-P_y^*(\pi,y)\\
 &\quad\le
 \begin{cases}
 \displaystyle\int_y^{t-y}J_y^*(\pi,z)\dd z,&y<t/2,\\[4pt]
 \displaystyle-\int_{|t-y|}^{y}J_y^*(x,z)\dd z,&y\ge t/2 .
 \end{cases}
\end{align*}
In the first interval the integrand is at most $J_y^*(\pi,t-y)\le J_y^*(x,t-y)$. Define
\[
 D_t=\int_{t/2}^\infty w(y)\int_{|t-y|}^y J_y^*(x,z)\dd z\dd y .
\]
It follows that
\begin{align}
 4\pi(\psi_x'-\kappa F_x)
 &\le (1-\kappa)M_a
   -\int_0^{t/2} w(y)(1-\kappa+2\kappa y/t)J_y^*(x,t-y)\dd y\notag\\
 &\quad-\int_{t/2}^t w(y)J_y^*(x,t-y)\dd y
      +\int_t^\infty w(y)J_y^*(x,y-t)\dd y
      -\frac{\kappa}{t}D_t .\label{eq:twoquotients}
\end{align}
All terms are finite since $J_y^*\le2\pi$ and $a=0$ above $T$. An important feature of \eqref{eq:twoquotients} is the positive term from $y>t$. We must compare this term with part of $D_t$ before discarding any negative integrals.

\subsection{Observations towards the vertex}
Assume $x=a(t)\ge\pi/2$, $0<t<T$, and take $\kappa=1$. For $y>t$ one has $a(y)\le x$. By Lemma~\ref{lem:slicemon},
\[
 \frac1t\int_{y-t}^y J_y^*(x,z)\dd z\ge J_y^*(x,y-t).
\]
This accounts for the positive term in \eqref{eq:twoquotients}. For $y<t$ the interval $[x-a(y),x+a(y)]$ contains $[0,\pi]$, hence $J_y^*(x,z)\ge\pi$ for all $z>0$. The part of $D_t/t$ over $t/2<y<t$ has inner integration length $2y-t$ before division by $t$. Combining it with the integral over the same range in \eqref{eq:twoquotients} gives
\begin{align*}
 4\pi(\psi_x'-F_x)
 &\le -\pi\int_0^{t/2}w(y)\frac{2y}{t}\dd y
     -\pi\int_{t/2}^t w(y)\left(1+\frac{2y-t}t\right)\dd y\\
 &=-\frac{2\pi}t\int_0^t y w(y)\dd y .
\end{align*}
Using $b\int_0^t y w(y)\dd y=h(t)-tw(t)$, we obtain
\[
 \psi_x'-F_x\le-\frac{Q(t)-w(t)}{2b},\qquad
 (F_x-AQ)'(t)\le\bigl(1/(2b)-A\bigr)Q'(t)<0.
\]
Here $Q'=(w-Q)/t<0$ because $w$ is strictly decreasing. Only the last sign uses Lemma~\ref{lem:flux}.

\subsection{Observations towards the midpoint}
We next estimate the positive term by integrating in the other order. This step will also give a monotonicity statement used for an auxiliary example in Section~\ref{sec:newton}. By Tonelli's theorem
\[
 D_t=\int_0^\infty\int_{\max\{z,t-z\}}^{t+z}
              w(y)J_y^*(x,z)\dd y\dd z .
\]
Indeed $|y-t|\le z\le y$ is equivalent to the stated bounds and implies $y\ge t/2$. On the inner interval $a(y)\ge a(t+z)$, hence
\[
 D_t\ge\int_0^\infty w(t+z)J_{t+z}^*(x,z)
         \frac{e^{b\min(t,2z)}-1}{b}\dd z .
\]
The last factor is the integral of $e^{b(t+z-y)}$ from $\max(z,t-z)$ to $t+z$. Thus the last two terms in \eqref{eq:twoquotients} together are bounded above by
\begin{equation}\label{eq:pairedheight}
 \int_0^\infty w(t+z)J_{t+z}^*(x,z)
 \left(1-\kappa\,\frac{e^{b\min(t,2z)}-1}{bt}\right)\dd z .
\end{equation}

For the quotient $\psi_x/h$ choose $\kappa=tw(t)/h(t)=bt/(e^{bt}-1)$. The parenthesis is zero for $z\ge t/2$ and nonnegative for smaller $z$. For $0<z<t/2$ we can bound $J_{t+z}^*$ by $J_{t-z}^*$ using monotonicity in the width. Since $w(t+z)/w(t-z)=e^{-2bz}$, pairing with the negative term on $(t/2,t)$ leaves the coefficient
\[
 1-e^{-2bz}\left(1-\frac{e^{2bz}-1}{e^{bt}-1}\right)
   =\frac{1-e^{-2bz}}{1-e^{-bt}} .
\]
In other words, with $f_t$ denoting the nonnegative function
\[
 f_t(y)=
 \begin{cases}
 1-\kappa+2\kappa y/t,& 0\le y\le t/2,\\
 (1-e^{-2b(t-y)})/(1-e^{-bt}),& t/2<y<t,\\
 0,&y\ge t ,
 \end{cases}
\]
we have shown
\[
 4\pi(\psi_x'-\kappa F_x)\le
 (1-\kappa)M_a-\int_0^t w(y)f_t(y)J_y^*(x,t-y)\dd y .
\]

Suppose now $x=a(t)\le\pi/2$. On $0<y<t$ we have $a(y)\ge x$ and hence $J_y^*(x,t-y)\ge2a(y)$. To compare the two terms above observe that
\begin{equation}\label{eq:balanced}
 \int_0^\infty w(y)\{f_t(y)-(1-\kappa)\}\dd y=0.
\end{equation}
For a direct verification set $q=e^{-bt/2}$. Integration of the two pieces gives
\begin{align*}
 b\int_0^{t/2}w f_t&=1-\kappa-q+\frac{2\kappa}{bt}(1-q),\\
 b\int_{t/2}^t w f_t&=\frac{q(1-q)}{1+q}.
\end{align*}
Since $\kappa/(bt)=q^2/(1-q^2)$, the sum is $1-\kappa$, as required.

The function $f_t-(1-\kappa)$ is positive on $(0,y_0)$ and negative on $(y_0,\infty)$ for a unique $y_0\in(t/2,t)$. This follows from its linear increase on the first half and strict decrease on the second half to $-(1-\kappa)$. By \eqref{eq:balanced},
\begin{align*}
 \int_0^\infty w(y)a(y)(f_t(y)-(1-\kappa))\dd y
 &=\int_0^\infty w(y)(a(y)-a(y_0))\\
 &\hspace{14mm}\cdot(f_t(y)-(1-\kappa))\dd y>0 .
\end{align*}
The integrand on the right is nonnegative by monotonicity of $a$, and strictly positive for $y>T$ since $a(y_0)>0$. For the latter fact use left continuity of $G$ at $\pi$ and $y_0<t<T$. We conclude
\[
 \left(\frac{\psi_x}{h}\right)'(t)
 =\frac{\psi_x'(t)-\kappa F_x(t)}{h(t)}<0 .
\]
The derivative at a given observation is taken with $x$ fixed. In particular the formula applies all along the open interval of a jump.

\begin{corollary}\label{cor:ratio}
For any bounded nondecreasing nonnegative graph positive on a set of positive measure, $t\mapsto\Psi(d,t)/t$ is strictly decreasing for every $0\le d\le\pi$ and $t>0$.
\end{corollary}
\begin{proof}
Use \eqref{eq:twoquotients} and \eqref{eq:pairedheight} with $\kappa=1$ without assuming $x=a(t)$. The term with $M_a$ vanishes. For $z\ge t/2$ the integrand in \eqref{eq:pairedheight} is nonpositive. For $0<z<t/2$ the positive part of its parenthesis is at most one. The resulting integral is at most the integral of $w(t-z)J_{t-z}^*(x,z)$ on this interval. It is absorbed by the negative term over $t/2<y<t$. The term over $0<y<t/2$ is strictly negative since $a(y)>0$ for a positive interval of small heights. This proves $\psi_x'-F_x<0$, and $F_x'=(\psi_x'-F_x)/t$. This is the vertical monotonicity used in \cite[Proposition 2.1]{HTZ}.
\end{proof}

\subsection{Removal of jumps}
\begin{lemma}\label{lem:jumps}
The clipped graph is continuous. At every $0<d<\pi$ with $G(d)<M$ we have $H_t(d,G(d))<0$.
\end{lemma}
\begin{proof}
Suppose $G$ jumps at $d_0\in(0,\pi)$ from $l$ to $k>l$. Then $0<l<M$, $k\le T$, and $a(t)=\pi-d_0$ throughout $(l,k)$. By \eqref{eq:clipped} and continuity of the potential, $H(d_0,l)=0$ while $H(d_0,k)\ge0$. On the open gap either $H/h=\psi_x/h-A$ or $H/t=F_x-AQ$ has strictly negative derivative throughout. Both quotients are continuous on the closed gap, giving a contradiction even if $k=T$. The side barrier treats $d=0$, and the chosen representative treats $\pi$. At an interior point below the cap strict increase gives $G(d)<T$ and $a(G(d))=\pi-d$. Differentiating the appropriate quotient at its zero gives $H_t<0$.
\end{proof}

\section{Two interior levels control the top}\label{sec:compare}
The remaining task is to convert the top inequality into an equation. The argument must allow the graph to equal the cap on an interval. We first fix the top at the cap, so that the sign of the difference of three potentials is a question about a strip of known height. In particular the multipliers in this difference can be selected independently of the unknown graph.

First suppose $T=M$. Continuity and strict increase below the cap give unique angles $0<a<c<\pi$ such that $G(a)=u$ and $G(c)=v$. Then
\begin{equation}\label{eq:two}
 \Psi(a,u)=Ah(u),\qquad \Psi(c,v)=Ah(v).
\end{equation}
We prove that for a positive $\lambda$ satisfying $\lambda(h(u)+h(v))\le h(M)$,
\begin{equation}\label{eq:cap}
 \Psi(\pi,M)\le\lambda\{\Psi(a,u)+\Psi(c,v)\}.
\end{equation}
Indeed, using \eqref{eq:two} first, one can write
\begin{align*}
 H(\pi,M)
 &=\Psi(\pi,M)-\lambda\{\Psi(a,u)+\Psi(c,v)\}\\
 &\quad+A\{\lambda(h(u)+h(v))-h(M)\}.
\end{align*}
Both lines on the right are then nonpositive, the second because $A>0$. Hence $H(\pi,M)\le0$. The inequality suffices even without strictness. In fact $H(d,M)$ is strictly increasing in $d$, so a cap plateau containing any $d<\pi$ would contradict \eqref{eq:clipped}. Thus $H$ vanishes on the whole graph and $G$ is strictly increasing.

\subsection{Horizontal slices}
At almost every $y\in(0,M)$ the superlevel set is a suffix $[r,\pi]$ up to endpoints. Therefore
\begin{equation}\label{eq:slices}
 0\le r\le a\quad(0<y<u),\qquad
 a\le r\le c\quad(u<y<v),\qquad
 c\le r\le\pi\quad(v<y<M).
\end{equation}
Define
\[
 C(d,r,z)=2\sum_{n\ge1}\frac{\cos(nd)\sin(nr)}{n^2}e^{-n|z|}.
\]
By integrating the two reflected cosines and the mean in \eqref{eq:mean},
\[
 \frac12\int_r^\pi W(d,t;s,y)\dd s
 =2(\pi-r)\min(t,y)+C(0,r,y)-C(d,r,t-y).
\]
Indeed the constant term in $W$ is $2t+2y-2|t-y|$, and the angular integral of $\cos(ns)$ is $-\sin(nr)/n$. The integrated series converges uniformly. Define
\begin{align}
 D_\lambda(a,c,r,y)
 &=2(\pi-r)\big[y-\lambda(\min(u,y)+\min(v,y))\big]\notag\\
 &\quad+(1-2\lambda)C(0,r,y)-C(\pi,r,M-y)\notag\\
 &\quad+\lambda C(a,r,u-y)+\lambda C(c,r,v-y).\label{eq:balance}
\end{align}
The left side of \eqref{eq:cap} minus its right side is
$(2\pi)^{-1}\int_0^M w(y)D_\lambda(a,c,r(y),y)\dd y$. We may bound this integral from above by letting $r$ range independently at each $y$ over its permitted band in \eqref{eq:slices}. This enlarges the set of source profiles. There is no such freedom for $a,c$. A single pair must work for all three bands. In particular the comparison involves a maximum of an integral in $(a,c)$ and an integral of pointwise maxima in $r$.

For example, for a fixed rate $b$ and a fixed admissible pair, an upper bound before the factor $1/(2\pi)$ is
\[
 \sum_{\nu=1}^3\int_{J_\nu} e^{-by}
       \max_{r\in R_\nu(a,c)}D_\lambda(a,c,r,y)\dd y ,
\]
where the $J_\nu$ are the three height intervals and the $R_\nu$ are the corresponding closed cut intervals in \eqref{eq:slices}. The functions inside the integrals are measurable by the uniform convergence of the angular series and compactness of each cut interval. This formulation also permits rounding that creates equal cuts.

\subsection{Parameters and grid}
Use Table~\ref{tab:grid} for $a\le\pi-1/10$. It covers $b=1/2$ and $0<b\le2/5$, hence all the required integers. The height inequality is checked at the upper endpoint of each row. Indeed $h(t)/h(M)$ is increasing in $b$ when $0<t<M$. After differentiating and clearing $h(M)^2$ the numerator is $\int_0^t\int_t^M (z-y)e^{-b(y+z)}\dd z\dd y\ge0$.

\begin{table}[ht]
\caption{Upper bounds on the integrated grid maximum before error allowances. The last two columns give a maximizing pair of angular indices.}\label{tab:grid}
\centering
\begin{tabular}{@{}ccrrr@{}}
\toprule
Range of $b$ & $\lambda$ & Upper bound & $i$ & $j$\\
\midrule
$\{1/2\}$ & $1$ & $-0.07798$ & 9 & 16\\
$[1/3,2/5]$ & $53/50$ & $-0.15982$ & 8 & 16\\
$[1/4,1/3]$ & $11/10$ & $-0.28909$ & 8 & 16\\
$[1/8,1/4]$ & $29/25$ & $-0.35152$ & 70 & 72\\
$[0,1/8]$ & $63/50$ & $-0.41061$ & 70 & 72\\
\bottomrule
\end{tabular}
\end{table}

Truncate each series after $N=32$ terms, obtaining $D_\lambda^N$. Take angle spacing $\Delta=\pi/72$ and height spacing $k=M/180=1/75$. The break heights have indices $0,50,80,180$. For $0\le i\le70$, $i\le j\le72$, fix $(a,c)=(i\Delta,j\Delta)$. At each height node $y$ of each closed band maximize
\begin{equation}\label{eq:grid}
 e^{-\beta y}D_\lambda^N(i\Delta,j\Delta,l\Delta,y)
\end{equation}
over the two endpoint rates $\beta$ in the table row and all integers $l$ in $[0,i]$, $[i,j]$ or $[j,72]$, respectively. Use the adjacent band's own range when a height node is shared. Apply the trapezoidal sum to those maxima separately on each band, add the three sums, then maximize over $(i,j)$. Table~\ref{tab:grid} records the result with upper rounding. Appendix~\ref{sec:finite} specifies the integer operations and lists the unrounded integer maxima.

\begin{lemma}\label{lem:grid}
The integral of $wD_\lambda$ is at most the grid bound plus $3/50$ when $a\le\pi-1/10$.
\end{lemma}
\begin{proof}
Three errors intervene. First $\int_0^M e^{-n|t-y|}\dd y\le 2/n$ for an interior height and $\le1/n$ at an end. Thus the integrated truncation error, uniform even under a moving cut, is at most
\[
 2(2\lambda-1+1+4\lambda)\sum_{n>N}n^{-3}\le 6\lambda/N^2.
\]

Second, round $a,c,r$ to their neighboring grid values with their linear interpolation probabilities, using one uniform random number for all three. More explicitly round $\xi/\Delta$ up if its fractional part exceeds that number, and down otherwise. The rule preserves order, has mean $\xi$ after rescaling, and variance at most $\Delta^2/4$. For $a\le\pi-1/10$ the rounded index is at most 70. Use the same random number throughout the height interval so the rounded pair $(i,j)$ stays fixed. To check preservation of order pathwise, write the rounded index for $t$ as
\[
 I_U(t)=\lfloor t/\Delta\rfloor+
 \ind_{\{U<t/\Delta-\lfloor t/\Delta\rfloor\}},
 \qquad U\in[0,1].
\]
On a given cell the indicator is nondecreasing in $t$. At a cell boundary the largest possible index to its left equals the smallest one to its right. For $t/\Delta=k+\gamma$ with $0\le\gamma<1$, direct integration gives
\[
 \int_0^1(\Delta I_U(t)-t)\dd U=0,\qquad
 \int_0^1(\Delta I_U(t)-t)^2\dd U=\Delta^2\gamma(1-\gamma).
\]
We may interchange the $U$ and $y$ integrations by boundedness of the truncated series. The mean term is affine in $r$ and is preserved in expectation. Write $2\cos(nd)\sin(nr)=\sin(n(r+d))+\sin(n(r-d))$.
For a single rounded variable the absolute expectation error in a sine is at most $n^2\Delta^2/8$ by Taylor's formula, because the linear term has mean zero. For two rounded variables the errors can be correlated. For the two sines together the sum of the two second moments is
$2\mathbb E[(\delta r)^2+(\delta d)^2]\le\Delta^2$ by the parallelogram identity. Their combined Taylor error is therefore $n^2\Delta^2/2$. For instance in the interior term $C(a,r,u-y)$ the two phases are $n(r+a)$ and $n(r-a)$. The coefficient $n^{-2}$ cancels the $n^2$ in the Taylor error. What remains after integrating in $y$ is at most
$\Delta^2\int_0^M e^{-n|u-y|}\dd y/2\le\Delta^2/n$.
At $d=0,\pi$ only $r$ is rounded, and the corresponding bound is $\Delta^2/(4n)$ for a boundary term. The two boundary series contribute $2\lambda\Delta^2/4$ times $1/n$ for harmonic $n$ after integration, and the two interior series contribute $2\lambda\Delta^2/n$. The bound is thus
\begin{equation}\label{eq:anglecost}
 \frac{20\lambda\Delta^2}{8}\sum_{n=1}^N\frac1n .
\end{equation}

Third, interpolate in height on a single band while keeping the rounded angles fixed for this pointwise comparison. The absolute second derivative of the weighted truncated expression there is bounded by
\[
 B_2=8\lambda\sum_{n=1}^N(1+1/(2n))^2
 +2\pi\left(\frac{M+\lambda(u+v)}4+1+2\lambda\right).
\]
Indeed the exponential rates have absolute value at most $n+1/2$ and the absolute series coefficients sum to at most $8\lambda/n^2$ at each frequency. The last term is the product-rule bound for the affine mean. For the mean term put $f(y)=y-\lambda(\min(u,y)+\min(v,y))$. On the interior of each band
\[
 (e^{-by}f(y))''=e^{-by}(b^2 f(y)-2bf'(y)).
\]
Use $b\le 1/2$, $|f|\le M+\lambda(u+v)$ and $|f'|\le 1+2\lambda$ to obtain the last term of $B_2$. The one-sided second derivatives on each band suffice. Linear interpolation costs at most $k^2 B_2/8$ pointwise, by the two-point remainder formula. Each interpolating endpoint value is bounded by its grid maximum, since the exponential weight is monotone in the rate and the unweighted value is independent of the rate. The rounded cut may change between heights. The endpoint maxima already allow that change. Integrating these linear majorants gives exactly the three trapezoidal sums. Taking the expectation cannot increase their maximum over pairs. The sum of $6\lambda/N^2$, \eqref{eq:anglecost} and $Mk^2 B_2/8$ is below $3/50$ even for $\lambda=63/50$ and $\pi$ replaced by $22/7$.
\end{proof}

\subsection{Small angular suffixes}\label{sec:edge}
For $\pi-1/10\le a\le c\le\pi$ take $\lambda=1$, which meets the height inequality. An absolute interpolation error would lose the small factor $\pi-c$. Work instead with the integrand in angle. Put
\[
 L_d(s,z)=\tfrac12[p(s-d,z)+p(s+d,z)],
\]
\[
 Q_0=\tfrac23+L_a(s,u-y)+L_c(s,v-y)-p(s,y)-\log(\cosh(M-y)+\cos s).
\]
Then $D_1=\int_r^\pi Q_0\dd s$ by subtraction in \eqref{eq:k}. We may ignore the three exceptional positive heights. By the arithmetic-geometric mean inequality
\[
 L_d(s,z)\le\log(\cosh z-\cos d\cos s).
\]

For $0<y<u$ and $s\ge\pi/2$, the first paired argument is at most $1.24$, while the second is at most $0.4(\cosh(M-y)+\cos s)$. For the latter use $\cos c\le-0.99$, $\cos s\le0$ and the decreasing ratio $\cosh z/\cosh(z+4/3)$ for $z\ge0.4$, whose value at $0.4$ is below $0.4$. Also $N(s,y)\ge1$. Hence $Q_0\le2/3+\log(1.24\cdot0.4)<0$.
For $s\le\pi/2$, put $x=\cos s$. The Lipschitz bound for cosine gives $N(s\pm d,z)\ge\cosh z+x-0.1$ when $d=a,c$. Consequently
\[
 Q_0\ge\tfrac23+\log\frac{(0.9+x)(0.98+x)}{(1.24-x)(5.56+x)}
 \ge 2.7x-5/3 .
\]
For the last bound split $[0,1]$ into 256 equal intervals, using their left endpoints in the numerator and in $1.24-x$, and their right endpoints in $5.56+x$ and on the right side. Thus $\int_0^r Q_0\dd s\ge2.7\sin r-5r/3\ge0$ for $r\le\pi/2$. Indeed $\sin r\ge 2r/\pi$ on this interval and $5.4/\pi>5/3$. At $r=0$ the sine series vanishes and $\int_0^\pi Q_0\dd s=-2\pi y$. For $r\le\pi/2$ subtract the nonnegative prefix from this value. For $r\ge\pi/2$ use the pointwise upper bound on the second half. Thus all low-band suffixes are nonpositive.

For $u<y<v$ and $s\ge r\ge a$, $\cos d\cos s\ge0.98$ for $d=a,c$. The absolute height differences are both at most $0.4$ and one is at most $0.2$. The paired arguments are therefore at most $0.11$ and $0.05$ in some order. Also $N(s,y)\ge1.9$ and $\cosh(M-y)+\cos s\ge1$. It follows that $Q_0\le2/3+\log(0.11\cdot0.05/1.9)<-5$. This band contributes at most $-5(v-u)w(v)(\pi-c)=-2w(v)(\pi-c)$.

For $v<y<M$ we have $r\ge c$. Split $[v,M]$ into 16 equal intervals $[l,h_1]$ of length $k_1=1/12$. On each, $Q_0\le q-2\log(M-y)$ with
\[
 q=\tfrac23+\log\frac{2(\cosh(h_1-u)-0.98)(\cosh(h_1-v)-0.98)}
                              {\cosh l+0.99},
\]
using $\cosh(M-y)-1\ge(M-y)^2/2$. Bound the positive part by its right endpoint value on the first 15 intervals. On the last interval the bound is positive throughout (already $q-2\log k_1>0$), with average $q-2\log k_1+2$. The sum of these 16 upper integrals is at most $2084744963/1200000000<7/4$ by \texttt{edge}. Since $w(y)\le w(v)$ here, this costs at most $\tfrac74w(v)(\pi-c)$. To track the sign in this step, for $y$ in the middle band we have $\pi-r(y)\ge\pi-c$ and $w(y)\ge w(v)$. A negative upper bound on the density can be integrated over this guaranteed length. In the high band the two inequalities are reversed. There we first majorize by a nonnegative function, so that an upper bound on the available length suffices. The sum of the middle and high contributions is therefore nonpositive. This proves \eqref{eq:cap} also in the small-suffix case.

\begin{proposition}\label{prop:cap}
For every $m\ge4$ there is a continuous, strictly increasing graph $G$ on $[0,\pi]$ between the two parabolic barriers. It satisfies $H(d,G(d))=0$ everywhere, $H_t(d,G(d))<0$ for $0<d<\pi$, and $1/4<\Omega<1/2$.
\end{proposition}
\begin{proof}
Take the graph of Lemma~\ref{lem:clipped}, continuous by Lemma~\ref{lem:jumps}. If $T<M$, the graph lies below the cap and \eqref{eq:clipped} gives the equation. If $T=M$, the two ranges of $a$ considered above cover all choices of the first level. Equations~\eqref{eq:two} and~\eqref{eq:cap} give $H(\pi,M)\le0$. Combining this with \eqref{eq:clipped} gives equality. Strict increase of $H(d,M)$ in $d$ excludes every earlier cap contact. Thus each interior value lies below the cap in both cases. The two lemmas give strict increase and the sign of $H_t$ there. The speed bounds follow from $0<A<1/(2b)$ and \eqref{eq:H}.
\end{proof}

\section{From a scalar solution to a rotating patch}\label{sec:geometry}
\subsection{A scalar criterion}
\begin{proposition}\label{prop:geo}
Let $m\ge2$ and suppose that $G$ is continuous with $G(0)=0$, $c_1d\le G(d)\le c_2d$ on $[0,\pi]$ for positive $c_1,c_2$, and $H(d,G(d))=0$. Assume $\partial_t H(d,G(d))<0$ on $0<d<\pi$. At $d=\pi$ suppose either that $G$ is nondecreasing on the half-sector or that $\partial_tH(\pi,G(\pi))<0$. Then the associated domain and angular speed satisfy parts (1)--(3) of Theorem~\ref{thm:main}.
\end{proposition}

We give the geometric argument in a form that also applies to profiles obtained without monotonicity. The proof occupies the remainder of this section. Proposition~\ref{prop:cap} supplies the interior sign for the monotone construction. Its barriers give $c_1=\pi\lambda_0$ and $c_2=2\pi\Lambda$ since $\pi\le p_0(d)/d\le2\pi$. The proof will use the boundary equation at all heights, including the top.

\subsection{Interior and midpoint}
The radius is positive and continuous, so the polar curve is simple and encloses the origin. Its interior consists of the radial segments specified in Section~\ref{sec:strip}. It is open and contracts to the origin by radial scaling. Equations \eqref{eq:H} and \eqref{eq:stream} give $0<\Omega<1/2$ and constant $P$ on the entire boundary by symmetry. The implicit function theorem gives a local $C^1$ branch wherever $H_t<0$. The continuity of $G$ places its graph on this branch in a sufficiently small neighborhood. On a smaller closed interval one has a positive lower bound on $|H_t|$ and a Lipschitz bound on $G$. The identity
\[
 G'(d)=-\frac{H_d(d,G(d))}{H_t(d,G(d))}
\]
then gives the $C^{1,\alpha}$ regularity by composition with the H\"older gradient of $H$. In physical coordinates the angular component of the derivative of $f(\theta)e^{\ii\theta}$ is $f(\theta)>0$, so this is a regular parametrization.

For a monotone solution the midpoint has $G(\pi)=T=\max G$. For almost every $y\in(0,T)$ the source is an interval of half-width $\sigma(y)$ about the midpoint in the full periodic angle, with $0\le\sigma\le\pi$. Differentiating at $(\pi,T)$ gives
\[
 4\pi\Psi_t(\pi,T)=
 \int_0^T w(y)\int_{-\sigma(y)}^{\sigma(y)}
 \left(1-\frac{\sinh(T-y)}{\cosh(T-y)-\cos s}\right)\dd s\dd y\le0 .
\]
Indeed the fraction is even, decreasing on $[0,\pi]$ and has full mean 1 by \eqref{eq:mean}. Its average over a centered subinterval is at least 1. Thus $H_t(\pi,T)\le-Aw(T)<0$. For the nonmonotone application below, negativity at $\pi$ is part of the conclusion of the local argument. In either case write $T=G(\pi)$, with no maximality assumption in the second case. Reflection gives $H_d(\pi,T)=0$ and the implicit branch across the midpoint is even there. Its derivative vanishes, and the physical normal derivative is nonzero because $\partial_t z=-z/m$. This also proves nonvanishing of $\nabla^\perp P$ away from the vertices.

\subsection{Corner expansion}
The distinction between a secant limit and convergence of tangent directions is important. We prove both. The following estimate only requires $0\le G(s)\le c_2s$ and measurability. With $R_0=(d^2+t^2)^{1/2}$ put
\[
 I(R_0)=\int_{2R_0}^{\pi}\frac{G(s)}{s^2+G(s)^2}\dd s .
\]
As $R_0\downarrow0$ in the closed first quadrant,
\begin{align}
 H(d,t)&=\frac{d^2-t^2}{2\pi}I(R_0)+O(R_0^2),\notag\\
 (H_d,H_t)(d,t)&=\frac{(d,-t)}{\pi}I(R_0)+O(R_0).\label{eq:corner}
\end{align}
The constants may depend on $b,c_2$. To prove this split the defining integral at $2R_0$ and at a fixed small $s_0$. For $s\le 2R_0$, rescale $(s,y)=R_0(\xi,\eta)$. In $2p-p-p$ the three constant logarithms cancel. Integrals of the absolute values of the remaining logarithms and their scaled first derivatives are uniformly bounded, by integrating $1+|\log r|+1/r$ on disks containing the translated scaled rectangles. The term $hU$ is bounded by $C R_0(1+1/\sqrt{s^2+y^2})$ and its target derivative by $C(1+1/\sqrt{s^2+y^2})$. This gives the stated errors. On $s\ge s_0$ the kernels are smooth near the target origin. The value and both first target derivatives of $K$ vanish there, giving errors of the same orders.

On $2R_0<s<s_0$ write
$p(s,y)=\log((s^2+y^2)/2)+p_{\rm reg}(s,y)$.
The remainder is smooth at zero by the nonvanishing analytic quotient $\sinh(z/2)/(z/2)$ for small $z=y+\ii s$. The two displacements of a source at $(s,y)$ are $(-d,-t)$ and $(d,-t)$. On the segments joining these points to the source, the angular coordinate is at least $s-d\ge s/2$. Hence an order-$k$ derivative of the singular logarithm is bounded by $C_k s^{-k}$, for $k=1,2,3$. Expanding the sum of the two shifted terms gives
\begin{align*}
 &p(s-d,y-t)+p(s+d,y-t)\\
 &\qquad=2p(s,y)-2t p_y(s,y)+d^2p_{ss}(s,y)+t^2p_{yy}(s,y)
            +O(R_0^3/s^3).
\end{align*}
The linear terms in $d$ and the mixed terms in $dt$ have opposite signs. Since $p_{ss}+p_{yy}=0$ away from the singularity, subtracting the compensation gives
\[
 K=(d^2-t^2)p_{yy}+2(t-h(t))U+O(R_0^3/s^3).
\]
Here $|2(t-h(t))U|\le C R_0^2/s$. Also
\[
 p_{yy}=2\frac{s^2-y^2}{(s^2+y^2)^2}+O(1)
\]
by the smoothness of the regular part. This proves the pointwise value estimate
\[
 K=2(d^2-t^2)\frac{s^2-y^2}{(s^2+y^2)^2}
   +O\left(R_0^2/s+R_0^3/s^3\right).
\]
For the derivative estimate start again with the defining kernel, before making the split. Its derivatives are
\begin{align*}
 K_d&=p_s(s-d,y-t)-p_s(s+d,y-t),\\
 K_t&=2+p_y(s-d,y-t)+p_y(s+d,y-t)-2h'(t)U(s,y).
\end{align*}
First-order Taylor expansion of each shifted derivative, with remainders bounded by the third derivatives of $p$, gives
\begin{align*}
 K_d&=-2d p_{ss}+O(R_0^2/s^3)
      =2d p_{yy}+O(R_0^2/s^3),\\
 K_t&=-2t p_{yy}+2(1-h'(t))U+O(R_0^2/s^3).
\end{align*}
The last term involving $U$ is $O(R_0/s)$ because $|1-h'(t)|\le bt$. Thus the derivative of the displayed leading polynomial approximates the target gradient with error $O(R_0/s+R_0^2/s^3)$. This argument does not differentiate an unspecified remainder. These errors integrate to $O(R_0^2)$ and $O(R_0)$ because the column height is at most $c_2s$. Indeed the error in the value is bounded after vertical integration by a constant times
\[
 \int_{2R_0}^{s_0} \left(R_0^2+\frac{R_0^3}{s^2}\right)\dd s
 \le(s_0+1/2)R_0^2,
\]
and the same estimate divided by $R_0$ bounds the differentiated error. The term $O(R_0^2/s)$ includes the compensation $2(t-h(t))U$. While the third derivative costs $s^{-3}$, the scales of the remaining displacement and column height make its integral finite for every positive $R_0$. Replacing $w$ by 1 in the leading term costs the same orders by $|1-w|\le by$. Finally $\partial_y[y/(s^2+y^2)]=(s^2-y^2)/(s^2+y^2)^2$. Consequently the leading integral for the value, including its normalization, is
\[
 \frac{d^2-t^2}{2\pi}
 \int_{2R_0}^{s_0}\frac{G(s)}{s^2+G(s)^2}\dd s .
\]
The two leading gradient terms have the same integral and the prefactor $(d,-t)/\pi$. Extending the upper limit to $\pi$ adds at most a constant to the common integral because its integrand is at most $1/(2s)$. This proves \eqref{eq:corner}. This derivation of the gradient does not differentiate a moving cutoff.

The two linear bounds give $I(R_0)\ge c_1\log(\pi/(2R_0))/(1+c_2^2)$. Along $t=G(d)$ we have $d\le R_0\le\sqrt{1+c_2^2}\,d$. The identity $H(d,G(d))=0$ and the first line of \eqref{eq:corner} imply
\[
 \left|1-\left(\frac{G(d)}d\right)^2\right|
 \le \frac{C(1+c_2^2)}{I(R_0)} .
\]
The right side tends to zero and the ratio on the left before squaring is positive, so $G(d)/d\to1$. The gradient expansion and the implicit derivative give
\[
 G'(d)=-H_d/H_t
 =\frac{d I(R_0)+O(d)}{G(d) I(R_0)+O(d)}\longrightarrow 1.
\]
More explicitly the two arcs incident at $1$, directed away from that point, are
\[
 z_\pm(d)=\exp((-G(d)\pm\ii d)/m),\qquad
 z_\pm'(d)=\frac{-G'(d)\pm\ii}{m}z_\pm(d).
\]
Their right difference quotients at $d=0$ tend to $(-1\pm\ii)/m$ by the height ratio. Their derivatives at positive $d$ converge to these same nonzero vectors by the gradient expansion. Thus both arcs have regular one-sided $C^1$ extensions. In real coordinates the two limiting directions are proportional to $(-1,1)$ and $(-1,-1)$. The radial interior contains the direction $(-1,0)$ and excludes $(1,0)$, so the interior opening is $\pi/2$. Rotation gives the same conclusion at each vertex. At each such point $\nabla P$ annihilates both one-sided tangent vectors by constancy on the curve and differentiability of $P$. Since they are independent, the relative velocity vanishes there. There are no other corners by implicit regularity. Only the vertices have radius 1, so any rotation preserving $D$ must permute $\V_m$. Conversely all $m$ rotations preserve the radius.

\subsection{Weak transport}
The boundary is now piecewise $C^1$ with finitely many corners. Let $u_0$ be the Biot--Savart velocity of $D$. Then $u_0-\Omega x^\perp=\nabla^\perp P$. For every smooth $\xi$,
\[
 \int_D \nabla^\perp P\cdot\nabla\xi\dd x
 =\int_{\partial D} P\,\partial_\tau\xi\dd s=0
\]
with $\tau$ the counterclockwise tangent. Indeed, apply the divergence theorem to $-P\nabla^\perp\xi$. Its divergence is $\nabla^\perp P\cdot\nabla\xi$, and $\nabla^\perp\xi\cdot n=-\partial_\tau\xi$ for outward $n$. The boundary integral vanishes by constancy of $P$ and periodicity along the closed curve.

By rotation covariance $u(t,R_{\Omega t}x)=R_{\Omega t}u_0(x)$. For $\varphi\in C^\infty_c(\R\times\R^2)$ set $\xi_t(x)=\varphi(t,R_{\Omega t}x)$. Changing variables $z=R_{\Omega t}x$ gives
\[
 \int_{\R}\!\int_{\R^2}\omega(\partial_t\varphi+u\cdot\nabla\varphi)\dd z\dd t
 =\int_{\R}\!\int_D
 \big[\partial_t\xi_t+(u_0-\Omega x^\perp)\cdot\nabla\xi_t\big]\dd x\dd t=0 .
\]
In this identity the chain rule reads
\[
 \partial_t\xi_t=(\partial_t\varphi)(t,R_{\Omega t}x)+
 \Omega x^\perp\cdot\nabla_x\xi_t,\qquad
 \nabla_x\xi_t=R_{-\Omega t}(\nabla\varphi)(t,R_{\Omega t}x).
\]
Compact time support kills the first term of the transformed integral after integration in $t$ at fixed $x$. The second term vanishes by the spatial identity for each $t$. Local integrability of the kernel and bounded support give absolute integrability. This proves Proposition~\ref{prop:geo}.

For $m\ge4$ the strict increase of $G$ from the preceding construction gives the asserted strict decrease of the radius, and $A<1/(2b)=m/4$ gives $\Omega>1/4$. This completes the proof of Theorem~\ref{thm:main} in that range.

\section{A Newton map for the low orders}\label{sec:newton}
We use a second construction, independent of the capped fixed point. It yields the remaining two orders and gives a separate quantitative result at order four.

\subsection{An obstruction at order two}
A constant upper bound on the input profile alone cannot force the correct top sign for $m=2$. More precisely, for every $T>0$ there exists a continuous nondecreasing $G$ with $G(0)=0$, $G(s)>0$ for $s>0$, and $G(\pi)=T$, for which $H(\pi,T)>0$. To see this, take $b=1$. At $(s,y)=(\pi,0)$ the kernel satisfies
\[
 \tfrac12 K(\pi,T;\pi,0)
 = 2\log\frac{2}{1-e^{-T}}-(1-e^{-T})>2\log2-1>0,
\]
by $\cosh T-1=e^T(1-e^{-T})^2/2$. By continuity the kernel stays positive on $[\pi-\eta,\pi]\times[0,\eta]$ for some $0<\eta<\min(T,\pi/2)$. Take first the step profile equal to $\eta$ on this suffix and zero elsewhere. Its residual at $(\pi,T)$ is strictly positive by integration over that rectangle.

For sufficiently large $n$ interpolate linearly between the points
\[
 (0,0),\quad(\pi-\eta-1/n,1/n),\quad
 (\pi-\eta,\eta),\quad(\pi-1/n,\eta),\quad(\pi,T).
\]
These profiles converge almost everywhere to the step profile. The fixed kernel is integrable on $[0,\pi]\times[0,T]$, so their residuals converge by dominated convergence. This proves the assertion. Equivalently the positive root in $t$ of
$\Psi(\pi,t)/t=A h(T)/T$ lies above $T$ for these inputs. Indeed the quotient decreases strictly by Corollary~\ref{cor:ratio} and tends to zero by the large-height asymptotic $p(s,t-y)=t-y-\log2+o(1)$ for bounded $y$. This excludes invariance of the full constant-height class under that root map. It does not rule out profiles satisfying the boundary equation.

\subsection{An integrating factor in the profile variable}
For $m=2,3,4$ let $G_0$ be the profile specified by the coefficient list \texttt{residual} in \texttt{profiles}$m$\texttt{.json}. Use the same center in all estimates. Define
\begin{equation}\label{eq:candidate}
 \begin{gathered}
 a(s)=s(1-s/(2\pi)),\qquad z(s)=\frac1{1-\log(2a(s)/\pi)},\\
 G_0(s)=a(s)\bigg(1-z(s)\sum_{i=0}^{n-1}c_iT_i(2z(s)-1)\bigg).
 \end{gathered}
\end{equation}
Here $T_i(\cos\theta)=\cos(i\theta)$ and decimal coefficients are exact rationals. The lengths are $96,64,64$ in increasing order of $m$. Set $G_0(0)=0$. Each center has $G_0(s)/s\to1$ as $s\downarrow0$. The polynomial checks in Section~\ref{sec:centres} give
\begin{equation}\label{eq:profiles}
 2/5<G_0(s)/s<2,\qquad G_0'(s)\ge0,\qquad 0<s\le\pi .
\end{equation}

Let $E=\{\phi\in C[0,\pi]:\phi(0)=0\}$ with the supremum norm, $G=G_0+d\phi$, $L(d)=1+\log(\pi/d)$, and define for $d>0$
\[
 \F(\phi)(d)=\frac{H_G(d,G(d))}{d^2L(d)},\qquad
 \mathcal U(\phi)(d)=e^{bd\phi(d)}\F(\phi)(d).
\]
Both take value zero at $d=0$. Here and below $G=G_0+d\phi$ means $G(s)=G_0(s)+s\phi(s)$ at each argument $s$. The space $E$ is closed in $C[0,\pi]$ and hence complete. A bound $\|\phi\|\le r$ is a bound $|G(d)-G_0(d)|\le rd$ at every positive angle. The condition $\phi(0)=0$ also fixes the limiting slope in the sense of secants. This latter condition would be lost if we only imposed the pointwise inequalities. The normalization of the residual is dictated by the term $(d^2-t^2)I/(2\pi)$ in \eqref{eq:corner}. For the profile $G$ write $B_G(d)=B(d,G(d))$ and define the linear operator below.
\begin{align}
 (\D_G f)(d)={}&-\frac{B_G(d)}{dL(d)}f(d)\notag\\
 &+\frac1{4\pi d^2 L(d)}\int_0^\pi w(G(s))K(d,G(d);s,G(s))s f(s)\dd s .
 \label{eq:operator}
\end{align}

The distinction between $\D_G$ and the derivative of $\F$ away from a zero is essential here. Write the exact boundary numerator as the difference of two area integrals,
\[
 H_G(d,t)=\frac1{4\pi}\int_G w(y)\{W(d,t;s,y)-2h(t)U(s,y)\}.
\]
The source contribution to its derivative includes the change in $A$. Treating that flux as an independent fixed parameter would remove the compensating term in the kernel.

\begin{lemma}\label{lem:mod}
On $\|\phi\|<10^{-6}$, $\mathcal U:E\supset B\to E$ is continuously Fr\'echet differentiable, with
\[
 D\mathcal U(\phi)=M_{\exp(bd\phi)}\D_G ,
\]
where $M$ denotes multiplication. For $0<\|\phi\|\le x<10^{-6}$, and $\ell(x)=x(1-\log x)$,
\begin{equation}\label{eq:mod}
 \|D\mathcal U(\phi)-\D_{G_0}\|\le600\ell(x),\qquad
 \sup_{d>0}\frac{|B_G(d)-B_{G_0}(d)|}{dL(d)}\le600\ell(x).
\end{equation}
\end{lemma}
\begin{proof}
The condition $\phi(0)=0$ gives $G(d)/d\to1$. Since $I(R_0)=O(L(d))$, equation \eqref{eq:corner} gives
$\F(\phi)(d)=O(|1-(G(d)/d)^2|+1/L(d))\to0$.
For a direction $f\in E$ and a real increment $\tau$, put $G_\tau(s)=G(s)+\tau sf(s)$. Split the numerator difference into
\begin{align*}
 &H_{G_\tau}(d,G_\tau(d))-H_G(d,G_\tau(d))\\
 &\hspace{8mm}+H_G(d,G_\tau(d))-H_G(d,G(d)).
\end{align*}
The second line has derivative $df(d)(-B_G(d)-bH_G(d,G(d)))$ by \eqref{eq:vertical}. The first line integrates $wK/(4\pi)$ in the oriented interval from $G(s)$ to $G_\tau(s)$ at fixed target $G_\tau(d)$. Its derivative after normalization is the integral in \eqref{eq:operator}. For fixed $d>0$ the corresponding integrands after division by $\tau$ are dominated by $C_d s(1+|\log s|+|\log|s-d||+1/s)\|f\|$ using the angular lower bounds on $N$ and $U\le 3\pi/s$. Indeed the moving upper integral divided by $\tau$ can be written with the fixed integration parameter $0\le v\le1$ as
\[
 sf(s)\int_0^1 w(G(s)+v\tau sf(s))
 K(d,G_\tau(d);s,G(s)+v\tau sf(s))\dd v .
\]
The heights stay nonnegative for small $\tau$. The bound above is independent of $v,\tau$ since $N(\alpha,y)$ is bounded below by $1-\cos\alpha$ and the heights are uniformly bounded. For $s\ne0,d$ the integrand converges pointwise. Dominated convergence yields
\[
 \left.\frac{\dd}{\dd\tau}\F(\phi+\tau f)(d)\right|_{\tau=0}
   =(\D_G f)(d)-bd\F(\phi)(d)f(d).
\]
The derivative of $\exp(bd(\phi(d)+\tau f(d)))$ contributes exactly
$bd f(d)\exp(bd\phi(d))$. The product rule therefore cancels the last term even when the center is an approximate solution.

Here are details ensuring that this calculation holds in the norm. For $s\ge 2d$ write $W=2tU+R$ at $t=G(d)$. Taylor expansion as in Section~\ref{sec:geometry}, with intermediate angles at distance at least $s/2$ from $2\pi\mathbb Z$, gives $R=O(d^2/s^2)$. For $s<2d$ the logarithmic bounds after scaling give an integral $O(d)$ for $|W|$ and $O(d^2)$ for $s|K|$ (see Section~\ref{sec:mod}). Since
$sw(G(s))U(s,G(s))\to1$ by $N(s,G(s))\sim s^2$ and $\sinh G(s)\sim s$, the leading term on $s\ge2d$ gives
\[
 \frac{B_G(d)}{dL}=
 \frac{G(d)}{2\pi d L}\int_{2d}^{\pi} sw(G(s))U(s,G(s))\frac{\dd s}s+O(1/L)
 \longrightarrow \frac1{2\pi}.
\] This uses the elementary fact that the logarithmic average of a function with a limit at zero has the same limit, by splitting at a fixed small scale. The integral operator sends $f\in E$ to a function vanishing at zero, since its far contribution is bounded by $C L^{-1}\int_{2d}^\pi |f(s)|\dd s/s$ and its near contribution is $O(\|f\|/L)$. For the stated far bound, Section~\ref{sec:mod} gives $|K|\le180d^2/s^2$. Given $\varepsilon>0$, choose $s_0$ with $|f(s)|\le\varepsilon$ on $[0,s_0]$. For $2d<s_0$,
\[
 \frac1{L(d)}\int_{2d}^\pi |f(s)|\frac{\dd s}s
 \le \varepsilon+\frac{\|f\|}{L(d)}\log\frac{\pi}{s_0}.
\]
This tends to at most $\varepsilon$ in the upper limit. Letting $\varepsilon$ decrease to zero proves the endpoint assertion. Continuity at positive $d$ follows by deleting a small neighborhood of $s=d$, using the uniform integrability of the translated logarithms there, and dominated convergence elsewhere. Hence $\D_G:E\to E$.

Section~\ref{sec:mod} derives directly from \eqref{eq:k} the estimates $\|\D_G\|\le70$ and $\|\D_G-\D_{\widetilde G}\|\le320\ell(\|\phi-\widetilde\phi\|)$, including the same bound on the diagonal difference separately. For $x<10^{-6}$ we have $e^{\pi x}(320+70\pi)<600$. To see how the constants enter, for $\|\phi\|\le x$ one has
\begin{align*}
 \|M_{e^{bd\phi}}\D_G-\D_{G_0}\|
 &\le e^{\pi x}\|\D_G-\D_{G_0}\|
       +(e^{\pi x}-1)\|\D_{G_0}\|\\
 &\le e^{\pi x}(320\ell(x)+70\pi x).
\end{align*}
Use $x\le\ell(x)$. Continuity at an arbitrary point of the open ball follows by the same estimate with the two multipliers compared by the mean value theorem. This proves \eqref{eq:mod} and continuity of the proposed derivative. Integrating the pointwise derivative along a line segment now gives the fundamental theorem of calculus in $E$ since the operator-valued integrand is norm continuous. Subtracting the initial derivative leaves a remainder bounded by the segment length times the supremum of the derivative variation. This proves the Fr\'echet assertion.
\end{proof}

\subsection{Quantitative residual and inverse estimates}\label{sec:est}
\begin{lemma}\label{lem:est}
For each center we have the following bounds on the continuous space $E$.
\begin{equation}\label{eq:cert}
 \|\F(0)\|\le Y,\qquad B_{G_0}(d)/(dL(d))\ge1/50,\qquad
 \D_{G_0}\ \text{is bijective},\qquad \|\D_{G_0}^{-1}\|\le\Gamma ,
\end{equation}
with $Y,\Gamma$ as in Table~\ref{tab:low}. The multiplier bound holds for every $0<d\le\pi$.
\end{lemma}
\begin{table}[ht]
\caption{Residual and inverse bounds, ball radii and strict upper bounds on the contraction constant and image radius.}\label{tab:low}
\centering
\begin{tabular}{@{}cccccc@{}}
\toprule
$m$ & $Y$ & $\Gamma$ & $r$ & $q$ & $\rho$\\
\midrule
2 & $5\cdot10^{-13}$ & 1600 & $5\cdot10^{-9}$ & .097 & $1.048\cdot10^{-9}$\\
3 & $4\cdot10^{-10}$ & 110 & $10^{-7}$ & .113 & $4.982\cdot10^{-8}$\\
4 & $4\cdot10^{-10}$ & 110 & $10^{-7}$ & .113 & $4.982\cdot10^{-8}$\\
\bottomrule
\end{tabular}
\end{table}

We defer the proof of Lemma~\ref{lem:est} to Section~\ref{sec:closure} so that no numerical estimate is used before its verification. The logic of the forthcoming estimates can already be seen from the identity
\[
 D\bigl(v-\D_{G_0}^{-1}\mathcal U(v)\bigr)
   =\D_{G_0}^{-1}\bigl(\D_{G_0}-D\mathcal U(v)\bigr).
\]
The radius in the fourth column controls variation of the right side. The number $q$ in the fifth column bounds the Lipschitz constant of the iteration on that ball. The last column bounds its image radius. The residual and inverse bounds in \eqref{eq:cert} control the displacement at the center and the variation of the iteration. Bijectivity identifies its fixed points with zeros of the boundary residual. The multiplier estimate guarantees a nonvanishing normal derivative at the eventual zero.

\section{A uniform modulus for the boundary derivative}\label{sec:mod}
We prove the estimates used in Lemma~\ref{lem:mod}. This proof is independent of any quadrature data. Let $G$ and $\widetilde G$ be two graphs in the indicated ball, $\epsilon=\|(G-\widetilde G)/s\|_\infty>0$ and $E_\epsilon=\epsilon(1-\log\epsilon)$. Then $\epsilon<2\cdot10^{-6}$ and both graphs are bounded by $2.01s$. Write $t=G(d)$, $y=G(s)$ and use a difference sign $\Delta$ for replacing both heights at once. Thus $|\Delta t|\le d\epsilon$, $|\Delta y|\le s\epsilon$, $0<w\le1$, $|\Delta w|\le\pi\epsilon$ and $0\le h(t)\le t$. Our aim is to control
\[
 \frac{1}{4\pi L}\left(\int_0^\pi |wW|\frac{\dd s}{d}
                 +\int_0^\pi |wK|\frac{s\dd s}{d^2}\right)
\]
and the corresponding quantity with differences inside the absolute values. This expression bounds the norm of the diagonal plus integral operator. Its first term alone bounds the multiplier.

\subsection{Elementary bounds}
Write $p(s,y)=2\log|2\sinh((y+\ii s)/2)|-\log2$ and $\alpha=\dist(s,2\pi\mathbb Z)>0$. The derivative norms of orders one, two and three in unit directions are bounded by
\begin{equation}\label{eq:der}
 1+\frac{\pi}{\alpha},\qquad \frac5{\alpha^2},\qquad \frac{10\pi}{\alpha^3}.
\end{equation}
Indeed, for $z=y+\ii s$ the corresponding complex derivatives are
\[
 \coth(z/2),\qquad -\tfrac12\operatorname{csch}^2(z/2),\qquad
 \tfrac12\operatorname{csch}^2(z/2)\coth(z/2).
\] Use $|\sinh(z/2)|\ge\sin(\alpha/2)\ge\alpha/\pi$ and $|\cosh(z/2)|^2\le1+|\sinh(z/2)|^2$. This also yields $U\le3\pi/s$ and $|U_y|\le5/s^2$ on the half-period.

For a vertical shift of size $h_0$ one has
\begin{equation}\label{eq:shift}
 |\Delta p|\le h_0+2\log(1+\pi h_0/(2\alpha)).
\end{equation}
In fact $Z=|2\sinh(z/2)|$ satisfies $|Z'|\le1+Z/2$. Integrating along the segment starting with the smaller endpoint value gives $Z_{\max}\le e^{h_0/2}(Z_{\min}+h_0)$ for the two endpoint values. Use $Z_{\min}\ge2\alpha/\pi$ and take logarithms.

\subsection{Near sources}
For $s<2d$ put $\xi=s/d$ and integrate up to $\min(2,\pi/d)$, extending nonnegative majorants to 2. If $s+d$ crosses $\pi$, its distance to $2\pi\mathbb Z$ is still at least $|s-d|$. Indeed $2\pi-s-d\ge|s-d|$ for $s,d\le\pi$. This is the reason one ordinary diagonal majorant also works for the reflected term at the midpoint.

In the three logarithms of $W$, subtracting the same $\log(d^2/2)$ cancels. For $p(s,y)$ the absolute remainder is at most $12+2|\log \xi|$, and for the two shifted terms it is at most $12+2|\log|1-\xi||$. For the upper bound use $|2\sinh(z/2)|\le|z|e^{|\Re z|/2}$, $|z|\le6d$, $|\Re z|\le2.01\pi$ for all three arguments. The lower bound follows from $2\alpha/\pi$ and $\dist(s+d,2\pi\mathbb Z)\ge |s-d|$. Using $2t<13$, $\int_0^2|\log\xi|\dd\xi=2\log2$ and $\int_0^2|\log|1-\xi||\dd\xi=2$ gives
\begin{align*}
 \int |W|\dd\xi&\le 2(13+48)+4(2\log2+2)<145,\\
 \int \xi|K|\dd\xi&\le 2\cdot145+2\cdot4.02\cdot3\pi<370.
\end{align*}
For the difference of the unshifted logarithm \eqref{eq:der} gives $|\Delta p|\le2\pi\epsilon$. Each shifted term by \eqref{eq:shift} costs at most $3\pi\epsilon+2\log(1+5\epsilon/|1-\xi|)$. Since
\[
 \int_0^1\log(1+h_0/x)\dd x
 =\log(1+h_0)+h_0\log(1+1/h_0)
 \le5E_\epsilon\qquad(h_0=5\epsilon),
\]
where $1+1/(5\epsilon)\le1/\epsilon$, we obtain
\begin{align*}
 \int|\Delta W|\dd\xi
 &\le24\pi\epsilon+40E_\epsilon<120E_\epsilon,\\
 \int \xi|\Delta K|\dd\xi
 &\le240E_\epsilon+2(6\pi+4.02\cdot5)\epsilon<320E_\epsilon.
\end{align*}
For the last line, $\xi|\Delta(2hU)|\le(6\pi+4.02\cdot5)\epsilon$ by $|h'|\le1$ and $|\Delta U|\le5\epsilon/s$. Including the weight variation, the sum of the two near-source difference integrals is at most
$(440+515\pi)E_\epsilon<2060 E_\epsilon$.

\subsection{Far sources}
For $s\ge2d$ write $R=W-2tU$. In the Taylor remainders for the two shifts $(\pm d,-t)$ the intermediate angular distance is at least $s-\theta d\ge s(1-\theta/2)$ for $0\le\theta\le1$. This remains true across the midpoint since $2\pi-s\ge s$. The displacements have length at most $2.25d$ and squared length at most $5.1d^2$. We use
\[
 \int_0^1\frac{1-\theta}{(1-\theta/2)^j}\dd\theta\le1\quad(j=2,3),
 \qquad \int_0^1(1-\theta/2)^{-2}\dd\theta=2.
\]
Taylor's integral formula and \eqref{eq:der} give
\[
 |R|\le 51 d^2/s^2,\qquad
 |R_t|\le45d/s^2,\qquad |R_y|\le102\pi d^2/s^3.
\]
For example, with $h_\pm=(\pm d,-t)$ the exact representation is
\[
 R=-\sum_\pm\int_0^1(1-\theta)
 D^2p((s,y)+\theta h_\pm)[h_\pm,h_\pm]\dd\theta.
\]
The two first-order horizontal terms cancel and the vertical terms sum to $2t p_y$ in $W-2t$. Each of the two displayed integrals is bounded by $5\cdot5.1\,d^2/s^2$. Differentiation in the source height $y$ costs the third derivative in \eqref{eq:der}, giving $2\cdot10\pi\cdot 5.1\, d^2/s^3$. Thus the first and last bounds use the second-order remainder of $p$ and $p_y$, respectively. The middle one uses the first-order difference of $p_y$ at each shifted point. For this middle estimate write
$R_t=\sum_\pm[p_y((s,y)+h_\pm)-p_y(s,y)]$.
The coefficient is $2\cdot5\cdot2.25\cdot2=45$.
Varying the two heights from $(t,y)$ to $(\widetilde t,\widetilde y)$ along a segment preserves the upper cone. Consequently
\[
 |\Delta R|\le (45+102\pi)\epsilon\,d^2/s^2
             \le370\epsilon\,d^2/s^2 .
\] In $K=R+2(t-h(t))U$ use $2(t-h(t))\le t^2$ and $|1-h'|\le t$. With $s\le\pi$ we get
\begin{align*}
 |K|&\le (51+4.1\cdot3\pi^2)d^2/s^2\le180d^2/s^2,\\
 |\Delta K|&\le(370+4.02\cdot3\pi^2+4.1\cdot5)\epsilon d^2/s^2
 \le520\epsilon d^2/s^2.
\end{align*}
Similarly $W=R+2tU$ gives $|W|\le66d/s$ and
$|\Delta W|\le(185+6\pi+4.02\cdot5)\epsilon d/s<225\epsilon d/s$.
Here $d/s\le1/2$ was used to estimate the remainder. Including the weights, the sum of the two far difference integrals is at most
$(745+246\pi)\epsilon L$ since $\int_{2d}^\pi \dd s/s\le L$ when the interval is nonempty.

\subsection{Operator norm}
For completeness, multiplication by $w$ is included before the integrals are taken. On either range use
\[
 |wQ-\widetilde w\widetilde Q|
 \le |Q-\widetilde Q|+\pi\epsilon |\widetilde Q|,\qquad Q=W,K .
\]
The unweighted near bounds enter with measure $\dd\xi$ for $W$ and $\xi\dd\xi$ for $K$. Both far bounds reduce to the same $\dd s/s$ measure. The resulting absolute budgets, before division by $4\pi L$, are
\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
Range & Size & Variation including the weights\\
\midrule
$s<2d$ & $145+370$ & $2060 E_\epsilon$\\
$s\ge2d$ & $(66+180)L$ & $(745+246\pi)\epsilon L$\\
\bottomrule
\end{tabular}
\end{center}
Using $\epsilon\le E_\epsilon$ and $L\ge1$, we obtain
\[
 \|\D_G\|\le\frac{515+246}{4\pi}<70,\qquad
 \|\D_G-\D_{\widetilde G}\|
 \le\frac{2060+745+246\pi}{4\pi}E_\epsilon<320 E_\epsilon .
\]
Each estimate also holds for the diagonal term separately. All bounds use only the graph cone and the distance between the two graphs. No derivative of the perturbed profile is required.

\section{Profiles and center flux}\label{sec:centres}
\subsection{Exact coefficients}
Use the array \texttt{residual} in \texttt{profiles}$m$\texttt{.json} for both the residual and the continuous derivative. Write $P(z)=\sum c_i T_i(2z-1)$, $p(z)=zP(z)$, and $a=s(1-s/(2\pi))$. In this section $p$ denotes a polynomial, distinct from the logarithm in \eqref{eq:k}. Then
\[
 z=(1-\log(2a/\pi))^{-1},\qquad
 G=a(1-p(z)),\qquad
 G'=(1-s/\pi)\big[1-p(z)-z^2p'(z)\big].
\]
Here $G=G_0$ and $z'=z^2 a'/a$. The profile derivative follows from the product rule, with the factor $a$ canceling in $az'$. Since $a$ increases from zero to $\pi/2$ on $[0,\pi]$, $z$ increases from its limiting value zero to one. In particular the bracket in $G'$ tends to one at the vertex. At the other end the prefactor $1-s/\pi$ vanishes. Both facts will be used later when a divided difference approaches a diagonal. The polynomial recursion uses $T_0=1$, $T_1=X$, $T_{k+1}=2XT_k-T_{k-1}$ at $X=2z-1$. Use 600-bit balls for the coefficient arithmetic. For $0\le i<256$ compose the two polynomials $1-p$ and $1-p-z^2p'$ with $z=(i+t)/256$ and evaluate them by interval arithmetic at $t\in[0,1]$. The former lies in $(0.8,2)$ and the latter is positive. As $a/s\in[1/2,1)$, this proves the cone and monotonicity on the half-period. The derivative is strictly positive for $s<\pi$. The factor $1-s/\pi$ has been kept outside the interval test so that the exact zero at $s=\pi$ does not obstruct the strict inequality for the bracket.

The shift in the polynomial evaluation is exact at the level of functions. If $p(z)=\sum_{i=0}^{n} p_i z^i$ and $z_c$ is the chosen center, then
\[
 p(z)=\sum_{j=0}^n p_j^{[c]}(z-z_c)^j,\qquad
 p_j^{[c]}=\sum_{i=j}^n \binom{i}{j}p_i z_c^{\,i-j}.
\]
All coefficients, including the highest powers, are retained as balls. These identities explain how an approximate midpoint can be used to select a shift without affecting the enclosure. One evaluates the translated polynomial on the entire argument ball, whether or not that ball lies in the bin whose center was selected.

\subsection{Independent quadrature of the flux}
Put $y=G(s)$ for the selected profile. The angular integration along a superlevel interval gives
\[
 A=\frac{1}{2\pi}\int_0^\pi e^{-bG}G'
 \left[\pi-s+2\arctan\left(\tanh(G/2)\cot(s/2)\right)\right]\dd s.
\]
Indeed, $G$ increases on the open half-period and its superlevel interval at $y$ runs from $s$ to $\pi$. With $x=\tan(\theta/2)$, the Poisson part of $U$ has primitive $2\arctan(x\coth(y/2))$. To verify this, write the differential as
\[
 \frac{2\sinh y\,\dd x}{(\cosh y-1)+(\cosh y+1)x^2}
 =\frac{2\coth(y/2)\,\dd x}{1+x^2\coth^2(y/2)} .
\]
The integral from $s$ to $\pi$ is therefore
$\pi-2\arctan(\tan(s/2)\coth(y/2))$. For $0<s<\pi$, $y>0$ its value is $2\arctan(\cot(s/2)\tanh(y/2))$. The term 1 in $U$ supplies $\pi-s$. Substituting $y=G(s)$ in the outer height integral gives the formula. This derivation requires only substitution by the increasing $C^1$ function $G$ and never divides by $G'(\pi)$. The bracket lies in $[0,2\pi]$, so the omitted portion $0<s<\pi e^{-45}$ has contribution at most $G(\pi e^{-45})\le2\pi e^{-45}$.

Use $s=\pi e^{-x}$ and integrate $0\le x\le45$. The factor $s$ in the integrator is the absolute Jacobian. For $z_0=\tanh(G/2)\cot(s/2)$ use $2\arctan z_0=(\log(1+\ii z_0)-\log(1-\ii z_0))/\ii$. Each principal logarithm in the complex integration routine receives its analyticity flag, so a complex box crossing a branch cut cannot supply an analytic quadrature bound. The real parts plus the omitted portion give
\begin{center}
\begin{tabular}{@{}cl@{}}
\toprule
$m$ & Enclosure of $A(G)$\\
\midrule
2 & $0.68023987875600034\ \pm 10^{-17}$\\
3 & $0.59624465809202264\ \pm 10^{-17}$\\
4 & $0.58434082489723208\ \pm 10^{-17}$\\
\bottomrule
\end{tabular}
\end{center}
The code also verifies containment in the coarser input ball \texttt{flux}. The center quadrature and the node calculations use translated forms of the same polynomial centered at $(2i+1)/128$, $0\le i<64$. Choosing a shift using an approximate midpoint only changes the representation. Every translated coefficient enclosure contains the coefficients of the same exact polynomial in the indicated coordinate.

\subsection{Sensitivity of the flux to a change of graph}
\begin{lemma}\label{lem:fluxchange}
Let $G,\widetilde G$ be bounded nonnegative measurable heights and suppose that $|G(s)-\widetilde G(s)|\le rs$ on the half-period. Then
\[
 |A(G)-A(\widetilde G)|\le\frac{9\pi}{16}r,
 \qquad |\Omega(G)-\Omega(\widetilde G)|\le\frac{9\pi}{16m}r .
\]
\end{lemma}
\begin{proof}
The flux difference is an oriented integral between the two heights. It is enough to control the kernel on the vertical interval joining them. For $0<s\le\pi/2$ the identity
\[
 (\cosh y-\cos s)^2-\sinh^2 y\sin^2s=(1-\cosh y\cos s)^2
\]
gives $\sinh y/N(s,y)\le1/\sin s\le\pi/(2s)$ for all $y\ge0$. For $\pi/2\le s\le\pi$ use $N(s,y)\ge\cosh y$ to obtain $\sinh y/N(s,y)\le1$. In particular
\begin{equation}\label{eq:suint}
 \int_0^\pi s\sup_{y\ge0} U(s,y)\dd s
 \le \int_0^{\pi/2}(s+\pi/2)\dd s+\int_{\pi/2}^\pi 2s\dd s
 =9\pi^2/8 .
\end{equation}
Using $0<w\le1$ and the length $rs$ in the oriented integral proves the first bound. The second follows from \eqref{eq:H}.
\end{proof}

The identity for the center quadrature used its monotonicity. The last lemma requires only the height difference, so it applies to every member of the ball in $E$.

\section{The observed trace and its analytic continuation}\label{sec:trace}
In this section $G$ is the exact polynomial profile and $H_1(d)=H_G(d,G(d))$. We derive the observed function, integrate the real nodes and prove the domain estimates required for interpolation. Section~\ref{sec:comparison} compares the model with the physical endpoint and transfers these estimates to the residual.

\subsection{From a boundary value to a first-order equation}
Direct integration of the residual at many points would leave both a two-dimensional area integral and a difficult limit at the vertex. Instead write
\[
 \mathcal C(d)=H_1'(d)+bG'(d)H_1(d),\qquad
 V(d)=\frac{H_1(d)}{d^2L(d)},\qquad L(d)=1+\log(\pi/d).
\]
Since $L'(d)=-1/d$, differentiation with respect to $\log d$ gives
\begin{equation}\label{eq:drive}
 dV'(d)+(2-1/L(d)+bdG'(d))V(d)=\frac{\mathcal C(d)}{dL(d)} .
\end{equation}
The coefficient of $V$ is at least one. Thus a bound at one small starting angle propagates towards the midpoint provided the right side is bounded. The initial value will be estimated on an entire interval down to zero. On the rest of the sector the right side is obtained by a one-dimensional boundary integration.

\subsection{Which trace is integrated}
Write $D_\pm=N(s\pm d,G(s)-G(d))$. Before restricting to the graph let $\mathcal L(s,y)=\log N(s-d,y-t)-\log N(s+d,y-t)$. Then $\partial_d W=\partial_s\mathcal L$ at fixed heights. The Leibniz rule gives
\[
 \int_0^{G(s)} e^{-by}\partial_s\mathcal L\,\dd y
 =\frac{\dd}{\dd s}\int_0^{G(s)} e^{-by}\mathcal L\,\dd y
 -e^{-bG(s)}G'(s)\mathcal L(s,G(s)).
\]
At $t=G(d)$ the last term equals $e^{-bG(s)}G'(s)\log(D_+/D_-)$. The side terms vanish by reflection because the two values in $\mathcal L$ agree at $s=0$ and at $s=\pi$. For the vertical contribution to the total derivative the term $-bG'(d)H_1(d)$ from \eqref{eq:vertical} cancels the added term in $\mathcal C$. Excising a disk of radius $\eta$ about the singular point introduces $O(\eta|\log\eta|)$ in the boundary integral. By the vertical identity \eqref{eq:vertical},
\begin{align*}
 H_1'(d)+bG'(d)H_1(d)&=\mathcal C(d),\\
 4\pi\mathcal C(d)
 &=\int_0^\pi e^{-bG(s)}\big[G'(s)\log(D_+/D_-)-G'(d)W\big]\dd s .
\end{align*}
Here $W$ has both heights set to the graph values. Extend the polynomial profile to $(0,2\pi)$ by the same formula, so $G(2\pi-s)=G(s)$. Pairing the two halves, using $G'(2\pi-s)=-G'(s)$, gives the formula actually used in \texttt{probe.py},
\begin{align}
 4\pi\mathcal C(d)&=\int_0^{2\pi} e^{-bG(s)}(G'(s)-G'(d))W_1(s,d)\dd s,\notag\\
 W_1(s,d)&=G(d)+\log N(s,G(s))-\log N(s-d,G(s)-G(d)).\label{eq:body}
\end{align}
For the pairing, fix $0<s<\pi$. Put $P_s=G(d)+\log N(s,G(s))$. Before multiplication by the common weight, the two terms in the full integral are
\begin{align*}
 &(G'(s)-G'(d))(P_s-\log D_-)\\
 &\qquad+(-G'(s)-G'(d))(P_s-\log D_+)\\
 &\quad=G'(s)\log(D_+/D_-)-G'(d)(2P_s-\log D_- -\log D_+).
\end{align*}
The last parenthesis is $W$. No doubling factor remains. The expression on the full period has one moving logarithmic diagonal and two fixed ends. For real $d$ the diagonal term has an integrable limit after multiplication by $G'(s)-G'(d)$, but we retain a logarithmic majorant that also works after continuation.

The data entry \texttt{values} stores enclosures of $\mathcal C(d)/(dL)$ at $d=\pi e^{1-L}$. For a panel $[\alpha,\beta]$ with $n$ nodes, the $j$th node is
\[
 L_j=(\alpha+\beta)/2+(\beta-\alpha)\cos((2j+1)\pi/(2n))/2,\quad 0\le j<n.
\]
The panel list covers $[1,L_*]$ with exact rational endpoints, in increasing panel order and decreasing node order inside each panel.

\subsection{Direct quadrature for the real trace}\label{sec:real}
Set $\epsilon_0=10^{-25}d$. Split $(0,d)$ and $(d,2\pi)$ at their respective midpoints, removing a length $\epsilon_0$ at both ends of each open interval. On each of the four pieces parameterize distance from its singular endpoint as $e^x$ and integrate with the absolute Jacobian $e^x$. Thus even for small $d$ there is no sorting of nearly coincident cuts. Analytic quadrature on the resulting real intervals uses the Acb integrator \cite{Quad}, with branch tests on both logarithms and on the profile coordinate. In particular $N(s,y)$ is evaluated as $2(\sinh^2(y/2)+\sin^2(s/2))$. The procedure checks finiteness and inclusion of zero in the imaginary part.

There are two uses of complex analysis in this step and in the next one. For a \emph{fixed real observer}, the integration routine works in the logarithmic source variable $x$. Its callback is asked to enclose the integrand on real or complex input balls. Whenever the routine requests analyticity, a logarithm must be analytic on the input ball, so the callback propagates that request to each logarithm, including the one defining $z(s)$. A ball spanning a branch cut cannot be accepted as a holomorphic enclosure. Subdivision and quadrature are handled by Acb. The separate \emph{observer} continuation in Section~\ref{sec:lens} treats the full integral, including the four small intervals excluded in this real quadrature. That continuation is needed to control interpolation and is not supplied by the integration routine.

In particular, a half-interval of length $a$ adjacent to $s=s_0$ is integrated with $s=s_0+\sigma e^x$, where $\sigma$ points into the interval. The parameter always runs from $\log\epsilon_0$ to $\log a$. For $\sigma=-1$ reversal of the endpoints compensates for the negative derivative. The four pairs $(s_0,\sigma)$ are $(0,1),(d,-1),(d,1),(2\pi,-1)$, and the lengths are $d/2,d/2,\pi-d/2,\pi-d/2$. The factor $e^x$ is included in each integral. The use of a common absolute omission at all four ends permits a uniform estimate after the division by $dL$.

Here is an explicit omission bound. The coefficient sums $\sum|c_j|<3$ and $\sum j^2|c_j|<8$, checked as rationals, give $|G'|\le1+6+16=23$ on the full period by $|T_j'|\le j^2$ on $[-1,1]$. The latter follows from $|\sin(j\theta)|\le j|\sin\theta|$ by induction. Since $0\le G\le2\pi$, each logarithm of an $N$ in \eqref{eq:body} has absolute value below $6+2\log(\pi/\alpha)$ at circular angular distance $\alpha>0$ (use $2\alpha^2/\pi^2\le N\le\cosh(2\pi)+1$). At each omitted end one distance is $x\in(0,\epsilon_0)$ and the other at least $d/2$. The average of $\log(\pi/x)$ is $1+\log(\pi/\epsilon_0)<124$ since $L\le65$. Also $\log(2\pi/d)<66$. Thus the absolute average of $W_1$ there is less than $7+12+2(124+66)<400$. The sum of the four absolute errors before normalization is bounded by $4\cdot46\cdot400\epsilon_0<10^5\epsilon_0$. This budget is added before division by $4\pi d L$.

\subsection{Endpoint model and transform}\label{sec:model}
We turn to the initial interval required by \eqref{eq:drive}. Here $d$ is exponentially small as a function of $L$. The quantity $a(s)$ in \eqref{eq:candidate} differs from $s$ by a quadratic error. Replacing it by $s$ makes the logarithmic coordinate rational under multiplication of the distance by a positive factor. The cost of that change is tracked in Section~\ref{sec:comparison}.

For $L\ge L_*$ use $\ell=L-\log2$, $w=1/\ell$, $w_*=1/(L_*-\log2)$. In this subsection $w$ is a coordinate. Exponential weights are written out. Let $P(z)$ be the Chebyshev polynomial of Section~\ref{sec:centres} and put
\[
 q(z)=1-zP(z),\qquad p=q(w),\qquad
 c(x)=\frac{2x}{1+x^2},\qquad F_0(z)=\frac{P(z)^2}{1+q(z)^2}.
\]
With $\Delta=e^{-k}$ and $\ell_\Delta=1+\log(\pi/(2\Delta))$, define
\begin{align*}
 B_\Delta&=\int_\Delta^\pi e^{-bG(s)} U(s,G(s))\dd s,\\
 C_\Delta&=B_\Delta-\pi-\ell_\Delta-\int_0^{1/\ell_\Delta} F_0(z)\dd z .
\end{align*}
Write $u=e^v$ and $z_v=w/(1-wv)$. Indeed
\[
 1+\log\frac{\pi}{2du}=\ell-v,\qquad
 (\ell-v)^{-1}=\frac{w}{1-wv}.
\]
The nominal target height in units of $d$ is $p$ and the nominal source height is $u q(z_v)$. The two factors from the area measure are $\dd s=(d\cdot u)\dd v$, and $\dd y_{\rm physical}=d\,\dd y$. Thus dividing the original integral by $d^2$ leaves the factor $u$ in front of the vertical integral. Use the Euclidean vertical column
\begin{align*}
 F_p(u,Q)&=\int_0^{uQ}\bigg[2\log(u^2+y^2)
 -\log\big((u-1)^2+(y-p)^2\big)\\
 &\hspace{38mm}-\log\big((u+1)^2+(y-p)^2\big)
 -\frac{4py}{u^2+y^2}\bigg]\dd y,\\
 J_R(w)&=\int_{-R}^R\left[u F_p(u,q(z_v))-
 (1-p^2)c(q(z_v))\ind_{\{v\ge0\}}\right]\dd v .
\end{align*}
The entry \texttt{model} encloses values of the function below at the same cosine nodes rescaled to $[0,w_*]$.
\begin{equation}\label{eq:model}
 \mathcal M(w)=\frac{A}{m}
 +\frac{2P(w)-wP(w)^2+(1-p^2)\left(C_\Delta+\int_0^w F_0(z)\dd z\right)+J_R(w)}{4\pi}.
\end{equation}

For clarity, the subtraction in this model can be derived algebraically. The quadratic term of the strip kernel at fixed source, with target height $pd$, divided by $d^2$, is
$(1-p^2)\partial_y U+bp^2U$. Integration by parts in $y$ over $s\ge\Delta$ gives a multiple of $B_\Delta-(\pi-\Delta)$ and $b$ times the integral of $e^{-by}U$. Completing the latter integral to the full source produces $A/m$ after division by $4\pi$. On the complementary scale $s=du$, the planar column has leading term $(1-p^2)c(q(z_v))$ after multiplication by $u$. This follows by integrating $2(1-p^2)(1-x^2)/(1+x^2)^2$ in $x=y/u$ from zero to $q(z_v)$. The part subtracted above the diagonal is restored using
\[
 \int_0^{\log(\Delta/d)}c(q(z_v))\dd v
 =\int_w^{1/\ell_\Delta}(z^{-2}-F_0(z))\dd z,
\]
because $c(q)=1-z^2F_0$ and $\dd z_v/\dd v=z_v^2$. Finally $(1-p^2)/w=2P(w)-wP(w)^2$. In full, the terms with a common factor $1-p^2$ before restoration satisfy
\begin{align*}
 B_\Delta-\pi+\int_w^{1/\ell_\Delta}(z^{-2}-F_0(z))\dd z
 &=\frac1w+B_\Delta-\pi-\ell_\Delta-\int_w^{1/\ell_\Delta}F_0(z)\dd z\\
 &=\frac1w+C_\Delta+\int_0^wF_0(z)\dd z .
\end{align*}
Multiplication by $1-p^2$ cancels the apparent pole. This cancellation must be made before placing the model on an ellipse containing zero. These identities explain \eqref{eq:model}. Quantitative bounds on the discarded terms are specified separately below.

\subsection{Direct real integration of the compact model}\label{sec:direct}
The function \texttt{endpoint.py} evaluates $B_\Delta$ with $s=\pi e^{-x}$. It combines the two $F_0$ integrals into $\int_{1/\ell_\Delta}^{w}F_0$ and uses the independently computed flux. For $a>0$ a primitive for $\log(Y^2+a^2)$ is
\[
 J(Y,a)=Y\log(Y^2+a^2)-2Y+
 \frac{a}{\ii}\{\log(a+\ii Y)-\log(a-\ii Y)\}.
\]
Differentiation proves the identity and $J(0,a)=0$. Thus the three logarithms of $F_p$ contribute
\[
 2J(uQ,u)+
 \sum_{a\in\{|u-1|,u+1\}}\big[J(-p,a)-J(uQ-p,a)\big].
\]
The rational term integrates to $-2p\log(1+Q^2)$. Use $v=\pm e^x$ on each side, $-50\le x\le\log R$. The analytic expression for $|u-1|$ is chosen separately on the two real sides, and all logarithms carry branch tests. This avoids a quadrature in the vertical variable.

To bound the removed part $|v|<e^{-50}$, use $0.99<u<1.01$, $0<p,Q<2$ from Section~\ref{sec:centres}, and $uQ<3$. For $|Y|\le3$, $0<a<3$, the positive part of $\log(Y^2+a^2)$ is at most $\log18$. Its negative part is at most $2\max(0,-\log|Y|)$ with integral 4 on $[-1,1]$. Thus each absolute logarithmic integral is bounded by $3\log18+4<13$. Including the compensation and subtracted leading term gives an absolute integrand smaller than 200. The added error is $400e^{-50}$. No discrete maximum is used as a bound between nodes.

\subsection{Complex domains of the profiles}\label{sec:lens}
We now prove the bounds used between observer nodes. For $\eta,c>0$ let
\[
 \mathcal O(\eta,c)=\{s=x+\ii y:0<x<2\pi,\ |y|<\eta\min(x,c,2\pi-x)\}.
\]
We only need the five choices of parameters in the table below. The function $a(s)=s(1-s/(2\pi))$ has positive real part there since
$2\pi\Re a=x(2\pi-x)+y^2$. Also $|a(s)|\le(\pi^2+\eta^2c^2)/(2\pi)$, by maximizing $|s(2\pi-s)|$ at $x=\pi$ for fixed $|y|\le1/2$. Indeed with $u=x-\pi$ the squared modulus is $(\pi^2+y^2)^2-u^2(2\pi^2-2y^2-u^2)$ and $u^2\le\pi^2$. Thus $\Re(1-\log(2a/\pi))>0$, and the graph formula is holomorphic on these convex domains. The following table gives bounds on the entire indicated sets. The last two columns give a stronger bound $H_{\mathrm{loc}}$ on $|G'|$ when the real distance to the nearer end is at most $r$.
\begin{center}
\begin{tabular}{@{}ccccccc@{}}
\toprule
$m$&$\eta$&$c$&$|G'|$&$|\Im G'|$&$H_{\mathrm{loc}}$&$r$\\
\midrule
2&$1/4$&1&2.6&.38& &\\
3,4&$1/2$&1&1.6&.39& &\\
2&2&$1/500$&2.6&.13&1.51&.023\\
2&3&$1/10000$&2.6&.08&1.32&.001\\
3,4&3&$1/500$&2&.08&1.32&.023\\
\bottomrule
\end{tabular}
\end{center}

Here is a precise verification algorithm for these strict inequalities. By reflection and conjugation it suffices to take $0<x\le\pi$, $y\ge0$. The coefficient sums of the power polynomials at radius $.022$ give $|P|<2$, $|P'|<65$ on that disk. For $x\le2^{-75}$, $|s|\le\sqrt{10}\,2^{-75}$ implies $|z|<.022$. The derivative formula in Section~\ref{sec:centres} gives
\[
 |G'-1|\le .044+.022^2(2+.022\cdot65)+10^{-18}<.046 .
\]
For the remaining range start at $a_0=2^{-75}$ and use $a_{i+1}=\min(2a_i,X)$ up to $X=22/7$ or $X=r$. Over $[a_i,a_{i+1}]$ take $[0,\eta\min(c,a_{i+1})]$ in the imaginary coordinate. Evaluate the derivative in Section~\ref{sec:centres} with the entire complex rectangle as input. Shift the full polynomial $zP$ to one of the 128 real bin centers $(2j+1)/256$ or to the complex midpoint of the argument enclosure. The Taylor translations in \texttt{lenses.py} use 650 and 560 bits, respectively, including coefficient enclosures. If a test is undecided, bisect a longest edge, retaining only the part below $\eta$ times the new right endpoint. This retains every point of the lens. Failure to certify at depth 36 stops verification. All rectangles pass.

There are two reasons for retaining complex derivative information throughout this check. A bound on $|G'|$ controls changes of height along the contour. A separate bound on $|\Im G'|$ ensures that a divided difference cannot equal $\pm\ii$, even on a tilted segment. In fact for any chord $[v,s]$ in the domain,
\[
 \frac{G(s)-G(v)}{s-v}=\int_0^1G'(v+\tau(s-v))\dd\tau .
\]
The enclosure therefore applies to the real and imaginary parts separately, including chords ending at zero by a limit. Vertical integration from the real axis now gives
$\Re G(s)\ge(.4-\eta\sup|\Im G'|)\min(x,2\pi-x)>0$. In particular $|e^{-bG}|\le1$.

\subsection{Analytic extension of the trace on the finite panels}
A real observer panel $[\alpha,\beta]$ maps to the closed Bernstein ellipse of parameter 2 with semiaxes $5(\beta-\alpha)/8$, $3(\beta-\alpha)/8$. Set $l=\alpha-(\beta-\alpha)/8$, $h=\beta+(\beta-\alpha)/8$, $\theta=3(\beta-\alpha)/8$ and $D_*=\pi e^{1-l}$. On this ellipse continue $d=\pi e^{1-L}$ and integrate \eqref{eq:body} along the two straight segments from 0 to $d$ and then to $2\pi$. The graph domains are convex. All choices of logarithm below are continued from real positive data. We bound the integral divided by $4\pi d L$. Denote the integrand in \eqref{eq:body} by $A_1(s,d)$. The candidate continuation before normalization is
\[
 \int_0^1 d\,A_1(du,d)\dd u
 +\int_0^1 (2\pi-d)A_1(d+(2\pi-d)u,d)\dd u .
\]
For real $L$ this is an ordinary substitution in each of the two real intervals. To justify the continuation it suffices to prove holomorphy of these parameter integrals and agreement for real $L$. In particular no argument that pushes a singular point across a fixed contour is required.

The main issue is the simultaneous presence of logarithmic zeros at the ends and along $s=d$. For any complex angular and vertical displacements $\alpha,y$ we have
\[
 N(\alpha,y)=2\sinh((y+\ii\alpha)/2)\sinh((y-\ii\alpha)/2).
\]
This factorization distinguishes the zero at zero displacement from the zeros at nonzero multiples of $2\pi\ii$ in the two arguments before division by two. It also keeps the phase of each continued logarithm under control.

\smallskip
\noindent\emph{Panels ending at or below $75/8$.}
Use the first or second row of the table. The routine \texttt{ellipse} checks
\[
 l>.9,\quad h<10,\quad D_*<3.5,\quad \theta<.5,\quad
 \tan\theta<\eta,\quad D_*\sin\theta<\eta\min(1,2\pi-D_*).
\]
Thus $d$ and both open segments lie in the indicated domain. Write $F_\pm(s)=G(s)\pm\ii s$ and $\rho=\min(x,2\pi-x)$. The imaginary parts of $F_+$ and $F_-$ lie in $(0,2\pi)$ and $(-2\pi,0)$, respectively, at distance at least $.19\rho$ from either end. Indeed $|\Im G(s)|\le\eta\sup|G'|\rho\le .8\rho$. Also the divided difference of $G$ along each chord has imaginary part at most $.39$ in absolute value. Hence
$|F_\pm(s)-F_\pm(d)|\ge .61|s-d|$.
The nonzero multiples of $2\pi\ii$ are at distance at least $.19\rho$ from those differences. The same conclusions with target zero hold for the source factors.

For quantitative bounds put $s=du$ or $s=d+(2\pi-d)u$, $0<u<1$. On both segments
\[
 \rho,\ |s-d|\ \ge 10^{-4}u(1-u).
\]
Indeed $\Re d\ge\pi e^{-9}\cos(.5)>.0003$ and $2\pi-\Re d>2$. For example on the second segment with $D_r=\Re d$, the two horizontal distances are $D_r+(2\pi-D_r)u$ and $(2\pi-D_r)(1-u)$ and the displacement has modulus $|2\pi-d|u$. On the first segment they are $D_ru$ and $2\pi-D_ru$, with displacement $|d|(1-u)$. These expressions give the stated common lower bound. Using
$|\sinh(Z/2)|\ge\dist(Z,2\pi\ii\mathbb Z)/\pi$
(which follows by squaring) and the factorization into two hyperbolic sines, each of the two arguments of the logarithms in $W_1$ has modulus at least $10^{-11}u^2(1-u)^2$. The upper bound $e^{25}$ follows from $|G(s)|\le2.6\min(|s|,|2\pi-s|)<10$ in the lens. For phases use for example
\[
 N(s-d,G(s)-G(d))=\tfrac12(s-d)^2(1+J^2)
        \prod_\pm\frac{\sinh Z_\pm}{Z_\pm},
\quad Z_\pm=\tfrac12(F_\pm(s)-F_\pm(d)),
\]
with $J=(G(s)-G(d))/(s-d)$. The coefficient $1+J^2$ lies in the right half-plane. The logarithm of $\sinh Z/Z$ continued from zero on $|\Im Z|<\pi$ has imaginary part bounded by $2\pi$. By evenness take $\Re Z\ge0$ and use $Z-\log2+\log(1-e^{-2Z})-\log Z$, extending by continuity. The angle of the squared segment factor is bounded by $2\pi$ after choosing its sign positive on the real contour. The same argument with target zero handles $N(s,G(s))$. Each log therefore has modulus below $50+2|\log(u(1-u))|$. With total contour length below 11, the integral of $|W_1|$ is below 1400. Consequently
\[
 \frac{5.2\cdot1400}{4\pi(\pi e^{-9})\cdot .9}<10^7 .
\]

\smallskip
\noindent\emph{Remaining panels.}
Use the third row for order two up to $115/8$, the fourth thereafter, and the last row for orders three and four. The tests give $l\ge9$, $\theta\le1.125$, $\tan\theta<\eta$, $D_*<.0011$, $D_*<\eta c$ and $21D_*<r$. Write $D=|d|$ and $H=2\pi-d$, so $|\arg H|<.002$. The first segment stays near zero. On the second, whenever $\rho\le20D$ the distance to the corresponding end is at most $21D$, since $|\Im s|\le D$.

In these neighborhoods use the same quadratic factorization, taking $2\pi-s=v$ at the reflected end. Ordinary divided differences satisfy $|J|\le H_{\mathrm{loc}}$, $|\Im J|\le\sup|\Im G'|$. For the reflected denominator the quotient is, up to sign,
\[
 \frac{G(v)-G(d)}{v-d}\,\frac{Q-1}{Q+1},\qquad Q=v/d .
\]
Here $|\arg Q|\le\theta+.002<\pi/2$. To bound the second factor set $Q=q_0 e^{\ii\varphi}$ with $q_0>0$. Then
\begin{align*}
 \left|\frac{Q-1}{Q+1}\right|^2
 &=1-\frac{4q_0\cos\varphi}{1+q_0^2+2q_0\cos\varphi}\le1,\\
 \left|\Im\frac{Q-1}{Q+1}\right|
 &=\frac{2q_0|\sin\varphi|}{1+q_0^2+2q_0\cos\varphi}
 \le\frac{|\sin\varphi|}{1+\cos\varphi}.
\end{align*}
The last ratio is $\tan(|\varphi|/2)$. The imaginary part of the product is bounded using
$|\Im(AB)|\le |A||\Im B|+|\Im A||B|$. The program verifies $H_{\mathrm{loc}}\tan((\theta+.002)/2)+\sup|\Im G'|<.95$. Thus $\Re(1+J^2)>.097$ and $|1+J^2|<3.3$ also in the reflected case. All local $\sinh Z/Z$ arguments have $|Z|<.1$, so the power series bounds $|\log(\sinh Z/Z)|<.01$. These factorizations exclude every local zero except the prescribed endpoints and diagonal.

For use in the following integral estimate note that each nonsingular factor $1+J^2$ lies in the right half-plane, has modulus between $.097$ and $3.3$, and consequently has principal log of modulus less than 4. For $N(s,G(s))$ the factorization uses the chord to zero at the first end and to $2\pi$ at the other. The logarithm of a product may throughout be represented as the sum of the continued logarithms because both expressions agree at real arguments.

On $s=du$ the powers of $d$ in the log difference cancel. The resulting bound is $20+2|\log u|+2|\log(1-u)|$ for $|W_1|$. On the second segment take $Q=(s-d)/d$ at the first end, $Q=v/d$ at the other. The squared-distance ratio contributes at most $2\log(1+1/|Q|)+\pi$, since $\Re Q>0$. Indeed the remaining distance ratio up to inversion and sign is $1+Q^{-1}$, whose real part exceeds one. Its logarithm has real part between zero and $\log(1+|Q|^{-1})$ and its argument has absolute value at most $\pi/2$. Squaring the ratio produces the preceding bound. Thus the near-source integral of $|W_1|$ is bounded by
\[
 D[24+2\{22(20+\pi)+2(23\log23-22\log22)\}]<1200D ,
\]
using arclength $D\,\dd|Q|$ and $|Q|\le22$. In this computation
$\int_0^{22}\log(1+1/t)\dd t=23\log 23-22\log 22$.

Elsewhere $\rho\ge20D$. On the path $Z_\pm=G(s)-\tau G(d)\pm\ii(s-\tau d)$, $0\le\tau\le1$, the imaginary parts differ from $\pm x$ by at most $(2.6+1.51+1)D$. Thus $|\sinh(Z_\pm/2)|\ge .74\rho/\pi$ and $|\coth(Z_\pm/2)|\le1+5/\rho$. Starting at zero target difference in $W_1$, differentiation in $\tau$ bounds $|W_1|\le 18D(1+1/\rho)$. In fact the derivative costs at most
$D[1.51+(1.51+1)(1+5/\rho)]$ by differentiating the two factors separately. Arclength is at most $1.001\dd x$. The far integral is thus at most
$18.018D[2\pi+2\log(\pi/(20D))]<60D\Re L$ since $\log(\pi/D)=\Re L-1$. Since $|G'(s)-G'(d)|\le 4.11$, we obtain an upper bound
$4.11(1200/9+60)/(4\pi)<400$.

For each fixed open segment parameter the logarithmic arguments are nonzero and holomorphic on a simply connected neighborhood of the ellipse. In the small-distance estimates the local factorizations and the far continuation both agree with the real logs. More explicitly one can decrease $|\Im L|$ to zero holding $\Re L$ and the segment parameter fixed. In the far estimate the margin for $\rho$ may then be reduced from $20D$ to $19D$ since $x$ changes by at most $D$. In a local estimate the same path stays within $21D$ of the corresponding end since the real distance increases by at most $D$ and the modulus of either end displacement is bounded by the real starting distance plus $D$ by the segment formulas. Thus the estimates use the same branch. For a fixed panel, $|d|$ and $|2\pi-d|$ are bounded above and below by positive constants. Thus the near-end logarithms, expressed in either fixed segment parameter $u$, admit an integrable majorant $C(1+|\log u|+|\log(1-u)|)$ independent of $L$ in a neighborhood of that panel. In the far region $1/\rho$ is bounded there as well, since $\rho\ge20|d|$. The constants used for this local domination may depend on the panel. The preceding quantitative bounds on the panel itself are uniform over all panels in their respective groups. Morera's theorem and Fubini now give holomorphy across every panel, including its real endpoints. All containment tests have slack for a slightly larger neighborhood.

\subsection{The compact model on its ellipse}
The closed ellipse of parameter $3/2$ on $[0,w_*]$ lies in the disk with diameter $[-w_*/24,25w_*/24]$. Denote these endpoints by $l,h$. For $|v|\le R$ the map $w\mapsto z_v=w/(1-vw)$ takes the disk to one with real center, since $Rh<1$. Its two real endpoints increase in $v$, their derivatives being their squares. Hence the single disk with diameter
\[
 [l/(1+Rl),\, h/(1-Rh)]
\]
contains all images. The full polynomial translated to its center gives $|P|<2$, $|P'|<10$ by taking sums of absolute coefficients times powers of its radius. The routine \texttt{lenses.py} checks these bounds and the upper endpoint $<.045$. The real interval to $1/\ell_\Delta$ is needed only for the constant $C_\Delta$, for which real bounds suffice. On the complex model we have $|w|<.022$, $|z_v|<.045$, $|p-1|<.044$, $|Q-1|<.09$ with $Q=q(z_v)$, and $|q'|\le2.45$.
For $u=e^v$ and $v\ne0$,
\[
 \left|\frac{uQ-p}{u-1}-1\right|
 \le .09+\frac{2.45(.022)^2}{1-30(.022)}
             \left|\frac{v}{e^v-1}\right| < .20 .
\]
Indeed
\[
 \frac{uQ-p}{u-1}-1=(Q-1)+\frac{Q-p}{u-1},\qquad
 Q-p=\int_{[w,z_v]}q'(z)\dd z,\qquad
 z_v-w=\frac{w^2 v}{1-wv}.
\]
The integrating chord lies in the common image disk. For $v>0$ the last absolute quotient $|v/(e^v-1)|$ is at most one, and for $v=-t<0$ it is $t/(1-e^{-t})\le1+t\le31$. The estimate persists at zero by continuity.

For $u\le4$ continue the primitive in Section~\ref{sec:direct} by writing $\log(Y^2+a^2)$ as $\log(a+\ii Y)+\log(a-\ii Y)$. In $J(uQ,u)$ the factors have real part at least $.91u$. For $a=|u-1|$ at the upper endpoint $Y=uQ-p$, the last estimate gives real part at least $.8|u-1|$. At the lower endpoint $Y=-p$, the imaginary parts have magnitude at least $.956$. For $a=u+1$ the upper factors have real parts at least $.91(u+1)$, and the lower ones again have nonzero imaginary parts. All logs here are principal continuations of the real-observer formulas. The single parameter $v=0$ may be omitted. The primitive is bounded there in the limit because each incident factor $z\log z$ tends to zero. In detail,
\[
 J(Y,a)=-\ii(a+\ii Y)\log(a+\ii Y)+\ii(a-\ii Y)\log(a-\ii Y)-2Y .
\]
All factors have modulus less than 11 and $|Y|<6$, hence $|z\log z|\le |z|(|\log|z||+\pi)<62$. Including $-2p\log(1+Q^2)$, the full column has modulus below 2000. The quotient $c(Q)$ is bounded by 3 since $\Re(1+Q^2)>1$.

For $u\ge4$ set $\epsilon=1/u$, and in the real-observer integral substitute $y=uQ\xi$, $0\le\xi\le1$. Write
\[
 N_0=1+Q^2\xi^2,\qquad a_\pm=\frac{-2pQ\xi\pm2}{N_0},
 \qquad D_0=\frac{1+p^2}{N_0},\qquad z_\pm=\epsilon a_\pm+\epsilon^2D_0 .
\]
Then $u F_p=u^2 Q\int_0^1\sum_\pm[-\log(1+z_\pm)+\epsilon a_\pm]\dd\xi$.
To verify the cancellation, divide the two shifted quadratic arguments by $u^2N_0$. Their quotients are precisely $1+z_\pm$. The two unshifted logarithms therefore cancel the common logs. Also $\epsilon(a_++a_-)=-4\epsilon p Q\xi/N_0$, which is the compensation after the substitution. This proves the formula for the real column and provides the expression for continuation. Since $\Re N_0\ge1+.81\xi^2$, we have $|a_\pm|<3$ (expand $3(1+.81\xi^2)-2-2(1.044)(1.09)\xi>0$) and $|D_0|<2.1$. Thus $|z_\pm|<.89$. The power series bound $|\log(1+z)-z|\le |z|^2/(2(1-|z|))$ gives $|uF_p|<150$. This proves holomorphy under the real $v$ integral by uniform domination. For the constant $B_\Delta$ use $U\le3\pi/s$, so $B_\Delta<300$. On the real integration range for $F_0$ use $|P|\le3$. Its integral to a complex endpoint $w$ is holomorphic since $\Re(1+q^2)>1$ on the disk. Finally $A<1/b\le2$. Even bounding $|uF_p|$ by 8000 throughout $[-R,R]$, the sum of these bounds in \eqref{eq:model} gives $|\mathcal M|<10^6$. The strict disk and phase bounds hold on a neighborhood of the closed ellipse.

\section{From the compact model to the physical residual}\label{sec:comparison}
Use the parameters
\begin{center}
\begin{tabular}{@{}crrrr@{}}
\toprule
$m$&$L_*$&$k$&$R$&Model nodes\\
\midrule
2&65&30&30&128\\
3&60&30&25&112\\
4&50&23&20&96\\
\bottomrule
\end{tabular}
\end{center}
They give $\log(\Delta/d_*)=L_*-1-k-\log\pi>R$, where $d_*=\pi e^{1-L_*}$. For $d=\pi e^{1-L}$, $L\ge L_*$, we prove
\begin{equation}\label{eq:phys}
 \left|\frac{H_1(d)}{d^2}-\mathcal M(w)\right|
 \le 24\Delta+50000d+200d/\Delta+1000dL+32e^{-R}/(4\pi).
\end{equation}

The comparison concerns the value $H_1/d^2$. Only after obtaining \eqref{eq:phys} will we divide by the extra logarithm $L$ in $V$. There are three scale ranges. On $s\ge\Delta$ a Taylor expansion of the strip kernel is uniform. On $4d\le s\le\Delta$ we use cancellation in a planar kernel. On $0<s<4d$ the singularity is retained and estimated by integration. The inequality in the preceding paragraph places the entire model window $e^{-R}\le s/d\le e^R$ inside the second and third ranges.

\subsection{Changing the target and expanding the outer region}
Define $\ell_s=1+\log(\pi/(2s))$ and $\widetilde G(s)=s q(1/\ell_s)$ for $s\le\Delta$. There $1/\ell_s<.041$, $|P|\le3$, $|q'|\le3+16(.041)<4$ by Section~\ref{sec:real}. The two logarithmic denominators differ by $-\log(1-s/(2\pi))\le s/\pi$, hence
\[
 |G(s)-\widetilde G(s)|\le
 \{1.13/(2\pi)+4(.041)^2/\pi\}s^2<s^2 .
\]
Both profiles are between $.8s$ and $1.2s$ there. In particular $|\widetilde G(d)-G(d)|\le d^2$, $\widetilde G(d)=pd$ and $|p-1|\le .044$. For every intermediate target height the bounds for $W,K$ in Section~\ref{sec:mod} apply since they used only the upper cone. The bounds for the absolute values also hold uniformly for $0\le y\le G(s)$ in the area kernel. Thus $|B(d,t)|\le(145+66L)d/(4\pi)$ and $|H(d,t)|\le 2(370+180L)d^2/(4\pi)$. For the second estimate integrate the uniform bounds for $|K|$ over a column of height at most $2s$. For the first use only $W$ at the top of each column. With $d<1$, $L\ge1$ and $b\le1$ these give
\[
 \left|\frac{H(d,G(d))-H(d,pd)}{d^2}\right|
 \le\frac{|G(d)-pd|}{d^2}\sup_{t\text{ between }G(d),pd}(|B(d,t)|+b|H(d,t)|)
 \le1000dL.
\]
Only the target height changes in this step. The source profile is still $G$.

Set $t=pd$, $K_0=W-2tU$. Then $H=(4\pi)^{-1}\int_G e^{-by}K_0+A(t-h(t))$. To check the identity, integrate the difference $2(t-h(t))U$ with the weight $w$ and use \eqref{eq:H}. Since $|h'''(t)|=b^2e^{-bt}\le1$ for $t\ge0$,
\[
 \left|A\,\frac{t-h(t)}{d^2}-\frac{Abp^2}2\right|
 \le A\,p^3d/6<2d.
\] On $s\ge\Delta>4d$, the mixed terms cancel in the two shifts. Write $P_0(s,y)=\log N(s,y)$ to distinguish this logarithm from the scalar $p=q(w)$. The two pure quadratic terms are $-d^2(P_0)_{ss}-t^2(P_0)_{yy}$. By harmonicity and $(P_0)_{yy}=\partial_y U$ this gives
\[
 K_0=(d^2-t^2)\partial_y U+\mathcal E,\qquad
 |\mathcal E|\le100d^3/s^3 .
\]
For this bound the two displacements have length below $1.46d$, their intermediate angular distance is at least $3s/4$, and Section~\ref{sec:mod} gives a third derivative bound $10\pi/(.75s)^3$. Integrating the remainder with $G(s)\le2s$ costs at most $200d/\Delta$ after division by $d^2$, even before the factor $1/(4\pi)$. In the quadratic term the integration by parts at fixed $s$ is
\[
 \int_0^{G(s)}e^{-by}\partial_yU(s,y)\dd y
 =e^{-bG(s)}U(s,G(s))-1+b\int_0^{G(s)}e^{-by}U(s,y)\dd y .
\]
The lower boundary term equals $-1$ for every $s\ge\Delta>0$. Integration in $s$ therefore gives
\[
 B_\Delta-\pi+\Delta + b\int_{G,\ s\ge\Delta} e^{-by}U .
\]
Extending the last area integral to the full source and dropping $\Delta$ costs less than $3\Delta$ after division by $4\pi$ and multiplication by $1-p^2$, since $\int_0^{G(s)}U\dd y\le6\pi$ by Section~\ref{sec:mod} and $|1-p^2|<.09$. The full term and the compensation combine to
$bA(1-p^2)/2+bAp^2/2=A/m$.

\subsection{Replacing the local column}
For $s\le\Delta$ replace each strip logarithm by $\log((s^2+y^2)/2)$ with the appropriate shifts, and its gradient in $U$ by the corresponding gradient. Denote the resulting kernel by $K_E$. The regular part is $2\Re\log(\sinh(z/2)/(z/2))$, $z=y+\ii s$. On $|z|\le1$ its modulus is below $.1$ by the power series, so its second directional derivatives have norm below 2 on $|z|\le .1$ by Cauchy's estimate. For instance, the power series of $\sinh(z/2)/(z/2)$ differs from $1$ by at most $2\sinh(1/2)-1<.043$ on the unit disk. Twice the modulus of its analytic logarithm is bounded by $-2\log(1-.043)<.1$. A Cauchy circle of radius $.8$ suffices for the derivative estimate. The constant and first-order terms cancel in $K_0-K_E$. Thus $|K_0-K_E|\le5d^2$ and the integrated error divided by $d^2$ is at most $5\Delta^2$.

For $s\ge4d$ the planar kernel satisfies $|K_E|\le4d^2/s^2$. Indeed its quadratic term is $2(d^2-t^2)(s^2-y^2)/(s^2+y^2)^2$ and its remainder is at most $12d^3/s^3$ since the third derivatives of the planar logarithm have norm at most $4/(.75s)^3$. In particular
\[
 \frac{1}{d^2}\int_{4d}^{\Delta}\int_0^{G(s)}
        |e^{-by}-1|\,|K_E|\dd y\dd s
 \le\int_{4d}^{\Delta}\frac{4}{s^2}\frac{(1.2s)^2}{2}\dd s
 \le3\Delta ,
\]
using $|e^{-by}-1|\le y$. Replacing the upper graph by $\widetilde G$ costs at most $4\Delta$ by the thickness bound $s^2$.

For $s=du\le4d$, $0<y=dY\le1.2du$, the expression inside the planar column in Section~\ref{sec:trace} is bounded in absolute value by
\[
 M_0(u)=30+6|\log u|+2|\log|u-1||+5/u .
\]
Indeed use the lower bounds $u^2,(u-1)^2,(u+1)^2$ inside the three logarithms, the upper bound 64, and $Y/(u^2+Y^2)\le1/(2u)$. The integral $\int_0^4 u^2M_0(u)\dd u$ is below 3000. For instance the constant and reciprocal terms contribute 680, the log of $u$ uses $\int_0^1|\log u|\dd u=1$ and $\log4$ beyond 1, and the translated log uses $u^2\le16$ and $\int_0^4|\log|u-1||\dd u<5$. The weight and graph replacements on this region together cost at most $(1.2^2/2+1)3000d$ in the normalized integral. These bounds, with the outer compensation error, fit within $24\Delta+50000d$.

\subsection{Truncation of the model integral}
After the replacements, scale $s=de^v$ and subtract the leading column for $v\ge0$ as in Section~\ref{sec:model}. The exact restoration integral in Section~\ref{sec:model} produces $C_\Delta$ and $\int_0^w F_0$ in \eqref{eq:model}. To see precisely which terms are discarded, put $V_+=\log(\Delta/d)$ and
\[
 j(v)=uF_p(u,q(z_v))-(1-p^2)c(q(z_v))\ind_{\{v\ge0\}}.
\]
Before truncating, the normalized local column with its leading coefficient removed is $\int_{-\infty}^{V_+}j(v)\dd v$. The model retains $\int_{-R}^R j(v)\dd v$. The difference is the sum over $(-\infty,-R)$ and $(R,V_+)$. In particular there is no evaluation of $z_v$ beyond $V_+$, where extrapolation of the planar profile would eventually encounter a pole. It remains to estimate these two tails. On $v>R$ the quadratic term integrated to $u q(z_v)$ gives $(1-p^2)c(q(z_v))$ after multiplication by $u$. The planar remainder above contributes at most $12(1.2)e^{-v}$, integrated up to $\log(\Delta/d)$. For $v<-R$ use $u=e^v$ and $1.2u^2 M_0(u)$, giving an integral at most
\[
 6e^{-R}+1.2\int_R^\infty (32+6v)e^{-2v}\dd v<7e^{-R}
\]
since $R\ge20$. The sum is less than $32e^{-R}$. Restoring $1/(4\pi)$ proves \eqref{eq:phys}.

\subsection{Interpolation and transfer}
The proof up to this point supplies three separate ingredients for interpolation. The real integrals give enclosures at the nodes. The contour argument supplies a holomorphic function agreeing there. A uniform bound on the boundary of each ellipse controls the unresolved high coefficients. In the table, a pair $a\times n$ means $a$ contiguous panels with $n$ observations per panel. The split between the two columns of panels is $L=75/8$.
\begin{center}
\begin{tabular}{@{}cccc@{}}
\toprule
$m$ & Majorant $10^7$ & Majorant $400$ & Real trace nodes\\
\midrule
2 & $16\times72$ & $19\times56$ & 2216\\
3 & $10\times64$ & $17\times44$ & 1388\\
4 & $10\times64$ & $6\times64$ and $8\times44$ & 1376\\
\bottomrule
\end{tabular}
\end{center}
Each real trace panel uses $\rho=2$. The model takes a single panel with $\rho=3/2$ and majorant $10^6$ for each $m$.

\begin{lemma}[Chebyshev interpolation with enclosed observations]\label{lem:interp}
Let a function $f$ on $[-1,1]$ be holomorphic in a neighborhood of the closed Bernstein ellipse with parameter $\rho>1$, with $|f|\le B$ there. Suppose $f(x_j)$ is contained in a real interval $I_j$ for $x_j=\cos\theta_j$, $\theta_j=(2j+1)\pi/(2n)$, $0\le j<n$. Compute intervals
\[
 C_0=\frac1n\sum_{j=0}^{n-1} I_j,\qquad
 C_k=\frac2n\sum_{j=0}^{n-1}I_j\cos(k\theta_j),\quad 1\le k<n .
\]
Let $c_k$ be the corresponding coefficients with exact function values. If $D$ bounds the absolute value of $\sum_{k<n}c_k\cos(k\theta)$ on $[0,\pi]$, then
\[
 \sup_{[-1,1]}|f|\le D+\frac{4B\rho^{1-n}}{\rho-1}.
\]
One may take $D=\sum_{k<n}\sup_{t\in C_k}|t|$.
\end{lemma}
\begin{proof}
For $1\le l<2n$ the finite trigonometric sum satisfies
\[
 \sum_{j=0}^{n-1}\cos(l\theta_j)
 =\frac{\sin(l\pi)}{2\sin(l\pi/(2n))}=0 .
\]
The identity follows by multiplying each cosine by the denominator and telescoping the resulting difference of sines. Apply it with $l=|k-k'|$ and $l=k+k'$ in the product-to-sum formula, using the value $n$ at $l=0$. The $n$ cosine columns of orders $0,\ldots,n-1$ are orthogonal, with squared lengths $n$ for the constant and $n/2$ for the others. The coefficients $c_k$ therefore give the unique polynomial $I_nf=\sum_{k<n}c_kT_k$ interpolating the data.

For the error let $g(z)=f((z+z^{-1})/2)$. This is holomorphic on an annulus containing $\rho^{-1}\le|z|\le\rho$. If $a_k$ are its Laurent coefficients, $g(z)=g(1/z)$ gives $a_{-k}=a_k$. Cauchy's formula on the outer circle gives $|a_k|\le B\rho^{-k}$ for $k\ge0$. On the unit circle,
\[
 f(\cos\theta)=a_0+2\sum_{k\ge1}a_k\cos(k\theta).
\]
The series is absolutely and uniformly convergent. The interpolant is linear in finitely many evaluations, so it may be applied termwise.

For $k=2nq+r$ with $0\le r<2n$ we have $\cos(k\theta_j)=(-1)^q\cos(r\theta_j)$. If $r=n$ all these values vanish. If $n<r<2n$, then
$\cos(r\theta_j)=-\cos((2n-r)\theta_j)$.
Thus $I_nT_k$ is zero or a signed Chebyshev polynomial of degree less than $n$, and in particular $\|I_nT_k\|_\infty\le1$. The terms of degree less than $n$ have zero interpolation error. Summing the remaining errors gives
\[
 \|f-I_nf\|_\infty\le
 2\sum_{k=n}^{\infty}|a_k|\|T_k-I_nT_k\|_\infty
 \le 4B\sum_{k=n}^\infty\rho^{-k}
 =\frac{4B\rho^{1-n}}{\rho-1}.
\]
The claimed choice of $D$ follows from $c_k\in C_k$ and $|T_k|\le1$.
\end{proof}

For the third panel at $m=3$, cancellations make a more direct polynomial norm useful. Take $K=512$ and $\vartheta_l=l\pi/K$, $0\le l\le K$. With $M_k=\sup_{t\in C_k}|t|$, another valid bound is
\[
 D'=\max_{0\le l\le K}
   \sup\left|\sum_{k<n} C_k\cos(k\vartheta_l)\right|
       +\frac{\pi}{2K}\sum_{k<n}kM_k.
\]
The supremum in this formula is over the indicated interval enclosure. Every angle is within $\pi/(2K)$ of a test angle, and the absolute derivative of the trigonometric polynomial is bounded by $\sum kM_k$. Thus the code can use the smaller of $D'$ and $\sum M_k$ before adding the interpolation error. This extra grid controls an explicit polynomial with bounded derivative. The analytic estimate of Lemma~\ref{lem:interp} still controls the difference from the trace.

For interval data one applies this statement to the unknown exact real values. The interval cosine transform encloses their exact interpolant because each coefficient is a linear combination of these values with enclosed trigonometric coefficients. The tail bound above is then added only once. As an example, on the first panel for $m=2$ the endpoints are $1$ and $6/5$, $n=72$, and the analytic allowance is $4\cdot10^7/2^{71}<1.695\cdot10^{-14}$. The sum of the magnitudes of the coefficients using the supplied intervals is below $3.64\cdot10^{-14}$. Even this short panel therefore needs an explicit allowance between nodes. Add this to the polynomial estimate on each panel. For the endpoint multiply the resulting model bound by $w_*\ge 1/L$ and add the right side of \eqref{eq:phys} at $d_*,L_*$ divided by $L_*$. Each normalized term is maximized there. Indeed $d$ is decreasing in $L$, the factors $\Delta,R$ are fixed, and the term with $dL$ becomes $1000d$ after division.

\subsection{Endpoint error account}
The following table separates the numerical bound for the interpolated model from the analytic comparison. Each entry is an upper bound in units of the scale shown in the second column, after division by $L$ or multiplication by $w_*$ as appropriate. We use $d=d_*$ and $L=L_*$. The last column collects $(50000d+1000dL)/L$.
\begin{center}
\small
\begin{tabular}{@{}ccccccc@{}}
\toprule
$m$ & Scale & Model & $24\Delta/L$ & $32e^{-R}/(4\pi L)$ & $200d/(\Delta L)$ & Other\\
\midrule
2 & $10^{-15}$ & .68 & 34.56 & 3.67 & 16.58 & .001\\
3 & $10^{-12}$ & .248 & .0375 & .590 & 2.664 & .0001\\
4 & $10^{-10}$ & .034 & .493 & 1.050 & .643 & .0001\\
\bottomrule
\end{tabular}
\end{center}
For instance the fourth-order tail coming from the finite model window exceeds each of the two principal geometric errors. This accounts for the use of the larger endpoint bound at that order. The row sums of these outward bounds are $55.491$, $3.5396$ and $2.2201$ in their respective units. They fit within the endpoint allowances in the table below.

Finally put $x=\log d$ and $V=H_1/(d^2L)$. Differentiation gives
\[
 V_x+\left(2-L^{-1}+bdG'(d)\right)V=\mathcal C(d)/(dL).
\]
The coefficient $a(x)$ in parentheses is at least 1 by Section~\ref{sec:centres}. If both the forcing on $[d_*,\pi]$ and $|V(d_*)|$ are bounded by $Y$, the integrating factor gives for $x\ge x_*=\log d_*$
\[
 |V(x)|\le Y e^{-\int_{x_*}^x a}+
 Y\int_{x_*}^x a(t)e^{-\int_t^x a}\dd t=Y.
\]
The two bounds combine by their maximum. The full real-node calculation with the proved remainder estimates gives the following outward upper bounds.
\begin{center}
\begin{tabular}{@{}crrcc@{}}
\toprule
$m$&Panels&Trace nodes&Finite forcing&Endpoint residual\\
\midrule
2&35&2216&$2.03\cdot10^{-13}$&$5.56\cdot10^{-14}$\\
3&27&1388&$1.91\cdot10^{-10}$&$3.55\cdot10^{-12}$\\
4&24&1376&$1.83\cdot10^{-10}$&$2.23\cdot10^{-10}$\\
\bottomrule
\end{tabular}
\end{center}

\section{Half-line kernels and interval averages}\label{sec:projection}
We prove the bound used in the Newton argument. The program \texttt{continuous.py} starts from the same profile $G$ as the trace calculation. It regenerates the operator, including every row estimate. There is no input matrix or library of precomputed observation bounds.

\subsection{The equation on a half-line}
We first distinguish two types of estimate for this problem. If the derivative were a finite matrix, a single approximate inverse with small residual would give a norm bound for the exact inverse. For an integral operator an additional question is how the action on functions of mean zero in every cell is controlled. Such functions may have supremum norm one even on a very fine mesh. The decomposition in Section~\ref{sec:inverse} retains that action in a remainder on the original function space. In particular no uniform approximation of the unit ball of continuous functions by step functions is assumed.
Put $x=\log(\pi/d)$, $y=\log(\pi/s)$, $t=G(d)$, $Y=G(s)$, and write $W,K$ with both heights set to these graph values. Write
\begin{align}
 B(x,y)&=e^{-bY}(s/d)W,\qquad V(x,y)=e^{-bY}(s/d)^2 K,\notag\\
 B(x)&=\int_0^\infty B(x,y)\dd y,\qquad
 (Vf)(x)=\int_0^\infty V(x,y)f(y)\dd y .\label{eq:BV}
\end{align}
In particular $B(x)=4\pi B_G(d)/d$ in the notation of Section~\ref{sec:strip}. The change of measure is $|\dd s|=s\dd y$. The equation $\D_G f=h_0$ becomes
\begin{equation}\label{eq:lin}
 B(x) f(x)-Vf(x)=-4\pi(1+x)h_0(x).
\end{equation}
For example, writing $s=\pi e^{-y}$ and reversing the limits gives
\[
 \int_0^\pi w(G(s))K(d,t;s,G(s))\,s f(s)\dd s
   =d^2\int_0^\infty V(x,y) f(\pi e^{-y})\dd y .
\]
Similarly $\int_0^\pi w(G(s))W(d,t;s,G(s))\dd s=d B(x)$. Multiply \eqref{eq:operator} by $-4\pi L(d)$ and use $L(d)=1+x$ to get \eqref{eq:lin}. The sign in front of $V$ in that equation is negative.

More precisely the assignment $f\mapsto[x\mapsto f(\pi e^{-x})]$ is an isometric isomorphism from $E$ onto $C_0([0,\infty))$, the continuous functions tending to zero at infinity. Its inverse uses $x=\log(\pi/d)$ for $d>0$ and assigns zero at $d=0$. Continuity at the origin is exactly the condition on the limit at infinity. We use the same symbol for a function and its image after this change of variable. We first solve on bounded Borel functions with the pointwise supremum norm, a Banach space under uniform convergence. This permits jumps in auxiliary step functions. Logarithmic singularities in an integrand may be assigned arbitrary finite values on the null set of source points concerned.

By Section~\ref{sec:mod}, $|B(x)|/(1+x)$ and $\int|V(x,y)|\dd y/(1+x)$ are uniformly bounded. The kernels are jointly Borel measurable after choosing finite values on their singular sets. Integration against a bounded Borel function therefore gives a Borel function, for example by truncating the kernels in value and in the source variable and passing to the limit. Although the right side in \eqref{eq:lin} may grow with $x$, the divided equation of Section~\ref{sec:inverse} has bounded coefficients and right side.

\subsection{Two estimates for unbounded regions}\label{sec:large}
There are two separate reasons for an infinite integration domain. With the observer in the finite grid, the missing columns are at large $y$, so the source is much closer to the vertex than the observer. With the observer itself at large $x$, one must integrate over \emph{all} $y$, including the moving diagonal. The first estimate below is used only in the former case.
First suppose $y-x\ge D\ge16$. Then $s/d=e^{x-y}\le e^{-16}$. The three logarithms in $W$ have the same additive constant after removal of $\log(d^2/2)$. For the source logarithm the absolute remainder is at most $12+2(y-x)$, and for each shifted one at most 12. Indeed the angular distances of the latter are between $d/2$ and $2d$, the heights have magnitude at most $2\pi$, and the elementary bounds in Section~\ref{sec:mod} apply. Using $2t<13$, $U\le3\pi/s$ and $h(t)\le 2d$ gives, separately for $B$ and $V$,
\begin{equation}\label{eq:farcut}
 \int_{x+D}^\infty |B(x,y)|\dd y,\quad
 \int_{x+D}^\infty |V(x,y)|\dd y
 \ \le (120+4D)e^{-D}.
\end{equation}
Indeed if $k=s/d=e^{x-y}$, the logarithmic comparison gives $|W|\le61+4(y-x)$. In $V$ the term added by compensation is bounded by
$2k^2 h(t)U\le 2k^2(2d)3\pi/s=12\pi k$.
Since $k^2\le k$, both absolute integrands are at most
$e^{x-y}(61+4(y-x)+12\pi)$. The integral from $x+D$ to infinity equals $e^{-D}(65+4D+12\pi)$ for this majorant, which implies \eqref{eq:farcut}.

For all $x\ge64$ we claim
\begin{equation}\label{eq:farobs}
 B(x)\ge 4\pi(1+x)/20,\qquad
 B(x)^{-1}\int_0^\infty |V(x,y)|\dd y\le4/5 ,
 \qquad \int_0^\infty |V(x,y)|\dd y=O(1).
\end{equation}
On $s\le4d$, $z(s)\le1/(1+x-\log8)$ and $|P(z)|\le2$, $|P'(z)|\le65$ by the polynomial check of Section~\ref{sec:trace}. Thus $G(s)/s$ and $h(t)/d$ lie in $[.96,1.04]$ and $|G'(s)-1|\le .05$, by the formula in Section~\ref{sec:centres}. Here $0\le t-h(t)\le t^2/2$. Also $|1-(t/d)^2|\le4.2/x$, since $z(d)<1/x$ and $d/(2\pi)=e^{-x}/2$. Put $u=s/d$, $p=t/d$, $q=Y/s$ and $j=(Y-t)/(s-d)$. In $p(s,Y)$ the quadratic part of $2N/d^2$ equals $u^2(1+q^2)$. In the shifted logarithms the corresponding quadratic parts are $(u-1)^2(1+j^2)$ and $(u+1)^2+(uq-p)^2$. The first follows from the mean value theorem applied to the real profile, so $|j-1|\le .05$ on this region, even in the diagonal limit. Factoring the two angular diagonals gives
\begin{align*}
 W={}&4\log u+2\log(1+q^2)-2\log|u-1|-\log(1+j^2)\\
     &-\log((u+1)^2+(uq-p)^2)+e,\qquad |e|<10^{-6}.
\end{align*}
The error includes $2t$ and the three periodic corrections. Each correction to a logarithm is $2\log|\sinh z/z|$ with $|z|<10d$, hence below $400d^2$ in magnitude by the power series. Likewise $sU=s+2q/(1+q^2)+O(s^2)$ belongs to $[.99,1.01]$. For the last estimate use $|\sinh Y/Y-1|\le Y^2$ and $|2N(s,Y)/(s^2+Y^2)-1|\le 4s^2$ for these heights.

The measure after scaling must also be changed. Since $u=e^{x-y}$, we have $|\dd y|=\dd u/u$ in increasing $u$. Thus the two relevant absolute integrals on $s\le4d$ are bounded respectively by
\[
 \int_0^4 |W|\dd u,\qquad
 \int_0^4 |uW-2(h(t)/d)sU|\dd u .
\]
The factors of $u$ prevent a divergence at $u=0$. The routine \texttt{corner\_tail} substitutes the full stated intervals into $W$ and $uK=uW-2(h(t)/d)sU$ over $[k/1024,(k+1)/1024]$, $0\le k<4096$. Omitting $k=0,1023,1024$ the absolute integrals are below 9 and 6. On the three omitted intervals we have
$|W|\le 12+4|\log u|+2|\log|u-1||$ and $|uK|\le2|W|+3$. On an interval of length $1/1024$ abutting a zero, the integral of the translated absolute logarithm is $(1+\log1024)/1024$. On the other deleted intervals the same upper bound holds since the corresponding arguments stay close to one. Hence the first omitted integral is at most $3[12+6(1+\log1024)]/1024$, and twice this number plus $9/1024$ bounds the second. Both are less than one. Since $e^{-bY}\le1$, the contributions to the absolute integrals in \eqref{eq:BV} from $s\le4d$ are at most 10 and 7.

For $s\ge4d$, Taylor expansion as in Section~\ref{sec:comparison} gives
\[
 W=2tU+(d^2-t^2)\partial_Y U+\mathcal E,\qquad
 |\mathcal E|\le C d^3/s^3 ,
\]
where $C=12$ up to $s=.001$ and $C=90$ thereafter. Indeed the two displacements have length at most $1.45d$. Up to $.001$ the intermediate hyperbolic sine in Section~\ref{sec:mod} has modulus at least $.37s$, so the third derivative is bounded by $11/s^3$ using $|\cosh(Z/2)|\le\cosh(.002)$ along the displacements. For the second derivative at the unshifted source, $\sin(s/2)\ge .499s$ gives $2.1/s^2$. Beyond $.001$ use $10\pi/(.75s)^3$ and the unshifted second derivative bound $5/s^2$. The two third-order remainders cost at most $1.45^3/3$ times the corresponding coefficient. In the $B$ integral we have the measure $\dd s/d$ after absorbing $s/d$. Thus the error after the leading linear term is at most
\[
 5|1-p^2|d\int_{4d}^\infty s^{-2}\dd s+
 90d^2\int_{4d}^\infty s^{-3}\dd s
 \le\frac{5(4.2/64)}4+\frac{90}{32}<3 .
\]

On $4d\le s\le e^{-12}$, $z(s)<1/13$ and $|P|\le3$ give $.76\le Y/s\le1.24$. Here $se^{-bY}U\ge .9$ by the same small-argument bounds. The leading term is positive everywhere. Consequently
\[
 B(x)\ge 2(.96)(.9)(x-12-\log(4\pi))-13
 \ge1.728(x-15)-13 .
\]
For the $V$ integral, subtract $2h(t)U$ in the expansion. Since $2(t-h(t))\le t^2$ and $\int_0^\pi sU(s,Y)\dd s\le9\pi^2/8$ by \eqref{eq:suint}, we get
\[
 \int |V(x,y)|\dd y
 \le 7+1.04^2\,9\pi^2/8+\frac{4.2}{x}(2.1x+45)
        +12/4+90d/.001 < 35 .
\]
To check each term use the measure $s\dd s/d^2$ in the absolute $V$ integral. The term $2(t-h(t))U$ gives at most $p^2\int_0^\pi sU\dd s$. The part involving $\partial_YU$ gives
\[
 |1-p^2|\left(2.1\log\frac{.001}{4d}+5\log\frac{\pi}{.001}\right)
 \le(4.2/x)(2.1x+45).
\]
For the remainder, integration with the same measure gives the upper bound
\[
 12d\int_{4d}^{.001}\frac{\dd s}{s^2}
 +90d\int_{.001}^\pi\frac{\dd s}{s^2}
 \le 12/4+90d/.001 .
\]
The leading lower bound for $B$ uses only the interval $[4d,e^{-12}]$. Its logarithmic length is $x-12-\log(4\pi)$. To verify the uniform number $35$, use $x\ge64$ in the term $4.2(2.1+45/x)$ and $d\le \pi e^{-64}$ in the last term. The resulting sum is less than $34$. At $x=64$ the resulting lower bound $1.728(x-15)-13$ exceeds $71$, which is greater than both $35/(4/5)$ and $4\pi(1+x)/20$. Its slope is greater than $4\pi/20$ and the upper bound $35$ for the absolute $V$ integral is uniform. This proves all assertions in \eqref{eq:farobs}.

\subsection{Interval averages and two kinds of error}
Partition $[0,64)$ into half-open intervals $I_i$ using the following exact lengths. The same partition is used in both variables. All estimates cover the closures.
\begin{center}
\begin{tabular}{@{}cccccc@{}}
\toprule
$m$&$[0,4)$&$[4,8)$&$[8,16)$&$[16,64)$&Number $n$\\
\midrule
2 & $1/128$&$1/64$&$1/32$&$1/8$&1408\\
3, 4 & $1/64$&$1/32$&$1/32$&$1/8$&1024\\
\bottomrule
\end{tabular}
\end{center}
Use the index $\infty$ for the remaining interval $[64,\infty)$. For either kernel $Q=B,V$ on a finite rectangle $I\times J$ we compute a center value $g$ and two nonnegative bounds $e,f$ with
\begin{equation}\label{eq:rect}
 \left|\operatorname{avg}_{I\times J}Q-g\right|\le e,\qquad
 \sup_{x\in I}\operatorname{avg}_{y\in J}|Q(x,y)-g|\le f .
\end{equation}
Here $\operatorname{avg}$ is the integral divided by the measure of the interval or rectangle. The first inequality permits cancellation of linear variations. It is used only after a second averaging, in the observer variable. We give the rectangle algorithm before assembling the inverse.

Write $k=s/d$ and $a_p=e^{-bY}k^p$ with $p=1$ for $B$, $p=2$ for $V$. In a rectangle crossing or near a singularity write the kernel as
\[
 Q=Q_* -2a_p(\ell-\mu),\qquad
 \ell=\sum_{\rm selected}\log|x\mp y|,\quad
 \mu=\operatorname{avg}_{I\times J}\ell .
\]
Each selected logarithm in $Q$ has thus been replaced by its double mean in $Q_*$. With none selected both $\ell,\mu$ are zero. Only the ordinary diagonal and its reflection at zero can occur. The selection used by \texttt{micro} for $I=[a,c]$, $J=[l,r]$ is
\[
 \max(c-l,r-a)\le\min(.25,.075e^{\min(2,a,l)})
 \quad\text{and, independently,}\quad c+r\le .09 ,
\]
respectively. Either choice away from a zero is valid. All touching singularities are selected. A choice that brings too wide an interval into the regularized formula would fail the subsequent strict comparison.

Let $h,k_0$ denote the two interval lengths, and let $X,Y_1$ enclose the two partial derivatives of $Q_*$. Write $\operatorname{mag}$ for an upper bound on absolute value and $\operatorname{rad}$ for the radius of an interval. At the rectangle center put $g=Q_*$ and $a_p^0=a_p$. For $\omega\ge\sup_x\operatorname{avg}_{J}|\ell-\mu|$ take the following bounds.
\begin{align*}
 e&=\tfrac h4\operatorname{rad}X+\tfrac{k_0}4\operatorname{rad}Y_1
             +2\operatorname{mag}(a_p-a_p^0)\omega,\\
 f&=\tfrac h2\operatorname{mag}X+\tfrac{k_0}4\operatorname{mag}Y_1+
             2\operatorname{mag}(a_p)\omega .
\end{align*}
To prove the two estimates, let $(x_c,y_c)$ be the center, $\xi=x-x_c$, $\eta=y-y_c$, and $X_c,Y_c$ the interval midpoints of the respective derivative enclosures. For $Q_*$ write
$\sigma(v)=(x_c+v\xi,y_c+v\eta)$. Then
\begin{align*}
 &Q_*(x,y)-g-X_c\xi-Y_c\eta\\
 &\quad=\int_0^1\{\xi[(\partial_x Q_*)(\sigma(v))-X_c]
      +\eta[(\partial_y Q_*)(\sigma(v))-Y_c]\}\dd v .
\end{align*}
This subtracts the affine function with slopes at the midpoints of $X,Y_1$. Its linear terms have zero double mean, and the mean absolute displacements are $h/4,k_0/4$. Integrate the remaining gradient on the line from the center. The constant coefficient $a_p^0$ also cancels in the double mean. In full,
\[
 \av_{I\times J}a_p(\ell-\mu)
   =\av_{I\times J}(a_p-a_p^0)(\ell-\mu),
\]
whose modulus is bounded by $\operatorname{mag}(a_p-a_p^0)\omega$. No claim is made that $\ell$ has finite pointwise oscillation on the rectangle. For the second inequality do not subtract slopes or cancel $a_p^0$. The observer displacement can reach $h/2$.

For one ordinary logarithm let $D(z)=z^2(\log|z|/2-3/4)$ with $D(0)=0$. Since $D''=\log|z|$ off zero and $D'$ is continuous, its double mean is
\[
 \mu_1=\frac{D(c-l)+D(a-r)-D(c-r)-D(a-l)}{h k_0}.
\]
Reflect $J$ for the second logarithm. If the two intervals coincide, rescale them to $[0,1]$. The new double mean is $-3/2$, and every row mean is at most $-1$ by integration. The row mean of the negative part of $\log|x-y|+3/2$ is at most $2e^{-3/2}$ by integrating on each side. Thus the absolute deviation is at most $1/2+4e^{-3/2}<1.4$.
For clarity, on the unit interval the logarithmic row mean at $\xi$ is
\[
 m(\xi)=\xi\log\xi+(1-\xi)\log(1-\xi)-1,\qquad
 \int_0^1m(\xi)\dd\xi=-3/2 .
\]
For $F=\log|\xi-\eta|+3/2$ use $|F|=F+2\max(0,-F)$. Its negative part is supported where $|\xi-\eta|<e^{-3/2}$. On each side its integral is bounded by $\int_0^{e^{-3/2}}(-\log t-3/2)\dd t=e^{-3/2}$. This proves the claimed deviation for equal cells, including observers at their endpoints.

Otherwise the intervals have disjoint interiors. Write $D_0$ for their separation. After orienting the source interval from its nearest end, its distances lie between $D_0+v$ and $D_0+h+v$, $0<v<k_0$. Integrate the negative part of $\log(D_0+v)-\mu_1$ and the positive part of $\log(D_0+h+v)-\mu_1$ and divide by $k_0$. This works pointwise for every observer, by monotonicity. The primitive is $t(\log t-1-\mu_1)$, extended by zero, with split at $e^{\mu_1}$ clipped to the interval. Add the separate deviation bounds when both logarithms are selected.

\subsection{An example with both logarithms}
Consider $m=2$ and $I=J=[0,h]$ with $h=1/128$. Here the singularity at the origin of $\log(x+y)$ accompanies the diagonal singularity of $\log|x-y|$. The double means are
\[
 \mu_-=\log h-\tfrac32,\qquad
 \mu_+=\log h+2\log2-\tfrac32 .
\]
For $\mu_+$, scaling gives $\log h+D(2)-2D(1)+D(0)$ with the primitive $D$ above. The ordinary bound on the mean absolute deviation is $1.4$. The reflected intervals $[-h,0]$ and $[0,h]$ touch at one point and have disjoint interiors, so the other bound uses $D_0=0$. Evaluating the two clipped primitives gives an upper bound $1.393$ for this second deviation. The sum is a valid choice for $\omega$. At the center $x=y=h/2$ the regularized ordinary logarithm is computed by a derivative, whereas the reflected factor is evaluated at a nonzero displacement $h$.

The following enclosures illustrate the units of \eqref{eq:rect}. The second pair of rows is for a rectangle with $I=[8,8+1/32]$, $J=[2,2+1/128]$. Its angular scales are separated, so neither logarithm is extracted. The columns for $e$ and $f$ give upper bounds before multiplication by the source width.
\begin{center}
\begin{tabular}{@{}llccc@{}}
\toprule
Rectangle & Kernel & Interval for $g$ & $e$ & $f$\\
\midrule
First & $B$ & $[1.70754,1.70755]$ & .002926 & .33404\\
First & $V$ & $[1.50268,1.50270]$ & .005596 & .34440\\
Separated & $B$ & $[1.54175,1.54176]$ & .000530 & .002715\\
Separated & $V$ & $[.44561,.44562]$ & .000364 & .001448\\
\bottomrule
\end{tabular}
\end{center}
These are outward roundings of the six quantities returned by \texttt{micro} after initialization for $m=2$. The computation uses the unrounded enclosures. In the singular rectangle the two error columns differ substantially. Even if the double mean were known exactly, an input varying in sign could still produce the error measured by the last column.

\subsection{Derivatives used in the rectangle estimates}
Use $F(y)=(G(s)+\ii s)/2$. Then
\[
 W=2t+4\log|\sinh F(y)|
 -2\log|\sinh(F(y)-F(x))|-2\log|\sinh(F(y)-\overline{F(x)})|.
\]
Also $U=1+\Re\coth F(y)$,
$F'(y)=-s(G'(s)+\ii)/2$, $F''(y)=-F'(y)+s^2G''(s)/2$. If $P_1=zP$ as a polynomial in $z$, differentiating Section~\ref{sec:centres} gives
\[
 G''=-\frac{1-P_1-z^2P_1'}{\pi}
 -\frac{(1-s/\pi)^2 z^2}{a(s)}
      [(1+2z)P_1'+z^2P_1''] .
\]
The function $a(s)$ is monotone on the physical half-period. Its interval is taken from the endpoints. Taylor shifts at $(2j+1)/256$, $0\le j<128$, retain the whole polynomial. The routine \texttt{box} evaluates the derivatives on the closed interval, and uses the center value and a first derivative enclosure for the graph height. Center evaluations of the kernel use 410 bits to handle subtraction at widely separated scales. Uncertainty in $g$ is retained in all subsequent interval operations.

For a smooth complex factor with $\sinh Z\ne0$ the logarithmic differential is $\dd\log|\sinh Z|=\Re[(\coth Z)\dd Z]$. For clarity let $L_-$ and $L_+$ denote the last two logarithms in the formula for $W$, with the selected logarithmic distances removed when required. When a distance is removed restore its double mean as a constant. This gives
\begin{align*}
 W_*&=2t+4\log|\sinh F(y)|-2(L_-+L_++\mu),\\
 K_*&=W_*-2h(t)U,\qquad
 U_y^{\rm log}=\Re\big[(1-\coth^2F(y))F'(y)\big].
\end{align*}
Here $U_y^{\rm log}$ differentiates the entire source expression with respect to the half-line coordinate, whereas $\partial_YU$ in the tail estimate differentiates at fixed angle. The resulting derivatives are
\begin{align*}
 (W_*)_x&=2t_x-2(\partial_xL_-+\partial_xL_+),\\
 (W_*)_y&=4\Re[\coth F(y)F'(y)]-2(\partial_yL_-+\partial_yL_+),\\
 (K_*)_x&=(W_*)_x-2e^{-bt}t_xU,\qquad
 (K_*)_y=(W_*)_y-2h(t)U_y^{\rm log},
\end{align*}
where $t_x=-dG'(d)$. In particular the derivative of $h(t)$ contributes only to the observer equation.

For a selected logarithm the preceding formula for the differential cannot be evaluated through $Z=0$. Take $Z=F(y)-F(x_0)$ with $x_0=x$ or $x_0=-x$, extending $F(-x)=\overline{F(x)}+\ii\pi$ for $x>0$. This imaginary shift changes no absolute value. The extension is $C^1$ because $G'(\pi)=0$, with bounded piecewise second derivative on each compact interval. Put $J_0=Z/(y-x_0)$, extended by $F'(x_0)$. The regularized logarithm is
\[
 \log|J_0|+\log|\sinh Z/Z|.
\]
Its value at the diagonal is $\log|F'(x_0)|$. Each partial derivative of $J_0$ lies in one half the rectangular enclosure of $F''$ on the segment, since $J_0=\int_0^1F'(x_0+\theta(y-x_0))\dd\theta$ and the weights are $\theta$ and $1-\theta$. Here the derivative formulas on the reflected interval hold separately on its two halves. The imaginary part of $J_0$ is strictly negative. Indeed $\Im F'(y)=-\pi e^{-y}/2$ on the positive half-line. On the reflected side $F'(-y)=-\overline{F'(y)}$ has the same imaginary part. The derivative is continuous through zero because $\Re F'(0)=0$. Hence both the quotient and its integral representation avoid zero. The reflection rule gives $F''(-y)=\overline{F''(y)}$ away from the join. Enclosing the two one-sided ranges of $F''$ suffices, since the first derivative is absolutely continuous on the joined interval. The quotient differential obeys
\[
 \partial_{x_0}J_0=\int_0^1(1-\theta)F''(x_0+\theta(y-x_0))\dd\theta,\qquad
 \partial_y J_0=\int_0^1\theta F''(x_0+\theta(y-x_0))\dd\theta
\]
away from the exceptional join, and the corresponding bounds extend to the integrated differences by continuity. Differentiation of $\log|J_0|$ then uses $\Re[(\dd J_0)/J_0]$. The second term has differential $\Re[(\coth Z-1/Z)\dd Z]$. On $|Z|\le1/2$,
\[
 |\coth Z-1/Z-Z/3|\le |Z|^3 .
\]
For example, in $\cosh Z-(1+Z^2/3)\sinh Z/Z$ the terms of degrees zero and two cancel. The absolute tail is at most $|Z|^4 e^{1/2}(1/24+1/18)$ and $|\sinh Z/Z|>0.9$ by its series. Divide by $|\sinh Z|$. The program checks this disk before applying the formula. The reflected observer derivative includes $\dd x_0/\dd x=-1$.

After these logarithmic derivatives the smooth brackets $W_*$ and $K_*$ are bounded by the center values plus the two derivative enclosures times the centered coordinate intervals. The two prefactor derivatives are $p a_p$ and $(-bY_y-p)a_p$. The product rule gives $X,Y_1$ above. All these steps are performed in \texttt{regular}, \texttt{center} and \texttt{slopes}.

\subsection{Cancellation at separated scales}
For $x-y\ge2$ use the following equivalent form to enclose slopes. Write $\xi=F(y)$, $\zeta_\pm=(t\pm\ii d)/2$, $j_\pm=\zeta_\pm/d$, $D=(t-h(t))/d^2$, $H_0=h(t)/d$ and $w_s=e^{-bY}$. Taylor's integral formula for $\log|\sinh(\xi-\zeta)|$ gives
\begin{align*}
 V/w_s&=2s^2UD+
 2\Re\sum_\pm j_\pm^2\int_0^1(1-u)
    [s/\sinh(\xi-u\zeta_\pm)]^2\dd u,\\
 B(x,y)&=(d/s)V+2w_s s U H_0 .
\end{align*}
Indeed the two linear terms sum to $2t\Re\coth\xi$ in $W$. The intermediate sines have no zero, since $s> d$ and $s+d<2\pi$. To reproduce \texttt{far}, use
\[
 H_{0,x}=H_0-e^{-bt}G'(d),\quad
 D_x=2D-(1-e^{-bt})G'(d)/d,\quad
 j_{\pm,x}=(t/d-G'(d))/2.
\]
Also $D=b(t/d)^2\int_0^1(1-u)e^{-but}\dd u$, hence the integral lies between $e^{-bt}/2$ and $1/2$. For $Z=\xi-u\zeta_\pm$ the squared factor in brackets has logarithmic derivatives $2u\coth Z\,\partial_x\zeta_\pm$ and $-2-2\coth Z\,\partial_y\xi$. Enclose the factors on $0\le u\le1$, integrating the weights $1-u$ and $u(1-u)$ exactly with masses $1/2$ and $1/6$. This is interval integration of a Taylor remainder. The rectangular center is still evaluated from the original kernel.

To match the actual slope enclosures, denote $C_u=\coth(\xi-u\zeta_\pm)$ and $V_u=(s/\sinh(\xi-u\zeta_\pm))^2$. From the preceding integral formula the contribution of a single sign to $V/w_s$ has observer derivative
\[
 2\Re\int_0^1(1-u)V_u
    \{2j_\pm j_{\pm,x}+2u j_\pm^2 C_u\partial_x\zeta_\pm\}\dd u .
\]
If a real or complex interval encloses an integrand factor $A(u)$ for every $u$ then its integral against a nonnegative weight lies in the same interval multiplied by the mass of that weight. This follows by applying the two real inequalities for the interval endpoints to each component. Applying this rule to the two terms separately yields the enclosure
\[
 \Re\{2j_\pm j_{\pm,x} V_u+
    (2/3)j_\pm^2 V_u C_u\partial_x\zeta_\pm\},
 \qquad u\in[0,1]
\]
with interval evaluation throughout. The analogous source derivative is enclosed by
$\Re\{-2j_\pm^2 V_u(1+C_u\partial_y\xi)\}$.
The nonintegral term $2s^2UD$ has derivatives $2s^2UD_x$ and
$2s^2(U_y^{\rm log}-2U)D$. Finally multiply by the weight and include its logarithmic derivative $\sigma=-bY_y$ on the source side. Recover the other kernel derivatives from
\begin{align*}
 \partial_x B(x,y)&=(d/s)(V_x-V)+2w_s s U H_{0,x},\\
 \partial_y B(x,y)&=(d/s)(V_y+V)+2w_s s H_0\{U_y^{\rm log}+(\sigma-1)U\}.
\end{align*}
These expressions avoid taking the difference of terms of size $(s/d)^2$ when the actual kernel is bounded. The use of the separated expression is decided by the left endpoint of the observer interval minus the right endpoint of the source interval. That difference must be at least two throughout the rectangle.

\section{The inverse on the continuous space}\label{sec:inverse}
The estimates in this section will yield a bound for $\D_{G_0}^{-1}$ in the original supremum norm. The finite matrix acts on cell means. The continuous operator is compared with the finite-rank operator on bounded Borel functions. We recover a continuous solution only at the end of the argument, where the intermediate step functions disappear.

\subsection{Assembly and the continuous equation}
Let $P$ take the mean on each finite interval $I_i$ and $J$ inject a vector as a step function on those intervals, zero on the tail. Thus $PJ=I_n$. Explicitly, if $X$ is the space of bounded real Borel functions on the half-line and $\R^n$ has the maximum norm, set
\[
 (Pf)_i=\frac1{|I_i|}\int_{I_i}f(y)\dd y,\qquad
 Jv=\sum_{i=1}^n v_i\ind_{I_i}.
\]
Then $\|P\|=\|J\|=1$ and $JP$ is a projection. At a shared endpoint the half-open convention assigns the value of the cell on its right. This convention matters for the pointwise supremum. The bounds on every finite cell were computed on its closure, so the estimates also hold at the assigned endpoint.

For the rest of this section absolute values of matrices are entrywise unless a norm is displayed. Products of nonnegative matrices and inequalities between nonnegative vectors have their usual componentwise interpretation. Use subscripts $ij$ on \eqref{eq:rect} and superscripts $B,V$ to distinguish kernels. Form
\[
 b_i=\sum_j |I_j|g^B_{ij},\qquad
 C_{ij}\simeq |I_j|g^V_{ij}/b_i .
\]
The second number is any chosen multiple of $2^{-28}$, with its error included below. For $b_i$ include extra source intervals of length $1/8$ beyond 64 when required. In each row with right endpoint $c$ retain all finite columns, then stop at the first left endpoint $l\ge\max(64,c+16)$. The omitted part of each kernel is bounded by \eqref{eq:farcut} at $D=l-c$. Thus when $c\le48$ the cutoff is exactly $64$. When $c>48$ it moves to the right, up to $80$ in the last row. The width $1/8$ there is compatible with all right endpoints above $48$. This cutoff never discards a finite column. The additional intervals enter the multiplier and a bound on the unrepresented source integral. There are still exactly $n$ coordinates in $Pf$.

On each finite row divide \eqref{eq:lin} by $b_i$ and on the tail by $B(x)$. This writes the equation as $(I-T)f=g_0$, where
\[
 Tf=(1-B(x)/b_i)f+Vf/b_i,\qquad
 g_0=-4\pi(1+x)h_0/b_i
\]
on finite intervals, with $b_i$ replaced by $B(x)$ on the tail. The checks below include $b_i>0$. In particular $b_i$ is a real sum of the exact centers. Its ball enclosure is retained when estimating every quotient, including the rounding error for $C_{ij}$. Denote $L_0=T-JCP$. For a function $f$ let $[f]$ be its vector of supremum norms on all finite intervals and the tail. We construct nonnegative matrices $E$ and $F_0$, with $n$ rows and respectively $n$ and $n+1$ columns, such that
\[
 |P L_0 J|\le E,\qquad [L_0 f]_i\le (F_0[f])_i,\quad i\le n .
\]
The first inequality is entrywise. In the expressions $E$ and $F_0$ here the letters denote error matrices, distinct from the original Banach space and the scalar function in \eqref{eq:model}.

To derive these entries fix $x\in I_i$. The contribution of the $j$th finite source interval to the integral part of $L_0 f$ is
\begin{align}
 &\frac1{b_i}\int_{I_j}V(x,y)f(y)\dd y-C_{ij}(Pf)_j\notag\\
 &\quad=\frac1{b_i}\int_{I_j}\{V(x,y)-g^V_{ij}\}f(y)\dd y
       +\frac{|I_j|g^V_{ij}-b_i C_{ij}}{b_i}(Pf)_j .\label{eq:celldiff}
\end{align}
The second term accounts for the dyadic choice of $C_{ij}$. For a general $f$ the first integral is bounded by $|I_j|f^V_{ij}[f]_j/b_i$. For $f=Jv$, first take the observer mean of \eqref{eq:celldiff}. The integral in the first term then equals
\[
 \frac{|I_j|v_j}{b_i}
 \left(\av_{I_i\times I_j}V-g^V_{ij}\right).
\]
Its bound uses $e^V_{ij}$ in place of $f^V_{ij}$. For a retained finite source interval, the contributions to $E_{ij}$ and $(F_0)_{ij}$ are respectively
\[
 \frac{|I_j|e^V_{ij}+\bigl||I_j|g^V_{ij}-b_i C_{ij}\bigr|}{b_i},
 \qquad
 \frac{|I_j|f^V_{ij}+\bigl||I_j|g^V_{ij}-b_i C_{ij}\bigr|}{b_i}.
\]
For the multiplication part use $b_i-B(x)$ in the numerator. This quantity is the sum of the differences of the chosen $B$ centers from the actual integrals, including the unrepresented tail. Multiplying by $Jv$ leaves the factor $v_i$ constant on the observer interval, and multiplying by arbitrary $f$ costs at most $[f]_i$. This explains why all multiplier errors are placed on the diagonal, even though they are computed by summing over every column. Add $\sum_j|I_j|e^B_{ij}/b_i$ to the diagonal of $E$ and the corresponding sum with $f^B$ to that of $F_0$. Include the omitted $B$ bound in both. The last column of $F_0$ includes the extra $V$ intervals with numerator $|I_j|(|g^V_{ij}|+f^V_{ij})$ and the omitted $V$ bound. All entries are rounded up at scale $2^{28}$. The lower bound for $B(x)/(4\pi(1+x))$ uses $b_i$ minus all the $B$ absolute errors, divided by $4\pi(1+c)$. The right side on each interval is bounded by $\gamma_i\|h_0\|$, where $\gamma_i$ is the upward rounding of $4\pi(1+c)/b_i$. On the tail use $\gamma_\infty=20$ and $\|L_0f\|_{\rm tail}\le(4/5)\|f\|$ by \eqref{eq:farobs}.

\subsection{A row calculation}
The first observer cell at order two illustrates the different roles of the diagonal and the tail. Let $S=2^{28}$. With one-based indexing in this section, the first four columns of the first row returned by the algorithm, including the diagonal multiplier error, are
\begin{center}
\begin{tabular}{@{}lrrrr@{}}
\toprule
 & $j=1$ & $j=2$ & $j=3$ & $j=4$\\
\midrule
$SC_{1j}$ & 10938591 & 8988795 & 7883750 & 7205576\\
$SE_{1j}$ & 396554 & 28644 & 14541 & 10872\\
$S(F_0)_{1j}$ & 17287280 & 1713963 & 808764 & 569835\\
\bottomrule
\end{tabular}
\end{center}
The full row has $S\sum_j E_{1j}=681774$ and $S\sum_j(F_0)_{1j}=26310107$. The latter includes an upper bound $1/S$ for the omitted $V$ tail. The upward rounded value of $S\gamma_1$ is $11800260174$, and the downward rounded multiplier bound in units $1/S$ is $5770213$. In particular the multiplier bound inferred from this row alone is $5770213/268435456>1/50$. The code uses the minimum over every row and the analytic lower bound on the observer tail.

These numbers can be obtained by initializing \texttt{continuous.py} with order two and calling \texttt{workrow(0)}. They provide a check on factors of cell width, $4\pi$ and the dyadic scale. The entries are examples from the reference computation. A different choice of rounded $C$ may be used provided the corresponding terms in \eqref{eq:celldiff} are recomputed.

\subsection{Why the finite estimate gives an inverse}
Set $R_*=(I_n-C)^{-1}-I_n$. For now suppose this inverse exists. For $0\le\lambda\le1$ consider any solution of
\[
 f=Jv+\lambda L_0 f+g_0,\qquad v=CP f .
\]
Applying $CP$ and using $PJ=I_n$ gives
\[
 (I_n-C)v=CP(g_0+\lambda L_0 f).
\]
Since $(I_n-C)^{-1}C=(I_n-C)^{-1}-I_n$, we have
$v=R_*P(g_0+\lambda L_0 f)$. Substitute the first identity once inside $L_0 f$. This yields
\[
 v=R_*P\big(g_0+\lambda L_0g_0+\lambda L_0Jv+\lambda^2 L_0^2f\big).
\]
Write $\boldsymbol e=F_0\mathbf1$, $p=|C|\mathbf1$ and let $\gamma$ denote the vector of the finite $\gamma_i$. Then $|v|\le p\|f\|$ since $|Pf|\le\mathbf1\|f\|$. The four terms entering the estimate of $v$ have bounds
\begin{align*}
 |Pg_0| &\le \gamma\|h_0\|,\\
 |PL_0g_0| &\le F_0(\gamma,20)^\top\|h_0\|,\\
 |PL_0Jv| &\le E|v|\le Ep\|f\|,\\
 |PL_0^2f| &\le F_0(\boldsymbol e,4/5)^\top\|f\|.
\end{align*}
Here $(u,t)^\top$ means the vector $u$ with $t$ appended as the last coordinate. In the second and fourth lines the additional coordinate accounts for functions that need not vanish on the tail. In the third line $Jv$ vanishes there by definition. Each bound also applies after multiplication by the corresponding power of $\lambda$.

Taking absolute values in $f=Jv+\lambda L_0 f+g_0$ gives $[f]_i\le |v_i|+\boldsymbol e_i\|f\|+\gamma_i\|h_0\|$ on finite rows. Substitution yields
\begin{align}
 [f]_i&\le G_i\|h_0\|+Z_i\|f\|,\qquad i\le n,\notag\\
 G&=\gamma+|R_*|\big(\gamma+F_0(\gamma,20)^\top\big),\notag\\
 Z&=\boldsymbol e+|R_*|\big(Ep+F_0(\boldsymbol e,4/5)^\top\big).
 \label{eq:linear-test}
\end{align}
The tail uses $G_\infty=20$, $Z_\infty=4/5$. In particular the averaged error occurs only with a step input, and the larger absolute error is applied twice inside $R_*$.

If all $Z_i<1$, taking the largest of the finitely many interval suprema proves
\[
 \|f\|\le\left(\max_{i\in\{1,\ldots,n,\infty\}}\frac{G_i}{1-Z_i}\right)\|h_0\| .
\]
Even if the supremum is not attained by a point, one of the finitely many interval suprema equals $\|f\|$. Applying the inequality at that index proves the displayed ratio bound. In particular there is no need to divide the largest $G_i$ by $1-\max_j Z_j$ across unrelated rows.

\subsection{Existence and continuity of the inverse}
The estimate is uniform in $\lambda$. The operator at zero has inverse $I+JR_*P$ since
\[
 (I-JCP)(I+JR_*P)=I+J(R_*-C-CR_*)P=I.
\]
The reverse product follows from $R_*C=CR_*$. The displayed a priori estimate also bounds its continued inverses for arbitrary bounded Borel right sides $g_0$, since the factors $b_i/(4\pi(1+x))$ are bounded and $B(x)/(4\pi(1+x))$ is bounded on the tail by Section~\ref{sec:mod}. In detail, for an arbitrary $g_0\in X$ define
\[
 h_0(x)=-\frac{\beta(x)}{4\pi(1+x)}g_0(x),\qquad
 \beta(x)=
 \begin{cases}
 b_i,&x\in I_i,\\
 B(x),&x\ge64 .
 \end{cases}
\]
Then $\|h_0\|\le K\|g_0\|$ with a finite constant $K$ independent of $\lambda$. On each parameter with an inverse we therefore have a uniform operator norm bound $K\max_i\{G_i/(1-Z_i)\}$. The same estimate applies to any solution along the path. The set of invertible parameters is open by a Neumann series and closed by the uniform inverse bound and norm continuity. Indeed, for $T_\lambda=I-JCP-\lambda L_0$ and an invertible $T_\mu$, the factorization
$T_\lambda=T_\mu[I-(\lambda-\mu)T_\mu^{-1}L_0]$
gives invertibility whenever $|\lambda-\mu|\|T_\mu^{-1}\|\|L_0\|<1$. The common bound gives the same neighborhood size at every such $\mu$, so it also covers a limit of invertible parameters. Thus the set contains 1.

For a continuous $h_0$ tending to zero at infinity, $Vf$ and $B$ are continuous at every finite $x$. This follows by truncating the source tail uniformly on compact observer sets with \eqref{eq:farcut}, removing small neighborhoods of the two logarithmic diagonals and using their uniform integrability as in Lemma~\ref{lem:mod}. The argument only requires bounded measurable $f$. For example, on compact rectangles outside $\{|x-y|<\delta\}\cup\{x+y<\delta\}$ the kernel varies continuously in $x$ in the uniform norm. In the excluded strips the absolute row integrals are $O(\delta(1+|\log\delta|))$ by the local factorizations of Section~\ref{sec:projection}. This proves continuity of the integrated terms by first truncating the tail, then shrinking the strips. At $\lambda=1$ undoing the division removes all the step functions and gives
\[
 f(x)=\frac{Vf(x)-4\pi(1+x)h_0(x)}{B(x)} .
\]
It holds at every $x$, including the cell endpoints. The lower bound on $B$ proves continuity of $f$ there. For $x\ge64$ the two bounds on the tail yield
\[
 |f(x)|\le \frac{35\|f\|}{4\pi(1+x)/20}+20|h_0(x)|\longrightarrow0 .
\] We have obtained a two-sided inverse on the space $E$ of Section~\ref{sec:newton}.

\subsection{Integer verification}
With $S=2^{28}$ choose $R$ by rounding a numerical approximation to $R_*$ in units $1/S$. For $\epsilon=\|(I+R)(I-C)-I\|_\infty<1$, the finite product is invertible and
\[
 \|R_*-R\|_\infty\le\epsilon(1+\|R\|_\infty)/(1-\epsilon).
\]
This follows by solving for the inverse of $I-C$ from the product. For a nonnegative vector $v$ the action of $|R_*|$ is bounded above componentwise by $|R|v$ plus the displayed correction times $\max v$. The program uses integers for $S^2(R-C-RC)$. It checks
$n\max|SR_{ij}|\max|SC_{ij}|+2S^2<2^{63}$ and bounds the two input maxima by $S$ before multiplication. This bounds every partial sum of the signed product. The two updates to each error diagonal are added as arbitrary precision integers and checked before storage in signed 64-bit arrays. Row sums in the proof and the remaining products use arbitrary precision integers and rational comparisons. The initial floating-point inverse is used solely to select integers.

We record the scales used to evaluate \eqref{eq:linear-test}. These details allow the test to be reproduced with integer matrix arithmetic independently of the linear algebra routine that proposed $R$. Use a hat for multiplication by $S$ on the input matrices, so $\widehat R=SR$, $\widehat C=SC$, $\widehat E=SE$, $\widehat F=SF_0$ and $\widehat\gamma=S\gamma$. All are integer arrays. Compute
\[
 D_{\rm int}=S(\widehat R-\widehat C)-\widehat R\widehat C,\qquad
 d_*^{\rm int}=\max_i\sum_j |(D_{\rm int})_{ij}|.
\]
Then $\epsilon=d_*^{\rm int}/S^2$. The inequality $d_*^{\rm int}<S^2$ proves invertibility. In fact if $\Delta_R=(I+R)(I-C)-I$, then
\[
 I+R_*=(I+\Delta_R)^{-1}(I+R).
\]
Subtracting $I+R$ and using the Neumann series proves the correction estimate. In integer units the corresponding upper bound on $S\|R_*-R\|_\infty$ is the rational number
\[
 \delta_R=\frac{d_*^{\rm int}}{S^2-d_*^{\rm int}}
             \bigl(S+\|\widehat R\|_\infty\bigr).
\]
For any nonnegative integer column $u$ let
\[
 \mathcal L(u)=|\widehat R|u+
       \left\lceil\delta_R\max_j u_j\right\rceil\mathbf1 .
\]
The triangle inequality gives $\mathcal L(u)\ge S |R_*|u$ componentwise, even when the row giving the largest inverse correction differs from that giving the largest entry of $u$.

Write $\widehat e=\widehat F\mathbf1$ and $\widehat p=|\widehat C|\mathbf1$. The integer columns supplied to $\mathcal L$ are
\begin{align*}
 u_Z&=\widehat E\widehat p+
       \widehat F(\widehat e,\lceil4S/5\rceil)^\top,\\
 u_G&=S\widehat\gamma+
       \widehat F(\widehat\gamma,20S)^\top .
\end{align*}
They bound the two arguments of $|R_*|$ in \eqref{eq:linear-test} at scale $S^2$. Thus valid final bounds are
\[
 Z_i\le\frac{S^2\widehat e_i+\mathcal L(u_Z)_i}{S^3},
 \qquad
 G_i\le\frac{S^2\widehat\gamma_i+\mathcal L(u_G)_i}{S^3}.
\]
All comparisons of $Z_i$ with one and of the resulting ratios with $\Gamma$ use these rational numbers. The extra tail ratio is $20/(1-4/5)=100$. This explains why the final upper bound in the program can be exactly 100 even when all the finite row ratios are smaller.

\begin{center}
\small
\begin{tabular}{@{}cccccc@{}}
\toprule
$m$&Upper $\epsilon$&Correction&Upper $\max_{i\le n}Z_i$&
Upper inverse norm&Multiplier floor\\
\midrule
2&$1.39\,10^{-6}$&$2.91\,10^{-5}$&.486&1600&.020\\
3&$1.15\,10^{-6}$&$5.25\,10^{-6}$&.440&110&.020\\
4&$8.59\,10^{-7}$&$3.48\,10^{-6}$&.425&110&.020\\
\bottomrule
\end{tabular}
\end{center}
The correction column bounds $\|R_*-R\|_\infty$. The first three numerical columns give rounded upper bounds from the reference computation. The verifier compares the rational bounds with all three displayed ceilings as well as checking the inverse and multiplier inequalities. Exact agreement of the floating-point proposals is unnecessary. The first-row integer example is tested separately for reproducibility. Here the inverse column includes the analytic tail and the conversion of the right side in \eqref{eq:lin}. The multiplier floor applies on the full half-line.

\section{Localization and conclusion of the existence proof}\label{sec:closure}
\begin{proof}[Proof of Lemma~\ref{lem:est}]
We describe the passage from the finite computations to \eqref{eq:cert}. Sections~\ref{sec:centres}--\ref{sec:inverse} contain the detailed inequalities and algorithms, which form part of the proof.

For the residual let $H_1(d)=H_{G_0}(d,G_0(d))$ and $\mathcal C=H_1'+bG'_0 H_1$. With $x=\log d$, $V=H_1/(d^2L)$,
\[
 V_x+(2-1/L+bdG'_0)V=\mathcal C/(dL).
\]
The coefficient on the left is at least one. A uniform bound on the forcing propagates any equally small starting value by the integrating factor. Section~\ref{sec:trace} uses the full periodic boundary integral for $\mathcal C$ and proves its analytic continuation after scaling on 86 complex observer ellipses. Section~\ref{sec:comparison} gives a uniform estimate down to $d=0$ by scaling the source by $d$, integrating the quadratic far term and bounding the remainder. Cosine interpolation of 4,980 trace and 336 model values gives the following pairs of upper bounds. The first entry bounds the forcing and the second bounds the scaled endpoint residual.
\[
 (2.03\cdot10^{-13},5.56\cdot10^{-14}),\quad
 (1.91\cdot10^{-10},3.55\cdot10^{-12}),\quad
 (1.83\cdot10^{-10},2.23\cdot10^{-10}).
\]
Each pair is below the corresponding $Y$. All the real values are regenerated by ball integration, with the logarithmic omissions estimated analytically.

For the linear problem use the half-line coordinate $x=\log(\pi/d)$ of Section~\ref{sec:projection}. On $[0,64)$ use $n=1408,1024,1024$ intervals respectively. Let $P$ average a function on each interval and $J$ extend the vector by constants on those intervals and by zero on the tail. After division by a positive piecewise multiplier the equation is
\[
 f-JCPf-L_0 f=g .
\]
Here $C$ is a dyadic matrix, $L_0$ the entire approximation error, and $g$ the divided right side. To estimate $L_0$ the proof integrates the singular logarithms separately, retaining both a uniform absolute row error and a smaller double-average error. These are different estimates. Put $v=CP f$ and $R_*=(I-C)^{-1}-I$, as in Section~\ref{sec:inverse}. Then
\[
 v=R_*P(g+L_0 f)=R_*P(g+L_0 g+L_0Jv+L_0^2 f).
\]
The middle term involving $P L_0J$ uses the double-average error. The last term uses two uniform error estimates. This second substitution permits a much larger pointwise quadrature error than direct multiplication by the inverse norm would allow.

Section~\ref{sec:projection} treats both unbounded tails. Section~\ref{sec:inverse} verifies the finite inverse by an integer residual and proves the estimates also with $L_0$ replaced by $\lambda L_0$, $0\le\lambda\le1$. The coefficients of $\|f\|$ in the resulting interval inequalities are below $.486$ on the finite part and at most $.8$ on the tail. Continuation from the finite-rank inverse proves bijectivity. The integral equation then gives continuity and the endpoint limit of the solution. The resulting bounds, including conversion of the right side and the lower multiplier estimate, are precisely \eqref{eq:cert}.
\end{proof}

\begin{theorem}[Low-order localization]\label{thm:low}
For each $m=2,3,4$ there exists a unique zero of $\F$ in the closed ball of radius $r$ about zero in $E$ from Table~\ref{tab:low}. Its patch satisfies parts (1)--(3) of Theorem~\ref{thm:main}. The Hausdorff distance of its boundary from the $G_0$ curve is at most $\pi r/m$. Its angular speed lies in the corresponding interval
\[
\begin{array}{ccl}
 m=2 && [0.15988005620,\ 0.15988006504],\\
 m=3 && [0.30125172173,\ 0.30125183955],\\
 m=4 && [0.35391474959,\ 0.35391483796].
\end{array}
\]
\end{theorem}
\begin{proof}
Take $\A=\D_{G_0}^{-1}$ from Lemma~\ref{lem:est} and put $\N(v)=v-\A\mathcal U(v)$. By Lemma~\ref{lem:mod}, $D\N(0)=0$, and on the closed ball
\[
 \|D\N(v)\|\le 600\Gamma\ell(r)=q.
\]
For any two vectors $v_1,v_2$ in the ball the entire segment joining them stays in the ball. Applying the fundamental theorem of calculus to the restriction of $\N$ to this segment therefore gives
\[
 \|\N(v_1)-\N(v_2)\|\le q\|v_1-v_2\| .
\]
The norm estimate of Lemma~\ref{lem:mod} applies on an open neighborhood of the closed ball because $r<10^{-6}$. At the center the iteration gives
$\|\N(0)\|=\|\A\mathcal U(0)\|\le\Gamma Y$.
For the sharper image estimate put $\ell(0)=0$ by continuity and note that $\ell'(x)=-\log x>0$ on $(0,1)$. Then
\begin{align*}
 \|\N(v)-\N(0)\|&\le600\Gamma r\int_0^1\ell(\tau r)\dd\tau,\\
 \int_0^1\ell(\tau r)\dd\tau
   &=r\left((1-\log r)\int_0^1\tau\dd\tau-\int_0^1\tau\log\tau\dd\tau\right)\\
   &=r(3/4-\tfrac12\log r).
\end{align*} The integral $\int_0^1\tau\log\tau\dd\tau$ equals $-1/4$ by integration by parts, with $\tau^2\log\tau\to0$ at zero. Consequently
\[
 \|\N(v)\|\le \Gamma\left\{Y+600 r^2(3/4-\tfrac12\log r)\right\}=\rho .
\]
For $m=2$ use $19.1138<-\log r<19.1139$. This gives
\[
 q\le1600\cdot600\cdot5\cdot10^{-9}(1+19.1139)<.097,
\quad
 \rho<8\cdot10^{-10}+2.48\cdot10^{-10}.
\]
For $m=3,4$ use $16.1180<-\log r<16.1181$ to obtain
\[
 q\le110\cdot600\cdot10^{-7}(1+16.1181)<.113,
 \quad
 \rho<4.4\cdot10^{-8}+5.82\cdot10^{-9}.
\]
The inequalities use the rounded inputs of Table~\ref{tab:low}. In particular $q<1$ and $\rho<r$ in each case. The closed ball is complete, is mapped into itself, and the iterates of zero form a Cauchy sequence since successive distances decrease by at least the geometric factor $q$. Their limit is a fixed point by continuity, and any two fixed points in the ball have distance at most $q$ times that distance. This is Banach's contraction argument. Invertibility of $\A$ and positivity of the exponential identify the fixed points with zeros of $\F$. Equation \eqref{eq:profiles} gives a positive linear cone for the solution, and $600\ell(r)<.001028<1/50$ ensures $B_G(d)>0$ throughout $(0,\pi]$ by \eqref{eq:mod}. In detail the multiplier is bounded from below on the solution by
\[
 \frac{B_G(d)}{dL(d)}\ge\frac1{50}-600\ell(r)>0
 \qquad(0<d\le\pi).
\]
At the zero obtained above, the term $-bH$ in \eqref{eq:vertical} vanishes. Thus $H_t=-B_G<0$ also at the midpoint. Together with
$(2/5-r)d\le G(d)\le(2+r)d$ this proves all hypotheses of Proposition~\ref{prop:geo}.

Let $\Gamma_0$ denote the center curve, parametrized over the full circle with the same sector distance $d(\theta)$ as the solution curve. The mean value theorem gives
\[
 |e^{-G(d)/m}e^{\ii\theta}-e^{-G_0(d)/m}e^{\ii\theta}|
 \le |G(d)-G_0(d)|/m\le \pi r/m.
\]
For either curve each point has a partner on the other at the same $\theta$. Taking the supremum of the directed distances in both directions proves the Hausdorff bound. By Lemma~\ref{lem:fluxchange} a valid speed enclosure, with $A_0$ any of the corresponding center intervals in Section~\ref{sec:centres}, is
\[
 \frac12-\frac{A_0}{m}
    +\left[-\frac{9\pi r}{16m},\frac{9\pi r}{16m}\right].
\]
Substitution of the three radii and outward rounding yield the reported intervals.
\end{proof}

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:main}]
For $m\ge4$, apply Proposition~\ref{prop:geo} to the graph in Proposition~\ref{prop:cap}. Section~\ref{sec:geometry} gives all four assertions in this range. For $m=2,3$, use the zeros in Theorem~\ref{thm:low}. Their speed intervals lie in $(0,1/2)$, with the third-order interval strictly above $1/4$. At $m=4$ the monotonicity assertion uses the constrained construction alone. The localization assertion in Theorem~\ref{thm:low} concerns the solution in its stated ball.
\end{proof}

\section{Reproducibility and formalization}\label{sec:status}
\subsection{What the computations establish}
The finite tests for the clipped graph at orders $m\ge4$ are regenerated by \texttt{strips.py}. They use real ball arithmetic \cite{Arb} and bounded integer sums. Appendix~\ref{sec:finite} supplies formulas for each test, its domain and its rounding errors. These tests are independent of the Newton calculation.

The earlier preprint \cite{Previous} made the conclusions for $2\le m\le8$ conditional on continuous estimates. The present proof for $4\le m\le8$ uses the constrained construction of Sections~\ref{sec:fixed}--\ref{sec:geometry}. For $m=2,3$ the hypotheses of the earlier computer-assisted argument have been replaced by the estimates in Lemma~\ref{lem:est}, proved here. Specifically, we derive the analytic extensions and endpoint comparison in Sections~\ref{sec:trace}--\ref{sec:comparison}, and replace the former projection calculation by the half-line inverse proof in Sections~\ref{sec:projection}--\ref{sec:inverse}. The coefficients of the trial profiles come from the archived evidence files \cite{Profiles}. The operator and the residual now use one and the same profile for each order. In particular the fourth-order localization can be verified independently of the clipped construction.

For Theorem~\ref{thm:low}, the full command in Appendix~\ref{sec:run} regenerates the complex-domain checks, every operator rectangle, the integer inverse tests, the fluxes and all 4,980 real trace and 336 model nodes. It repeats the interpolation on interval hulls of the reference and fresh values. The final tests apply the stated numerical bounds to the nonlinear map. The estimates require the mathematical remainder bounds proved here as well as the finite calculations. As in other computer-assisted proofs, the numerical part relies on the correctness of the arithmetic and quadrature software. The accompanying supplement locates the finite tests within this argument and describes the analytic steps that they leave to the reader.

\subsection{Scope of the Lean development}
The separate development uses Lean 4.19.0 and mathlib at revision
\begin{center}
\small\texttt{c44e0c8ee63ca166450922a373c7409c5d26b00b}.
\end{center}
The theorem \texttt{VortexM2.strict\_ge\_four} takes $m\in\mathbb N$ and the hypothesis $4\le m$. It returns a profile and speed satisfying \texttt{CertifiedMfoldRightAnglePatch} and $\Omega>1/4$. This predicate includes an open contractible radial patch in the unit ball, exact rotations, a speed in $(0,1/2)$, the Biot--Savart weak vorticity equation, vertices on the frontier, and regular $C^1$ parametrizations off them. The corner clauses test the rays $\zeta(1+at)e^{\ii bt}$ as $t\downarrow0$ for $a+|b|<0$ and $a+|b|>0$, respectively. Here $a,b$ are ray coordinates. Convergence of tangent directions along the incident arcs and the local H\"older estimates are proved separately in Section~\ref{sec:geometry}.

The formal proof uses different intermediate comparisons for different orders. The uniform five-row calculation in this paper has not been formalized. In the \href{https://github.com/HandsomeSteven666/rotating-euler-vortex-patches-right-angle-corners/blob/292ae68340374a53db0eb990cf191de9cb98d10b/lean/VortexM2/VortexM2/Stage155.lean}{incremental snapshot through stage 155}, the all-order theorem \texttt{strict\_all\_of\_azalea} still assumes two residual estimates (\texttt{Azalea.Early}, orders two and three) and two operator estimates (\texttt{Offset.Rows2}, \texttt{Offset.Rows3}). The error $3\cdot10^{-15}$ in \texttt{Daphne.accurate} controls a specified far-field correction under its parameter hypotheses. It is not a bound for the entire boundary residual. The formal row constructions differ from the interval averages in Section~\ref{sec:projection}. The new low-order proof does not discharge those Lean premises and has not been formalized.

The saved incremental manifest was checked against the sources, cached objects and audit output on 22 December 2026. It covers 3,690 project modules, with 3,663 reused in the reported increment. The saved transitive audit reports only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound} in the safe dependencies. No clean rebuild was undertaken for this revision. The accompanying files contain the mathematical calculations only. They do not enable replay of the Lean build.

\subsection{Comparison of the mathematical statements}
For the first construction, the formal order threshold and the geometric conclusion of Section~\ref{sec:geometry} have to be distinguished. In the ray test of the formal statement, set $z(t)=\zeta(1+at)e^{\ii bt}$ with $a,b\in\R$ fixed. For sufficiently small $t>0$, its sector coordinate is $m|b|t$. The asymptotic $G(d)=d+o(d)$ gives a boundary radius $1-|b|t+o(t)$ in that direction. Thus $a+|b|<0$ places the ray in the domain and $a+|b|>0$ places it outside the closure. When $b=0$ the boundary radius is exactly one and the conclusions follow directly. The case of equality is not a strict ray test. The derivative asymptotic in Section~\ref{sec:geometry} is a further assertion about the tangents at nearby smooth points.

For the second construction, the four premises of the
\href{https://github.com/HandsomeSteven666/rotating-euler-vortex-patches-right-angle-corners/blob/292ae68340374a53db0eb990cf191de9cb98d10b/lean/VortexM2/VortexM2/Stage147.lean}{formal all-orders implication}
are attached to specific profiles, windows and row partitions. Their complete argument names at stage 147 are
\begin{center}
\small
\begin{tabular}{@{}cll@{}}
\toprule
$m$ & Residual premise & Operator premise\\
\midrule
2 & \texttt{Azalea.Early 2 initialNewtonProfile} & \texttt{Offset.Rows2}\\
3 & \texttt{Azalea.Early 3 Solo.F} & \texttt{Offset.Rows3}\\
\bottomrule
\end{tabular}
\end{center}
The implication returns the core patch predicate for $m\ge2$ and a speed lower bound for $m\ge5$. The separate theorem \texttt{strict\_ge\_four} already supplies that speed bound for all $m\ge4$ without these premises. In particular the second-order formal row estimate refers to an earlier center. A bound for an inverse at the center of \eqref{eq:candidate} is a different mathematical statement. To connect the developments one would have to prove a transfer between these objects or formalize the argument of Sections~\ref{sec:newton}--\ref{sec:closure}. The proof of Theorem~\ref{thm:main} uses neither that implication nor its four premises.

\clearpage
\appendix

\section{The finite proof for the clipped graph}\label{sec:finite}
\subsection{Speed and endpoint comparisons}
The function \texttt{top} encloses $T$ in 96 panels
\[
 T_i=m/3+(i+[0,1])(12/5-m/3)/96,\qquad 0\le i<96 .
\]
For each, substitute the full interval in $R,J_*,c_1,\ldots,c_8$ in Section~\ref{sec:top}. The function $r\mapsto \min(1,nr)$ changes slope only at $1/n$. At every breakpoint and at zero, multiply the resulting expression in the speed test by $10^8$, take an upper endpoint and then the ceiling. The three largest integers are
\[
 -9\,449\,178,\qquad -111\,957\,122,\qquad -234\,537\,093 .
\]
There are $3\cdot96\cdot9=2592$ comparisons. No monotonicity in $T$ is inferred from sampling.

The function \texttt{edge} verifies the constants used when $\pi-a\le1/10$. For $0\le y<u$, the first-half estimate on $Q_0$ uses the 256 closed intervals specified in Section~\ref{sec:edge}. On the middle band use $\cosh(0.2)<1.03$ and $\cosh(0.4)<1.09$. For the last band take the positive part of each upper bound before summing. In the final subinterval the majorant is increasing and positive already at its left endpoint. Indeed $\cosh(l-u)-0.98>1$, $\cosh(l-v)-0.98>0.8$ there, $\cosh l+0.99<7$, and $k_1=1/12$. The identity
$\int_0^{k_1}-2\log z\dd z=2k_1(1-\log k_1)$ gives the last average. Rounding each of the sixteen contributions up before multiplying by $1/12$ gives the stated upper bound $2084744963/(12\cdot10^8)$.

\subsection{Integer calculation for the interior grid}
Here is an independent specification of \texttt{series}, \texttt{entries} and \texttt{strip}. Set $J=72$, $S=10^8$, $y_k=k/75$ and for $t\in\{0,u,v,M\}$ tabulate
\[
 F_t(k,j)=\sum_{n=1}^{32}\frac{\exp(-n|t-y_k|)}{n^2}\sin(nj\pi/J),
 \qquad 0\le k\le180,\quad 0\le j<2J .
\]
For a fixed endpoint rate $\beta$ and multiplier $\lambda$, write $[x]^+$ for the ceiling of an upper bound on $Sx$. In each table form integers
\[
 T_t(k,j)=[e^{-\beta y_k}\alpha_t F_t(k,j)]^+,\qquad
 (\alpha_0,\alpha_u,\alpha_v,\alpha_M)=(1-2\lambda,\lambda,\lambda,-1).
\]
The order of multiplication and rounding matters because two coefficients are negative. For indices $i,j,l$ put $(d_0,d_u,d_v,d_M)=(0,i,j,J)$. The entry to maximize is
\begin{align*}
 &\left[2(\pi-l\pi/J)e^{-\beta y_k}
  \big(y_k-\lambda\{\min(y_k,u)+\min(y_k,v)\}\big)\right]^+\\
 &\qquad+\sum_{t\in\{0,u,v,M\}}\{T_t(k,l+d_t)+T_t(k,l-d_t)\},
\end{align*}
where the last index is taken modulo $2J$. This is an upper bound on $S$ times the grid expression by the two-sine identity. Each integer is checked to have absolute value below $100S$. Even nine such summands and a subsequent sum with total weight 360 have magnitude below $324000S<2^{63}$. All additions and maxima on the NumPy arrays are therefore exact. Arb computes the trigonometric and exponential tables at 160-bit precision.

For each $0\le i\le70$, $i\le j\le72$, take the maximum separately at each $k$ over the allowed $l$ and the two rates. In each of the three bands add the first and last maxima once and the intervening ones twice. These are integer sums. For example, with $i=9$, $j=16$, at $k=50$ the first band uses $0\le l\le9$, the second $9\le l\le16$. They each include one copy of their own maximum. There are $\sum_{i=0}^{70}(73-i)=2698$ pairs. They give the following largest summed integers.
\begin{center}
\begin{tabular}{@{}crrr@{}}
\toprule
$\lambda$ & $i$ & $j$ & Largest integer\\
\midrule
$1$ &9&16&$-1\,169\,730\,099$\\
$53/50$&8&16&$-2\,397\,428\,084$\\
$11/10$&8&16&$-4\,336\,421\,645$\\
$29/25$&70&72&$-5\,272\,932\,372$\\
$63/50$&70&72&$-6\,159\,286\,443$\\
\bottomrule
\end{tabular}
\end{center}
Divide these integers by $150 S$ to obtain the integrated upper bounds. The analytic allowance, evaluated in \texttt{budget} with rational arithmetic, is less than $0.06$. Thus even the largest of the five final upper bounds is below $-0.0179$. The proof also needs $2\pi/J<0.1<3\pi/J$ for the overlap with the small-suffix comparison. This is tested before generating the grid.

\section{Reproduction protocol}\label{sec:run}
\subsection{Files and commands}
Use the accompanying \texttt{Computational\_Certificates.zip}, dated 22 December 2026. The \href{https://github.com/HandsomeSteven666/rotating-euler-vortex-patches-right-angle-corners/tree/main/preprints/2026-12-22}{article, computational supplement and certificate archive} are distributed together. The supplement uses the present numbering. The SHA-256 digest of the entire archive is
\begin{center}
\footnotesize\texttt{982cffefbf6913ac9700d22e62a2216ecf4afc496edbdd1b6feb80348d818d47}.
\end{center}
Open the extracted \texttt{certificates} directory in a fresh Python environment. To install the dependencies and perform a full check, run
\begin{verbatim}
python -m pip install -r requirements.txt
python -B verify.py --all-nodes --jobs 4
\end{verbatim}
In full mode the final line must read \texttt{PASS: full numerical verification} with exit status zero. The worker count may be changed. The reference environment used CPython 3.14.3, python-flint 0.9.0 and NumPy 2.3.5. After installation the calculations run locally. The verifier checks SHA-256 file identities, then recomputes the numerical tests used in the proofs. Arb and Acb supply real and complex ball arithmetic. A printed midpoint is for display only. Comparisons use enclosures and an inconclusive test stops verification.

\begin{center}
\small
\begin{tabular}{@{}p{.25\linewidth}p{.65\linewidth}@{}}
\toprule
Program & Calculation\\
\midrule
\texttt{strips.py} & Flux, height and Fourier bounds for the clipped graph.\\[2pt]
\texttt{lenses.py} & Complex derivative bounds on convex domains, panel containment and compact model disks.\\[2pt]
\texttt{continuous.py} & Interval integration on a half-line, finite matrix witnesses and bounds on the continuous inverses.\\[2pt]
\texttt{newton.py} & Profile geometry, flux, interpolation, endpoint errors, contraction and angular speeds.\\[2pt]
\texttt{probe.py} & Integration of all 4,980 real trace values.\\[2pt]
\texttt{endpoint.py} & Integration of all 336 compact model values.\\[2pt]
\texttt{tables.py} & Cross-checks of published bounds, sample rectangles and the first integer row.\\[2pt]
\texttt{verify.py} & Inventory, coordination, interval hulls and final interpolation.\\[2pt]
\texttt{crosscheck.py} & Optional second evaluation of the cosine transforms and integer matrix products.\\
\bottomrule
\end{tabular}
\end{center}

The full command requires intersection of each newly integrated interval with the corresponding reference interval. The program checks that serializing each fresh enclosure and each interval hull to decimal preserves containment. It repeats the interpolation on the resulting enclosing balls. A narrower saved value cannot reduce a fresh bound. Omitting \verb|--all-nodes| integrates seven sample nodes, using the supplied intervals for the rest. The full command is the verification procedure for the low-order proof. No precomputed operator data enter either mode.

The suffix of each JSON file specifies its order. Profile coefficients and intervals with rational endpoints are stored as decimal or fractional strings. A string with \texttt{+/-} denotes a midpoint-radius enclosure. No input file is rewritten during verification.

\subsection{Matching the proof to the calculation}
The entry point \texttt{verify.py} checks the 17 files named in \texttt{SHA256SUMS} before performing the following numerical tests.

\par\smallskip\noindent\textbf{Strip inequalities.} In \texttt{strips.py}, \texttt{top} and \texttt{edge} bound the endpoints and the short suffixes. The angular tables and the maximum over the three bands implement \eqref{eq:grid}. The function \texttt{budget} verifies the sum of the three analytic allowances of Lemma~\ref{lem:grid}. The order constraint on the rounded cuts is imposed separately at each shared height according to its band.
\par\smallskip\noindent\textbf{Residual.} The file for each profile contains its coefficient array and a comparison interval for the center flux. In \texttt{newton.py}, \texttt{integrate\_flux} evaluates the integral in Section~\ref{sec:centres}. In \texttt{lenses.py}, \texttt{certify} bounds the polynomial on complex sets and \texttt{ellipse} checks the panel geometry. These bounds supply the majorants for Lemma~\ref{lem:interp}. The direct quadratures in \texttt{probe.py} and \texttt{endpoint.py} enclose the right side of \eqref{eq:drive} and the model \eqref{eq:model}, respectively. Finally \texttt{trace} in \texttt{newton.py} applies the interpolation and \eqref{eq:phys}.
\par\smallskip\noindent\textbf{Continuous inverse.} In \texttt{continuous.py}, \texttt{corner\_tail} is the finite part of the observer tail estimate \eqref{eq:farobs}. The function \texttt{micro} gives the six values in \eqref{eq:rect} for the two kernels. The routine \texttt{workrow} assembles their contributions as in \eqref{eq:celldiff}. The function \texttt{certify} generates the inverse witness and bounds \eqref{eq:linear-test}. No values from the trace tables are used in these rows.
\par\smallskip\noindent\textbf{Contraction.} The numbers $Y,\Gamma,r$ in Table~\ref{tab:low} are the constants in \texttt{BOUNDS}. The inverse calculation checks the indicated thresholds for $\Gamma$. The calculation in \texttt{newton.py} checks the remaining scalar comparisons and speeds. In full mode \texttt{regenerate} repeats the residual test against $Y$ after fresh integration. Since the later tests only require this upper bound, any residual below the same $Y$ is admissible.

\subsection{Reproducing individual observations and a matrix row}
For examples of the real quadrature, the following commands evaluate the first trace observation of panel zero for $m=2$ and the first model observation for $m=3$. All program indices start at zero.
\begin{verbatim}
python -B probe.py 2 0 0
python -B endpoint.py 3 0
\end{verbatim}
To reproduce the two rectangles and first row in Sections~\ref{sec:projection} and~\ref{sec:inverse}, run the following statements in a Python session in the same directory.
\begin{verbatim}
import continuous as c
c.init(2)
print(c.micro(0, 1/128, 0, 1/128))
print(c.micro(8, 8+1/32, 2, 2+1/128))
C, E, F, gamma, floor = c.workrow(0)
print(C[:4], E[:4], F[:4])
print(sum(map(int, E)), sum(map(int, F)), F[-1], gamma, floor)
\end{verbatim}
The rectangle output is ordered as $g^B,e^B,f^B,g^V,e^V,f^V$. The command \texttt{python -B tables.py} checks these examples and the speeds obtained directly from the printed flux intervals. The full command above checks all rectangles and nodes. Sections S1--S7 of the computational supplement give the full procedure and the conventions for interpreting the output.

\subsection{Additional verification of the arithmetic}
The command
\begin{verbatim}
python -B crosscheck.py --matrices --jobs 4
\end{verbatim}
repeats the interpolation on the reference panels by direct evaluation of the cosine factors. On the panel using a sharper polynomial norm, it evaluates a midpoint polynomial by the Clenshaw recurrence and adds an explicit coefficient uncertainty bound. It then regenerates the rectangle data using the same routine as the main verification. For the signed matrix product it uses arbitrary precision integers throughout, and it evaluates the final row ratios as fractions with a common scale canceled. The supplement gives the formulas in Sections S5.5 and S6.6. This check tests the finite arithmetic in two parts of the argument. The full verification in Appendix~\ref{sec:run} also requires the real integrations and the analytic bounds in the article.

\section*{Declarations}
\noindent\textbf{Data and software availability.}
The numerical inputs and verification programs accompany this article in the archive identified in Appendix~\ref{sec:run}. The \href{https://github.com/HandsomeSteven666/rotating-euler-vortex-patches-right-angle-corners/tree/main/preprints/2026-12-22}{dated repository directory} also contains the article, the computational supplement and their \LaTeX{} sources. The archived preprint \cite{Previous} records an earlier proof with a different scope, as described in Section~\ref{sec:status}.

\smallskip
\noindent\textbf{Use of generative AI.}
GPT-6 Astra and GPT-6.3 Astra assisted with mathematical derivations. AI tools also assisted with preparing the manuscript, the computational supplement and the verification software. The scope of the numerical checks and the separate Lean development is specified in Section~\ref{sec:status}.

\end{document}